\documentclass[12pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=23mm,top=20mm,bottom=20mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp permutation-matrix support of semi-magic matrices over the field of three elements},pdfsubject={DOI: 10.5281/zenodo.25262539; Exact worst-case permutation matrix decomposition modulo 3; Myerson's problem},pdfkeywords={semi-magic matrices, permutation matrix decomposition, finite fields, modulo 3, sparse linear combinations, Myerson's problem},pdfauthor={Timur Bakhodirkhodzhaev}}
\DeclareMathSizes{12}{12}{9}{7}
\DeclareMathSizes{10}{10}{8}{8}
\DeclareMathSizes{11}{11}{8}{8}
\DeclareMathSizes{10.95}{10.95}{8}{8}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F_3}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\title{Sharp permutation-matrix support of semi-magic matrices over the field of three elements}
\author{Timur Bakhodirkhodzhaev}
\date{16 December 2026}
\makeatletter\long\def\@makecaption#1#2{\vskip\abovecaptionskip{\noindent\fontsize{11}{13}\selectfont\raggedright\textbf{#1.} #2\par}\vskip\belowcaptionskip}\makeatother
\begin{document}
\hypertarget{myerson-article}{}
\makeatletter
\let\oml@title\@title
\def\@title{\bfseries\oml@title}
\makeatother
\renewenvironment{abstract}{\par\smallskip\noindent{\large\bfseries\abstractname}\par\smallskip\normalsize\noindent}{\par\medskip}
\begin{center}
{\Large\bfseries Sharp permutation-matrix support of\\
semi-magic matrices over the field of three elements\par}
\vspace{2mm}{\normalsize Timur Bakhodirkhodzhaev\par}
\vspace{1mm}{\small \href{https://orcid.org/0009-0009-0068-8582}{\underline{ORCID}}\quad
16 December 2026\quad\href{https://doi.org/10.5281/zenodo.25262539}{\underline{DOI}}\par}
\end{center}
\par\smallskip\begingroup\leftskip=4mm\rightskip=4mm plus 1.5em\relax\fontsize{11}{13.5}\selectfont\noindent{\fontsize{12}{14}\selectfont\bfseries Abstract}\par\smallskip\noindent

For a semi-magic matrix over the three-element field \(\F\), all row and column sums have a common value. Let \(\beta(A)\) denote the minimum number of distinct permutation matrices with nonzero coefficients whose linear combination is \(A\). We determine the worst-case value \(\beta(n,3)\) exactly for every order \(n\ge6\):
\[
 \beta(n,3)=\ceil{\frac{4n}{3}}.
\]
Explicit extremal matrices attain the bound. The upper bound follows from a reduction to signed permutation lists and integer lifts, followed by integral bipartite flow and category-preserving rounding. In the exceptional cases, a deficient cut forces a repeated-row configuration; changing the sign budget and allocating balanced repairs gives a feasible factor. The mathematical supplement establishes the remaining cut inequalities, including the exceptional finite cases. This result improves the earlier general bound \(2n\) and answers Myerson's question: \(\beta(A)\le\ceil{3n/2}\) in every positive order.
The new full-line obstruction shows that if \(n=3k+2\), \(k\ge2\), and the common sum is zero, a matrix with at most four lines containing no zero entry satisfies \(\beta(A)\le4k+2\). Thus every extremizer with zero common sum in these orders has at least five such lines. We also classify equality in a mixed-row family of order \(3k+2\) and exhibit defect-two matrices of order \(3k+1\) whose max-line Hamming distance from every extremizer grows linearly with the order.

\par\endgroup\smallskip

\begingroup\renewcommand{\thefootnote}{}\footnotetext{\normalfont \textbf{Keywords:} semi-magic matrices; permutation matrix decomposition; finite fields; modulo 3; sparse linear combinations; Myerson's problem.\par \textbf{MSC2020:} 05B20 (primary); 15B33, 15B36 (secondary).}\endgroup
\section{Problem and result}
Write \([n]=\{1,\ldots,n\}\). A matrix \(A\in\F^{n\times n}\) is \emph{semi-magic} if there exists \(s\in\F\) such that \(\sum_j A_{ij}=s\) for each row and \(\sum_i A_{ij}=s\) for each column. For \(\sigma\in S_n\), define \(P_\sigma(i,j)=\one_{\{\sigma(i)=j\}}\). Let \(\mathcal M_n\) denote all semi-magic matrices of order \(n\). Define
\[
 \beta(A)=\min\left\{\card{S}:\ S\subseteq S_n,\ 
 A=\sum_{\sigma\in S}c_\sigma P_\sigma,\ c_\sigma\in\F^\times\right\},
 \qquad M(n)=\max_{A\in\mathcal M_n}\beta(A).
\]
We also write \(\beta(n,3)=M(n)\). The empty sum represents zero. The minimum exists by the upper-bound construction below. The support counts distinct permutations, not the sum of absolute values of arbitrary integer coefficients. Throughout, a line means a row or a column, and \(s\) denotes the common sum in the field. When taking integer counts or congruences we use the representatives \(0,1,2\).

\par\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Exact worst-case permutation support over \(\F\)]\label{thm:main}
For every integer \(n\ge6\),
\[
 M(n)=\beta(n,3)=\ceil{\frac{4n}{3}}.
\]
\end{theorem}
\end{minipage}\par

For each \(n\ge6\), the bound holds for every \(A\in\mathcal M_n\) and is attained by an explicit matrix. For \(n=3m+r\), the values at \(r=0,1,2\) are \(4m,4m+2,4m+3\), respectively. Sharp values for \(n<6\) are outside the theorem.

\paragraph{The original question.}
Myerson \cite{myerson} asks for the bound \(\ceil{3n/2}\) modulo three. Combining repeated permutations and reducing coefficients gives the field formulation; conversely, field coefficients have integer representatives. Theorem~\ref{thm:main} and Section~\ref{sec:small} answer this question in every positive order. Leep and Myerson \cite[Section 9]{leep} use the notation \(\beta(n,q)\); their Theorem 9 gives \(\beta(n,q)\le(q-1)n\), and they obtain \(\beta(4,3)=6\).

\paragraph{Earlier work.}
Sagle \cite{sagle} studies the span of permutation matrices; Brualdi and Meyer \cite[Lemma 2.2]{switching} identify its modular counterpart with matrices having constant common line sum. Their covering radius measures distance in matrix entries; here the objective counts permutation coefficients. Guterman, Markova and Sochnev \cite[Lemma 3.2]{guterman} prove the spanning result over any field. Their algebra length counts products of generators. The integral-basis restriction \(\pm1\) in \cite{brualdi}, withdrawn in two theorems by \cite{correction}, is distinct from \(\F^\times=\{1,-1\}\). The comparison with \cite{brualdi} is limited to the accessible bibliographic record and corrigendum.

The semi-magic space has dimension \((n-1)^2+1\) in every characteristic: the zero-common-sum part has basis \(E_{ij}-E_{in}-E_{nj}+E_{nn}\) for \(i,j<n\); subtracting \(sI_n\) gives zero common sum. Adjoining \(I_n\) completes the basis. This dimension alone gives no sharp support bound.

\paragraph{Recent comparison.}
M. \"Ozt\"urk \cite{ozturk} (6 December 2026) reports \(B_m(n)=(2-2/m)n+O_m(1)\) and mod-three upper bounds \(4k+1,4k+3,4k+4\). The exact attained value for every \(n\ge6\) over \(\F\) is the scope here; no priority for the general-modulus asymptotic is claimed.

\paragraph{Proof strategy.}
We choose integer lifts to control signed occurrences, using the classical decomposition for a fixed lift \cite{dahl}. Common tools and extremal matrices precede the three order classes; Section~\ref{sec:formal-cases} summarizes the constructions.

\section{Signed lifts and category rounding}
\begin{lemma}[Signed representation]\label{lem:signed}
For nonnegative integers \(P,Q\), a representation by exactly \(P\) positive and \(Q\) negative permutation occurrences exists if and only if there are nonnegative integer matrices \(p,q\) with respective constant integer line sums \(P,Q\) and \(p-q\equiv A\pmod3\). The minimum length of a signed list equals \(\beta(A)\).
\end{lemma}
\begin{proof}
Every nonzero coefficient in \(\F\) is \(1\) or \(-1\). Splitting a field representation into positive and negative terms gives a signed list of the same length. In the converse direction, sum the signs of each distinct permutation in the field and discard a term if its resulting coefficient is zero. This yields a representation of support at most the length of the list. Taking the two minima gives their equality. A list gives its cell multiplicities. Conversely, a nonnegative integer matrix of constant line sum \(k>0\) is the edge multiplicity matrix of a \(k\)-regular bipartite multigraph. For any set of left vertices, counting the incident edges gives Hall's condition. Remove a perfect matching and repeat until the degree is zero. Apply this to both matrices.
\end{proof}
A signed integer lift is a matrix \(B\in\Z^{n\times n}\) reducing to \(A\). If its line sums are \(d=P-Q\) and its positive-part line sums are at most \(P\), write \(B=B^+-B^-\). The deficits of \(B^+\) from \(P\) and of \(B^-\) from \(Q\) coincide on each line. Their row and column totals are equal; a nonnegative integer transportation matrix with these margins exists by greedily matching positive row deficits with positive column deficits. Adding it to both parts and invoking Lemma~\ref{lem:signed} gives the required representation. In particular, if a lift has line difference \(d=P-Q\), it suffices to bound its positive-part line sums by \(P\); the negative-part bounds then follow from the same difference. A necessary restriction on any sign budget is
\[
 P-Q\equiv s\pmod3,\qquad P+Q\le K
\]
when the desired support bound is \(K\). Different pairs with the same total length can therefore yield genuinely different feasibility problems.

\begin{samepage}
\begin{lemma}[Category-preserving rounding]\label{lem:round}
Suppose \(x_{ij}\in[0,1]\) are rational, their row and column sums are integers, and each cell has one of finitely many categories. There is a binary matrix \(X\) with the same line sums such that each category subtotal on each line is either the floor or the ceiling of its fractional subtotal. A cell with \(x_{ij}=0\) or \(1\) retains that value.
\end{lemma}
\end{samepage}
\begin{proof}
Use a flow network from a source to the row vertices, then to row-category vertices, along one arc for each cell to its column-category vertex, and through column vertices to a sink. Set line arcs to their prescribed integer totals, category arcs to floor/ceiling intervals, and each cell arc to \([0,1]\) or its fixed endpoint. The given rational flow is feasible. A finite network with integral bounds and supplies admits an integral flow whenever it admits a fractional one: the undirected graph of nonintegral arcs has no vertex of degree one, so contains a cycle. Perturb around a cycle in a conservation-preserving direction until an arc first becomes integral. No integral bound is crossed and no integral arc changes. Iterate. The cell arcs of the resulting integral flow give \(X\). Figure~\ref{fig:rounding} shows the arc types.
\end{proof}

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(390,73)
\put(1,37){\framebox(29,20){$S$}}
\put(48,37){\framebox(45,20){$R_i$}}
\put(115,37){\framebox(55,20){$R_{i,a}$}}
\put(220,37){\framebox(55,20){$C_{j,a}$}}
\put(297,37){\framebox(45,20){$C_j$}}
\put(361,37){\framebox(28,20){$T$}}
\put(30,47){\makebox(18,0){$\rightarrow$}}
\put(93,47){\makebox(22,0){$\rightarrow$}}
\put(170,47){\makebox(50,0){$\rightarrow$}}
\put(275,47){\makebox(22,0){$\rightarrow$}}
\put(342,47){\makebox(19,0){$\rightarrow$}}
\put(38,63){\makebox(0,0){\scriptsize fixed}}
\put(104,63){\makebox(0,0){\scriptsize category}}
\put(195,63){\makebox(0,0){\scriptsize [0,1]}}
\put(286,63){\makebox(0,0){\scriptsize category}}
\put(351,63){\makebox(0,0){\scriptsize fixed}}
\put(70,23){\makebox(0,0){\scriptsize row}}
\put(143,23){\makebox(0,0){\scriptsize row category}}
\put(195,8){\makebox(0,0){\scriptsize cell (i,j) of category a}}
\put(248,23){\makebox(0,0){\scriptsize column category}}
\put(320,23){\makebox(0,0){\scriptsize column}}
\end{picture}
\caption{A single source-to-sink path in the category-preserving rounding network of Lemma~\ref{lem:round}. In the full network there is one cell arc for every cell; category arcs have floor--ceiling bounds, line arcs have fixed integral totals, and cells already equal to zero or one have fixed flow.}
\label{fig:rounding}
\end{figure}

\paragraph{Example of rounding.}
For a zero-sum matrix with rows given by cyclic shifts of \((1,2,0)\), use the representatives \((0,-2,-1)\) for residues \((0,1,2)\). The following arrays show an actual fractional selection and one valid rounding:
\[
 A=\begin{pmatrix}1&2&0\\2&0&1\\0&1&2\end{pmatrix},
 \qquad
 x=\frac13\begin{pmatrix}2&1&0\\1&0&2\\0&2&1\end{pmatrix},
 \qquad
 X=\begin{pmatrix}1&0&0\\0&0&1\\0&1&0\end{pmatrix}.
\]
Each line of \(x\) and \(X\) sums to one. The integer lift \(B=L_A+3X\) has entry \(1\) at each residue-one cell, entry \(-1\) at each residue-two cell and zero elsewhere. Its positive and negative parts are permutation matrices, so \(A\) has a signed representation with \(P=Q=1\). This illustrates the mechanism of rounding and lifting, not an extremal example.

\begin{lemma}[Zero common sum]\label{lem:zero}
If the common sum is zero, then \(\beta(A)\le2\ceil{2n/3}\).
\end{lemma}
\begin{proof}
Use integer residues \(0,1,2\) for the entries of \(A\). Let the lower representatives be \(L=(0,-2,-1)\), and let \(x_{ij}=-L_{A_{ij}}/3\). The line sums of \(x\) are integral. Round by Lemma~\ref{lem:round} and put \(B_{ij}=L_{A_{ij}}+3X_{ij}\). Every line sum of \(B\) is zero. If \(k_a\) is the number of entries of residue \(a\) on a line and \(u_a\) the upper-choice count, then \(u_0=0\),
\[
 u_1+u_2=(2k_1+k_2)/3,\qquad
 \sum B^+=u_1+2u_2\le\ceil{2(k_1+k_2)/3}.
\]
The inequality uses \(u_2\le\ceil{k_2/3}\) and integrality of \((2k_1+k_2)/3\). Pad to the same positive and negative budget \(\ceil{2n/3}\).
\end{proof}
This proves the required upper bound for common sum zero when \(n\equiv0,1\pmod3\). Negating \(A\) preserves \(\beta\) and exchanges common sums one and two. Transposition also preserves \(\beta\), since \(P_\sigma^\mathrm{T}=P_{\sigma^{-1}}\).

\section{An exact factor formulation}\label{sec:factor}
For \(a\in\{0,1,2\}\) put \(\mu(0)=0,\ \mu(1)=2,\ \mu(2)=1\). For a line \(\ell\) let
\[
 t_\ell=\frac{\sum_{(i,j)\in\ell}\mu(A_{ij})+P-Q}{3}.
\]
Assume \(P-Q\equiv s\pmod3\), making all \(t_\ell\) integers. For a binary selection \(X\) vanishing on zero cells write \(d_\ell=\sum_\ell X\) and \(y_\ell=\sum_{\ell:A_{ij}=2}X_{ij}\).

\begin{lemma}[Exact repair profile]\label{lem:profile}
The signed lists of lengths \(P,Q\) exist if and only if there are such a selection and nonnegative integer line profiles \(U,V\), each separately balanced between rows and columns, satisfying
\begin{equation}\label{eq:profile}
 d_\ell=t_\ell+V_\ell-U_\ell,\qquad
 y_\ell\le P-t_\ell-2U_\ell-V_\ell .
\end{equation}
\end{lemma}
\begin{proof}
Given \(p,q\) of Lemma~\ref{lem:signed}, reduce \(p_{ij}-q_{ij}\) to the representative \(-\mu(a)+3X_{ij}\) of the same weak sign, where \(a=A_{ij}\), using \(X=0\) at zero cells. At a positive nonzero residue the representative is \(a\); at a negative one it is \(-\mu(a)\). At a zero residue take zero. The remaining integer difference is \(3(u_{ij}-v_{ij})\), with nonnegative \(u,v\) supported according to the sign of the remainder. Take their line sums \(U,V\). The line-sum identity is \(3(d_\ell+U_\ell-V_\ell)=\sum_\ell\mu(a)+P-Q\). The positive part is \(d_\ell+y_\ell+3U_\ell\le P\), since \((p-q)^+\le p\) entrywise. Substitute to obtain \eqref{eq:profile}.

Conversely, construct two nonnegative integer transportation matrices \(u,v\) with the given line profiles. Let \(B_{ij}=-\mu(a)+3X_{ij}\). Use \(B^++3u\) and \(B^-+3v\); their difference is congruent to \(A\), their line differences are \(P-Q\), and the positive line sum is at most \(P\). Common padding completes the budgets. No support restriction on the transportation matrices is necessary.
\end{proof}
For fixed integral \(U,V\), a fractional selection with entries in \([0,1]\), zero at every zero cell of \(A\), satisfying \eqref{eq:profile} rounds by Lemma~\ref{lem:round}. Throughout this section the budgets satisfy \(P-Q\equiv s\pmod3\).

\paragraph{The factor network and the obstruction.}
Write \(d_\ell=t_\ell+V_\ell-U_\ell\) and \(b_\ell=P-t_\ell-2U_\ell-V_\ell\). A negative degree or cap makes the profile infeasible. Otherwise, give each row and column line arc the fixed flow \(d_\ell\); split its incident cells into the two nonzero categories, give the category-two arc upper bound \(b_\ell\), and give each nonzero cell arc capacity one. The remaining category arcs have no restriction beyond their line totals. The network has equal total row and column degrees by the balanced profiles. Add a return arc carrying that total from sink to source to make a circulation. If \(l_e,u_e\) are the resulting lower and upper arc bounds, the circulation exists precisely when every vertex set \(S\) satisfies
\[
 \sum_{e\ {\rm entering}\ S}l_e\ \le\
 \sum_{e\ {\rm leaving}\ S}u_e .
 \tag{C}\label{eq:cut}
\]
Necessity follows by summing flow conservation on \(S\). For sufficiency, subtract the lower bounds, then add a super-source and super-sink to meet the resulting vertex imbalances in the residual network. The max-flow min-cut theorem says that all those imbalances can be met exactly when \eqref{eq:cut} holds for every \(S\). Integral capacities give an integral solution. A failed cut is consequently a concrete inequality for this input and budget, not evidence that the desired support bound is false: the proof may alter the integer repairs or choose another sign budget. For fixed profiles, the line degrees are integers and category rounding respects integral caps. When repair profiles are not fixed, they must be obtained separately; arbitrary weighted linear programming relaxation would not justify simultaneous integer rounding.

\begin{samepage}
\begin{lemma}[Repeated-row completion]\label{lem:repeat}
Suppose \(h>0\) rows share the same nonzero word, equal to two on a column set \(C\) and one on its complement. Fix balanced integral repair profiles with zero repairs on these \(h\) rows. Suppose the marked (other) rows have fractional selections meeting their line constraints, and let \(D_j\) be the remaining column selection degree after subtracting their contributions from the required degree in \eqref{eq:profile}. If \(0\le D_j\le h\), the marked selections plus the remaining residue-two loads fit the column caps, and
\[
  \sum_{j\in C}D_j\le h(P-t_R),
\]
where \(t_R\) is the common repeated-row target, then a signed representation with the prescribed budgets exists.
\end{lemma}
\end{samepage}
\begin{proof}
Fill each of the \(h\) identical rows with \(D_j/h\) at column \(j\). The sum of the remaining column degrees is \(h t_R\), by equality of total row and column masses and separate balance of \(U,V\). Thus, every repeated row has degree \(t_R\). Its two subtotal is at most \(P-t_R\). The full fractional selection satisfies the constraints with the fixed profiles; category rounding and Lemma~\ref{lem:profile} conclude.
\end{proof}

\section{Attainment: explicit lower-bound matrices}
\begin{proposition}[Sharp lower-bound witnesses]\label{prop:lower}
For every \(n\ge6\) there is a semi-magic matrix with \(\beta(A)\ge\ceil{4n/3}\).
\end{proposition}
\begin{proof}
In any signed representation, at a residue-one cell \(2p+q\ge2,\ p+2q\ge1\); at a residue-two cell \(p+2q\ge2,\ 2p+q\ge1\). These inequalities follow by checking the nonnegative integer pairs of weight smaller than the stated bound against \(p-q\equiv A_{ij}\pmod3\).

For \(n=3m\), take one row of ones, another row of twos, and every other row zero. All line sums are zero modulo three. The two rows force \(2P+Q\ge2n\) and \(P+2Q\ge2n\), so \(P+Q\ge4m\).

For \(n=3m+r\) with \(r=1,2\), distinguish an index \(o\). Put ones in row and column \(o\), twos elsewhere, and when \(r=2\) put ones also on the remaining diagonal. Each distinguished line has integer sum \(n\); every other line has sum \(2n-r\). These agree modulo three. The distinguished row and any other column give
\[
 2P+Q\ge2n,\qquad P+2Q\ge2n-r.
\]
If \(3(P+Q)\le4n-r\), equality must hold in both. Every individual cell inequality in each nondistinguished column is then saturated. Its entry on row \(o\) satisfies \(p+2q=1\), hence \(p=1,q=0\). There are \(n-1\) such columns, so \(P\ge n-1\). Since equality gives \(2P+Q=2n\), it follows that \(Q\le2\). But the two equalities yield \(Q=(2n-2r)/3>2\), since \(n>r+3\). This contradiction proves \(3(P+Q)>4n-r\), hence \(P+Q\ge4m+2\) for \(r=1\) and \(P+Q\ge4m+3\) for \(r=2\). Use the minimum signed-length equivalence.
\end{proof}

Figure~\ref{fig:witnesses} illustrates the three families at their first orders.
\begin{figure}[!htbp]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(360,123)
\put(8,119){\makebox(88,0){\small $n=6,\ s=0$}}
\put(8,79){\framebox(11,11){\scriptsize 1}}
\put(19,79){\framebox(11,11){\scriptsize 1}}
\put(30,79){\framebox(11,11){\scriptsize 1}}
\put(41,79){\framebox(11,11){\scriptsize 1}}
\put(52,79){\framebox(11,11){\scriptsize 1}}
\put(63,79){\framebox(11,11){\scriptsize 1}}
\put(8,68){\framebox(11,11){\scriptsize 2}}
\put(19,68){\framebox(11,11){\scriptsize 2}}
\put(30,68){\framebox(11,11){\scriptsize 2}}
\put(41,68){\framebox(11,11){\scriptsize 2}}
\put(52,68){\framebox(11,11){\scriptsize 2}}
\put(63,68){\framebox(11,11){\scriptsize 2}}
\put(8,57){\framebox(11,11){\scriptsize 0}}
\put(19,57){\framebox(11,11){\scriptsize 0}}
\put(30,57){\framebox(11,11){\scriptsize 0}}
\put(41,57){\framebox(11,11){\scriptsize 0}}
\put(52,57){\framebox(11,11){\scriptsize 0}}
\put(63,57){\framebox(11,11){\scriptsize 0}}
\put(8,46){\framebox(11,11){\scriptsize 0}}
\put(19,46){\framebox(11,11){\scriptsize 0}}
\put(30,46){\framebox(11,11){\scriptsize 0}}
\put(41,46){\framebox(11,11){\scriptsize 0}}
\put(52,46){\framebox(11,11){\scriptsize 0}}
\put(63,46){\framebox(11,11){\scriptsize 0}}
\put(8,35){\framebox(11,11){\scriptsize 0}}
\put(19,35){\framebox(11,11){\scriptsize 0}}
\put(30,35){\framebox(11,11){\scriptsize 0}}
\put(41,35){\framebox(11,11){\scriptsize 0}}
\put(52,35){\framebox(11,11){\scriptsize 0}}
\put(63,35){\framebox(11,11){\scriptsize 0}}
\put(8,24){\framebox(11,11){\scriptsize 0}}
\put(19,24){\framebox(11,11){\scriptsize 0}}
\put(30,24){\framebox(11,11){\scriptsize 0}}
\put(41,24){\framebox(11,11){\scriptsize 0}}
\put(52,24){\framebox(11,11){\scriptsize 0}}
\put(63,24){\framebox(11,11){\scriptsize 0}}
\put(8,24){\framebox(66,66){}}
\put(8,10){\makebox(88,0){\small $\beta(A)=8$}}
\put(128,119){\makebox(88,0){\small $n=7,\ s=1$}}
\put(128,90){\framebox(11,11){\scriptsize 1}}
\put(139,90){\framebox(11,11){\scriptsize 1}}
\put(150,90){\framebox(11,11){\scriptsize 1}}
\put(161,90){\framebox(11,11){\scriptsize 1}}
\put(172,90){\framebox(11,11){\scriptsize 1}}
\put(183,90){\framebox(11,11){\scriptsize 1}}
\put(194,90){\framebox(11,11){\scriptsize 1}}
\put(128,79){\framebox(11,11){\scriptsize 1}}
\put(139,79){\framebox(11,11){\scriptsize 2}}
\put(150,79){\framebox(11,11){\scriptsize 2}}
\put(161,79){\framebox(11,11){\scriptsize 2}}
\put(172,79){\framebox(11,11){\scriptsize 2}}
\put(183,79){\framebox(11,11){\scriptsize 2}}
\put(194,79){\framebox(11,11){\scriptsize 2}}
\put(128,68){\framebox(11,11){\scriptsize 1}}
\put(139,68){\framebox(11,11){\scriptsize 2}}
\put(150,68){\framebox(11,11){\scriptsize 2}}
\put(161,68){\framebox(11,11){\scriptsize 2}}
\put(172,68){\framebox(11,11){\scriptsize 2}}
\put(183,68){\framebox(11,11){\scriptsize 2}}
\put(194,68){\framebox(11,11){\scriptsize 2}}
\put(128,57){\framebox(11,11){\scriptsize 1}}
\put(139,57){\framebox(11,11){\scriptsize 2}}
\put(150,57){\framebox(11,11){\scriptsize 2}}
\put(161,57){\framebox(11,11){\scriptsize 2}}
\put(172,57){\framebox(11,11){\scriptsize 2}}
\put(183,57){\framebox(11,11){\scriptsize 2}}
\put(194,57){\framebox(11,11){\scriptsize 2}}
\put(128,46){\framebox(11,11){\scriptsize 1}}
\put(139,46){\framebox(11,11){\scriptsize 2}}
\put(150,46){\framebox(11,11){\scriptsize 2}}
\put(161,46){\framebox(11,11){\scriptsize 2}}
\put(172,46){\framebox(11,11){\scriptsize 2}}
\put(183,46){\framebox(11,11){\scriptsize 2}}
\put(194,46){\framebox(11,11){\scriptsize 2}}
\put(128,35){\framebox(11,11){\scriptsize 1}}
\put(139,35){\framebox(11,11){\scriptsize 2}}
\put(150,35){\framebox(11,11){\scriptsize 2}}
\put(161,35){\framebox(11,11){\scriptsize 2}}
\put(172,35){\framebox(11,11){\scriptsize 2}}
\put(183,35){\framebox(11,11){\scriptsize 2}}
\put(194,35){\framebox(11,11){\scriptsize 2}}
\put(128,24){\framebox(11,11){\scriptsize 1}}
\put(139,24){\framebox(11,11){\scriptsize 2}}
\put(150,24){\framebox(11,11){\scriptsize 2}}
\put(161,24){\framebox(11,11){\scriptsize 2}}
\put(172,24){\framebox(11,11){\scriptsize 2}}
\put(183,24){\framebox(11,11){\scriptsize 2}}
\put(194,24){\framebox(11,11){\scriptsize 2}}
\put(128,24){\framebox(77,77){}}
\put(128,10){\makebox(88,0){\small $\beta(A)=10$}}
\put(248,119){\makebox(88,0){\small $n=8,\ s=2$}}
\put(248,101){\framebox(11,11){\scriptsize 1}}
\put(259,101){\framebox(11,11){\scriptsize 1}}
\put(270,101){\framebox(11,11){\scriptsize 1}}
\put(281,101){\framebox(11,11){\scriptsize 1}}
\put(292,101){\framebox(11,11){\scriptsize 1}}
\put(303,101){\framebox(11,11){\scriptsize 1}}
\put(314,101){\framebox(11,11){\scriptsize 1}}
\put(325,101){\framebox(11,11){\scriptsize 1}}
\put(248,90){\framebox(11,11){\scriptsize 1}}
\put(259,90){\framebox(11,11){\scriptsize 1}}
\put(270,90){\framebox(11,11){\scriptsize 2}}
\put(281,90){\framebox(11,11){\scriptsize 2}}
\put(292,90){\framebox(11,11){\scriptsize 2}}
\put(303,90){\framebox(11,11){\scriptsize 2}}
\put(314,90){\framebox(11,11){\scriptsize 2}}
\put(325,90){\framebox(11,11){\scriptsize 2}}
\put(248,79){\framebox(11,11){\scriptsize 1}}
\put(259,79){\framebox(11,11){\scriptsize 2}}
\put(270,79){\framebox(11,11){\scriptsize 1}}
\put(281,79){\framebox(11,11){\scriptsize 2}}
\put(292,79){\framebox(11,11){\scriptsize 2}}
\put(303,79){\framebox(11,11){\scriptsize 2}}
\put(314,79){\framebox(11,11){\scriptsize 2}}
\put(325,79){\framebox(11,11){\scriptsize 2}}
\put(248,68){\framebox(11,11){\scriptsize 1}}
\put(259,68){\framebox(11,11){\scriptsize 2}}
\put(270,68){\framebox(11,11){\scriptsize 2}}
\put(281,68){\framebox(11,11){\scriptsize 1}}
\put(292,68){\framebox(11,11){\scriptsize 2}}
\put(303,68){\framebox(11,11){\scriptsize 2}}
\put(314,68){\framebox(11,11){\scriptsize 2}}
\put(325,68){\framebox(11,11){\scriptsize 2}}
\put(248,57){\framebox(11,11){\scriptsize 1}}
\put(259,57){\framebox(11,11){\scriptsize 2}}
\put(270,57){\framebox(11,11){\scriptsize 2}}
\put(281,57){\framebox(11,11){\scriptsize 2}}
\put(292,57){\framebox(11,11){\scriptsize 1}}
\put(303,57){\framebox(11,11){\scriptsize 2}}
\put(314,57){\framebox(11,11){\scriptsize 2}}
\put(325,57){\framebox(11,11){\scriptsize 2}}
\put(248,46){\framebox(11,11){\scriptsize 1}}
\put(259,46){\framebox(11,11){\scriptsize 2}}
\put(270,46){\framebox(11,11){\scriptsize 2}}
\put(281,46){\framebox(11,11){\scriptsize 2}}
\put(292,46){\framebox(11,11){\scriptsize 2}}
\put(303,46){\framebox(11,11){\scriptsize 1}}
\put(314,46){\framebox(11,11){\scriptsize 2}}
\put(325,46){\framebox(11,11){\scriptsize 2}}
\put(248,35){\framebox(11,11){\scriptsize 1}}
\put(259,35){\framebox(11,11){\scriptsize 2}}
\put(270,35){\framebox(11,11){\scriptsize 2}}
\put(281,35){\framebox(11,11){\scriptsize 2}}
\put(292,35){\framebox(11,11){\scriptsize 2}}
\put(303,35){\framebox(11,11){\scriptsize 2}}
\put(314,35){\framebox(11,11){\scriptsize 1}}
\put(325,35){\framebox(11,11){\scriptsize 2}}
\put(248,24){\framebox(11,11){\scriptsize 1}}
\put(259,24){\framebox(11,11){\scriptsize 2}}
\put(270,24){\framebox(11,11){\scriptsize 2}}
\put(281,24){\framebox(11,11){\scriptsize 2}}
\put(292,24){\framebox(11,11){\scriptsize 2}}
\put(303,24){\framebox(11,11){\scriptsize 2}}
\put(314,24){\framebox(11,11){\scriptsize 2}}
\put(325,24){\framebox(11,11){\scriptsize 1}}
\put(248,24){\framebox(88,88){}}
\put(248,10){\makebox(88,0){\small $\beta(A)=11$}}
\end{picture}
\caption{Sharp lower-bound matrices of orders six, seven and eight from Proposition~\ref{prop:lower}. Each labelled cell is its residue in $\mathbb F_3$; $s$ is the common row and column sum. The three panels illustrate the constructions for the three residue classes of the order. The exact support values are given by Theorem~\ref{thm:main}.}
\label{fig:witnesses}
\end{figure}

\begin{samepage}
\paragraph{A worked sharp example.}
For \(n=6\) the first construction has \(\beta(A)=8\). The following table specifies eight distinct permutations in one-line notation, with the indicated signs. The sum of the first four permutation matrices minus the sum of the last four gives the displayed matrix modulo three:
\[
 A=\begin{pmatrix}
 1&1&1&1&1&1\\
 2&2&2&2&2&2\\
 0&0&0&0&0&0\\
 0&0&0&0&0&0\\
 0&0&0&0&0&0\\
 0&0&0&0&0&0
 \end{pmatrix}
 \quad
 \begin{array}{c|rrrrrr}
 +&1&5&2&3&4&6\\
 +&2&5&1&3&4&6\\
 +&3&6&1&2&4&5\\
 +&4&6&1&2&3&5\\ \hline
 -&5&1&2&3&4&6\\
 -&5&2&1&3&4&6\\
 -&6&3&1&2&4&5\\
 -&6&4&1&2&3&5
 \end{array}
\]
The example exhibits attainment without the general upper-bound machinery.
\end{samepage}

\section{The upper bound for orders congruent to one}
\begin{lemma}[Two matchings]\label{lem:match}
Suppose \(n\ge4\) and the common sum is one. There are permutations \(\sigma,\tau\) such that \(W=P_\sigma+P_\tau\), as an integer matrix, satisfies \(W_{ij}\le1\) on residue-two cells. If \(W_{ij}>0\) at a zero cell, both its row and its column have another zero.
\end{lemma}
\begin{proof}
Call an edge allowed if its cell is nonzero, or it is zero and has another zero on both its row and its column. No row or column is all zero. A Hall violation for the allowed graph would yield a forbidden rectangle \(I\times J\) with \(\card I+\card J>n\); neither set can be a singleton, because every vertex has an allowed neighbor. All entries in this rectangle would be zero, making every edge there allowed. Thus, a perfect matching \(\sigma\) exists.

Now forbid in addition the residue-two edges of \(\sigma\). There is still no isolated row: otherwise its only possible nonzero cell would be a forbidden matched entry of residue two, which cannot give common sum one. The column argument is identical. A Hall violation again gives a forbidden rectangle with both dimensions at least two, and since \(n\ge4\) one dimension is at least three. In a \(2\times3\) subrectangle choose a column not matched to either row by \(\sigma\). Its two entries must be zero. If one of the rows had another zero, that cell in the chosen column would be allowed and not additionally forbidden. Hence, each of these rows has no other zero. The other two columns have nonzero entries in the row, so both would have to be matched to that row by \(\sigma\), impossible. The transposed \(3\times2\) case is the same. Hall gives the second matching \(\tau\).
\end{proof}

\begin{proposition}[Upper bound in residue class one]\label{prop:modone}
If \(n=3m+1\) with \(m\ge2\), then every semi-magic \(A\) satisfies \(\beta(A)\le4m+2\).
\end{proposition}
\begin{proof}
The zero-sum case follows from Lemma~\ref{lem:zero}; by negation it suffices to treat common sum one. Take \(W\) from Lemma~\ref{lem:match}. Use lower representatives \(L_0=-3,L_1=-2,L_2=-1\), and fractional choices
\[
 x_{ij}=\frac{-W_{ij}-L_{A_{ij}}}{3}.
\]
They lie in \([0,1]\): on twos this uses \(W_{ij}\le1\). Their line totals are integral because \(W\) has every line sum two. Round by Lemma~\ref{lem:round}. The lift \(B=L+3X\) has line sum \(-2\). On any line let \(k_a\) be the residue counts, \(w_a\) the corresponding subtotals of \(W\), and \(u_a\) the rounded upper-choice counts. Put \(v=k_0-u_0\). Category rounding gives
\[
 3v<w_0+3,\qquad 3u_2<k_2-w_2+3.
\]
Since \(w_0\le2\), \(v\le1\). If \(k_0=0\), then \(v=0\); if \(k_0=1\), Lemma~\ref{lem:match} implies \(w_0=0\) and again \(v=0\). The positive-part sum \(p=u_1+2u_2\) satisfies
\[
 \begin{aligned}
 3p&=2k_1+k_2+3v-2+3u_2\\
 &< 2(k_1+k_2)+3v+1-w_2\\
 &=6m+3-2k_0+3v-w_2 .
 \end{aligned}
\]
For \(k_0=0\) this is strictly less than \(6m+3\); for \(k_0=1\) it is strictly less than \(6m+1\); for \(k_0\ge2\) it is strictly less than \(6m+2\). Thus in every case \(p\le2m\), by integrality. Pad the positive and negative budgets to \(2m\) and \(2m+2\).
\end{proof}

\section{The remaining upper-bound cases: cut constructions}\label{sec:formal-cases}
The remaining cases use integer profiles and cut analysis. The full proof requires the companion file \hyperlink{myerson-supplement}{\texttt{Supplement.en.pdf}}: \hyperlink{appendix.C}{\mbox{Section C}} derives certificates from failed network cuts, \hyperlink{appendix.A}{\mbox{Section A}} completes Lemma 10, and \hyperlink{appendix.B}{\mbox{Section B}} completes Lemma 11. We outline the principal transitions here; the supplement establishes the detailed case admissions.

\begin{lemma}[Order \(3m+2\)]\label{lem:modtwo}
For \(m\ge2\), every semi-magic matrix of order \(3m+2\) has a signed list of length at most \(4m+3\).
\end{lemma}
\paragraph{Common sum one in order \(3m+2\).}
First suppose the common sum is one (negation handles sum two). Take the first allowed matching of Lemma~\ref{lem:match} and let \(W\) be its permutation matrix. Use \(L=(0,-2,-1)\) and fractional choices \(x_{ij}=(W_{ij}-L_{A_{ij}})/3\). All lie in \([0,1]\), with integral line totals. Round by Lemma~\ref{lem:round} to obtain a lift with line sum one. For each line let \(k_a\) count residue \(a\), \(a_b\) count matching entries of residue \(b\), and \(u_b\) count upper choices of residue \(b\). Then
\[
 3(u_0+u_1+u_2)=2k_1+k_2+1,\qquad
 p=3u_0+u_1+2u_2 .
\]
Category rounding gives \(3u_0<a_0+3\), \(3u_2<k_2+a_2+3\), and \(3u_1>2k_1+a_1-3\). The strict bound and integrality give \(u_0\le1\). If \(u_0=1\), then \(a_0=1\), and the matching condition gives \(k_0\ge2\). Since
\[
 3p=2k_1+k_2+1+6u_0+3u_2
     <2(n-k_0)+4+a_2+6u_0,
\]
we have \(p\le2m+2\) when \(u_0=0\) or when \(u_0=1,\ k_0\ge3\). In the remaining case \(k_0=2,\ u_0=a_0=1\), one has \(a_1=a_2=0\) and \(k_1+k_2=3m\). The line-sum identity forces \(k_1=3t+2,\ k_2=3(m-t)-2\) for an integer \(t\ge0\). Then \(u_1\ge2t+1\), while \(u_0+u_1+u_2=m+t+1\). Consequently, \(u_2\le m-t-1\) and \(p\le2m+2\). The padding argument gives budgets \(P=2m+2,\ Q=2m+1\).

The zero-sum bound of Lemma~\ref{lem:zero} is one too large here. Use equal budgets \((2m+1,2m+1)\) or asymmetric budgets \((2m,2m+3)\) and its reverse, all with difference divisible by three.

\paragraph{Zero common sum: the reduction to repeated rows.}
The case of a zero row or column uses equal budgets
\(P=Q=2m+1\). In the factor network of Section~\ref{sec:factor},
a feasible circulation gives the desired signed lists.
When this centered attempt fails, the cut inequalities force a
majority configuration, which admits a separate construction.
Section A of the mathematical supplement proves the centered
alternative and the construction of the required repairs.

If no line is identically zero, use asymmetric budgets
\((2m,2m+3)\) on \(A\) and on \(-A\).
A feasible circulation gives the desired signed lists, exchanging signs if
necessary. If both attempts fail, the cut analysis (Supplement C)
and the nesting argument (Supplement A) give certificates for
\(A\) and \(-A^{\mathrm T}\), up to transposition and negation.
Write \(R\) for the repeated rows and \(C\) for the distinguished
columns of the first certificate. Write \(J,T\) for the
corresponding row and column sets of the second oriented matrix.
Then
\[
 J\subseteq C,\qquad R\cap T=\varnothing,\qquad
 f=|C|\equiv1\pmod3,\quad f\ge4,\quad h=|R|\ge3f .
\]
Each row of \(R\) is two on \(C\) and one elsewhere.
The two certificates also bound the number of marked ones in
\(C\) by \(n-2f-1\) and the outside support of \(T\) by
\[
 \bigl|\{j\notin C:\exists i\in T,\ A_{ij}\ne0\}\bigr|
 \le |J|-3|T|+1 .
\]
Figure~\ref{fig:nesting} illustrates the word constraints.

\begin{figure}[htbp]
\centering
\renewcommand{\arraystretch}{1.35}
\setlength{\tabcolsep}{12pt}
\begin{tabular}{c|c|c|c}
 & \multicolumn{2}{c|}{distinguished columns \(C\)} & outside \(C\)\\
 Rows & \(J\) & \(C\setminus J\) & \(C^c\)\\ \hline
 repeated \(R\) & \(2\) & \(2\) & \(1\)\\
 \(T\) & \(1\) & \(*\) & \(*\)\\
 other rows & \(2\) & \(*\) & \(*\)\\
\end{tabular}
\caption{Block structure of the original residue matrix in the canonical nested case. The two certificates imply \(J\subseteq C\), \(R\cap T=\varnothing\). Entries on the repeated rows are fixed by the first certificate; entries in the columns \(J\) are fixed by the second, applied to \(-A^\mathrm{T}\). Stars indicate entries not determined by these word constraints. Block sizes are not to scale, and the diagram alone does not assert cut feasibility.}
\label{fig:nesting}
\end{figure}

For the general nested case use \(P=2m+3,Q=2m\).
The proof in Supplement A chooses and trims marked two selections,
balances integral row and column repairs, and routes the outside
ones through a bipartite circulation. To see the key completion
step, let \(b_j,c_j\) be the counts of marked ones and twos in
column \(j\in C\), and \(Y_j\) the number of selected marked twos.
The construction has no column repairs on \(C\); it gives
\(c_j-2\le3Y_j\le c_j+3\). Thus, the remaining repeated-row
degree is
\[
 3D_j=2b_j+c_j+h+3-3b_j-3Y_j,\qquad
 h-b_j\le3D_j\le h-b_j+5 .
\]
The canonical bounds imply \(0\le D_j\le h\); summing gives
\[
 3\sum_{j\in C}D_j\le f(h+5)\le h(f+2)=3h(P-t_R).
\]
The other column caps and the marked-row conditions are proved
in Supplement A. Lemma~\ref{lem:repeat} therefore completes
the original matrix. The general nested construction assumes \(m\ge6\). The supplement
separately handles orders 14 and 17; orders 8 and 11 cannot
have a canonical configuration because \(h\ge12\).
Together with the zero-line branch and the nonzero-margin
construction above, this proves Lemma~\ref{lem:modtwo}.

\begin{lemma}[Order divisible by three, common sum one]\label{lem:modzero}
For \(m\ge2\), every matrix of order \(3m\) whose common sum is one has a signed representation of length at most \(4m\).
\end{lemma}

\paragraph{Directional cuts and the two sign budgets.}
For a matrix with common sum one and \(n=3m\), set
\(W_{4m}(A)\) to mean the existence of signed lists of combined
length at most \(4m\).
The initial and complementary budgets
\[
 (P,Q)=(2m-1,2m+1),\qquad (2m+2,2m-2)
\]
both have total \(4m\) and \(P-Q\equiv1\pmod3\).
If the initial reserve network of Supplement C is feasible,
the exact repair profile gives \(W_{4m}(A)\). Otherwise, the cut reduction in Supplement C
gives a forward or backward certificate for \(A\) or its
transpose. With \(C\) the columns of label two and \(R\)
the nonzero-label rows having the word two on \(C\) and
one elsewhere, \(f=|C|\equiv1\pmod3\), \(f\ge1\), and
\(h=|R|\ge2f+1\). The certificate includes its orientation and charge inequalities.

Supplement B first treats the one-marked-row case, the two-
and three-marked-row cases for \(f=1\), and orders six and nine.
For forward certificates it then constructs the marked
selections and allocates repairs under the stronger outside
support bounds; the exceptional case with no available repair
slot is handled explicitly. A forward certificate with zero
exceptional resource is reduced on the same matrix to a
backward certificate.

For a backward certificate the charge resource is
\[
 0\le\sum_{i\notin R}(g_i-1)\le h-2f-3 ,
\]
where \(g_i\) is the marked-row charge defined in Supplement C.
Supplement B admits the zero distinguished block and genuine
surplus cases directly, and also the low-zero singleton
configuration. On the remaining marked rows, the complementary
positive budget is used. The construction fixes row plans
and column reserves before trying the residual circulation.
If \(a_{T_*j},b_{T_*j}\) count outside ones and twos in a set
\(T_*\) of active rows and \(\nu_{ij}\) is the already fixed
one boost, the actual cut contribution is
\[
 \widehat g_j=\min\{H_j,a_{T_*j}-\textstyle\sum_{i\in T_*}\nu_{ij}
                   +\min(2b_{T_*j},B_j)\}.
\]
Here \(H_j,B_j\) are total and two-category residual caps,
\(d_i\) the remaining demand, \(\lambda_i\) its mandatory
minimum and \(R_0\) the reserve sum.
The two required families are
\[
 \sum_{j\notin C}\widehat g_j\ge\sum_{i\in T_*}\lambda_i,
 \qquad
 \sum_{j\notin C}\widehat g_j+3R_0\ge\sum_{i\in T_*}d_i .
\]
If both hold for every subset, integral flow, category
rounding and the repeated-row lemma give the result.
Otherwise, discard rows with zero corresponding demand from
a failed subset, preserving its strict deficiency. The resulting
subset and actual placements are retained. The opposite-sign
construction uses this obstruction to choose balanced repairs and prove both upper
and lower cuts of the negative factor. Supplement B treats
\(f\ge4\) and \(f=1\) separately, including the small-subset
arithmetic certificate and the special order-fifteen case
for which the extra reserve must be switched off before
choosing the reserves. Since \(f\equiv1\pmod3\), this exhausts the cases and proves
Lemma~\ref{lem:modzero}.

\begin{figure}[htbp]
\centering
\renewcommand{\arraystretch}{1.35}
\setlength{\tabcolsep}{6pt}
\begin{tabular}{c|c|c|c}
Order & $s=0$ & $s=1$ or $2$ & Sharp bound\\ \hline
$3m$ & Zero-sum lift & Directional cuts & $4m$\\
$3m+1$ & Zero-sum lift & Two matchings & $4m+2$\\
$3m+2$ & Nested / zero-line cuts & One matching & $4m+3$
\end{tabular}
\caption{Coverage of the upper-bound argument for \(m\ge2\).
Every entry gives a sufficient construction for its case.
The directional branch uses both sign budgets, with a bounded arithmetic certificate for the small mandatory subsets.
Negation exchanges the common sums one and two.
The lower-bound constructions in Proposition~\ref{prop:lower} attain the rightmost values.}
\label{fig:coverage}
\end{figure}

\paragraph{Conclusion of Theorem~\ref{thm:main}.}
For orders congruent to one, apply Proposition~\ref{prop:modone}; for orders congruent to two, apply Lemma~\ref{lem:modtwo}. For \(n=3m\), use Lemma~\ref{lem:zero} for common sum zero, Lemma~\ref{lem:modzero} for common sum one, and negation for common sum two. In every case the bound is \(\ceil{4n/3}\); Proposition~\ref{prop:lower} attains it. 

\section{The original question in the small orders}\label{sec:small}
\begin{corollary}[Myerson's bound in all positive orders]\label{cor:myerson}
For every positive integer \(n\) and every semi-magic matrix \(A\) of order \(n\) over \(\F\), \(\beta(A)\le\ceil{3n/2}\).
\end{corollary}
\begin{proof}
For \(n\ge6\) use the main theorem. For \(n=1,2\) use the single permutation or the two permutations, respectively (an order-two semi-magic matrix has the form \(\left(\begin{smallmatrix}a&b\\b&a\end{smallmatrix}\right)\)). For \(n=3,4,5\) with common sum zero, Lemma~\ref{lem:zero} gives \(4,6,8\). Negation reduces the other sums to one. For \(n=3\) use lower representatives \(0,-2,-1\) and the fractional target \(1/n\) in each cell: choose \(x=(1/n-L_a)/3\). By category rounding the line sum of the lift is one. The total upper count is \(T=(2k_1+k_2+1)/3\). If \(u_0=0\), the positive subtotal is \(T+u_2\le3\): the possible residue counts for common sum one have \((k_1,k_2)=(1,0),(2,1),(0,2)\). In the middle case \(u_2\le1\); in the last case \(T=1\) and \(u_2\le1\). If \(u_0=1\), the possibilities are \((1,0)\) or \((0,2)\), \(T=1\), \(u_2=0\); the positive subtotal \(T+u_2+2u_0\) is at most three. Budget \(3,2\) suffices. For \(n=4\) choose integer line sum \(4\) and lower representatives \(0,1,-1\). The fractional target is \(1\), so the lower-choice probabilities on twos are \(1/3\). There are at most three twos on any line; the rounded negative count is at most one. Pad to budgets \(5,1\). For \(n=5\) choose line sum \(-2\), lower representatives \(-3,-2,-1\), fractional choices \((-2/5-L_a)/3\). The number \(v\) of lower zero choices is at most one, and \(v=0\) if \(k_0=0\). The positive subtotal is \((2k_1+k_2-2)/3+v+u_2\), with \(u_2\le\ceil{k_2/3}\). Since \(\ceil{k_2/3}\le(k_2+2)/3\), this is at most \(2(5-k_0)/3+v\le11/3\), hence at most three. Pad to budgets \(3,5\).
\end{proof}

\section{A full-line obstruction for zero common sum}\label{sec:full-line-obstruction}
The exact maximum does not by itself describe the matrices attaining it. In orders \(n=3k+2\) it equals \(4k+3\). A \emph{full line} is a row or column containing no zero entry; each row and each column is counted once.
\begin{theorem}\label{thm:full-line-obstruction}
Let \(A\in\F^{n\times n}\) have order \(n=3k+2\), \(k\ge2\), and common sum zero. If \(A\) has at most four full lines in total, then \(\beta(A)\le4k+2\). Consequently any such zero-common-sum matrix with \(\beta(A)=4k+3\) has at least five full lines.
\end{theorem}
The proof constructs two integer occurrence matrices with common line sum \(2k+1\), using balanced bipartite flow when feasible and repairing the three- and four-template-row obstructions otherwise. See the complete classical proof in \hyperlink{full-line-proof}{\mbox{the mathematical supplement}}. This gives a necessary condition, not a classification, and it makes no claim that five full lines suffice. The accompanying formal verification applies to the earlier exact maximum theorem; this new obstruction is proved in the supplement and is not included in that verification.

\begin{samepage}
\section{Equality in a mixed-row family and an inverse-stability obstruction}
The next result gives equality on a specified family rather than on the entire space. In the following statement \(2\) is the class \(-1\) in \(\F\).
\begin{theorem}[Mixed rows of order \(3k+2\)]\label{thm:mixed-hub}
Let \(n=3k+2\), \(k\ge2\). Form \(A\) from \(a\) rows \((1,\ldots,1,2)\), \(b\) rows \((2,\ldots,2,1)\), and \(z\) zero rows, where \(a,b>0\), \(a+b+z=n\), and \(a\equiv b\pmod3\). Then \(\beta(A)=4k+3\) if \(z=0\) or \(\max(a,b)>2k+1\), and \(\beta(A)=4k+2\) otherwise.
The same conclusion holds after row and column permutations, transposition, and global negation.
\end{theorem}
\end{samepage}
The case \(a=b=1\) and the two-row matrix in the next theorem are the respective cases of \"Ozt\"urk's single-hit lower-bound construction~\cite[Section~3]{ozturk}. Here we classify the entire stated mixed-row family and bound the distance of the second matrix from all extremizers.

For a second application let \(\mathcal E_n\) be the set of matrices attaining the exact maximum (over all common sums). Write \(d_{\mathrm{line}}(A,B)\) for the maximum Hamming distance of corresponding rows and corresponding columns.
\begin{theorem}[Inverse stability fails in max-line Hamming distance]\label{thm:inverse-line}
For \(n=3k+1\), \(k\ge2\), let \(A\) have rows \((1,\ldots,1,0)\), \((2,\ldots,2,0)\), and \(n-2\) zero rows. Its support is two terms below the unrestricted maximum: \(\beta(A)=4k\). Nevertheless
\[
 \min_{B\in\mathcal E_n} d_{\mathrm{line}}(A,B)
 \ \ge\ \left\lceil\frac{n-1}{2}\right\rceil .
\]
\end{theorem}
Thus a dimension-independent bound depending only on the support defect is impossible in this metric. Even \(d_{\mathrm{line}}/n\) need not tend to zero when the normalized support defect tends to zero. This does not address total-entry Hamming distance or other notions of inverse stability. See the classical proofs of the \hyperlink{mixed-row-proof}{mixed-row classification} and the \hyperlink{inverse-line-proof}{inverse obstruction}. These extensions are not part of the accompanying formal verification.

\paragraph{Availability.} Source archive: both languages, supplement, formal proof, checker and reproduction instructions; see the \href{https://github.com/TimurAutomation/myerson-permutation-matrix-support}{companion repository}~\cite{myerson-formal-software}.

This work was carried out with substantial assistance from GPT-6.2.
\par\noindent\textit{License:} \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0 International}.

\begingroup\small
\par\noindent\begin{minipage}{\linewidth}

\end{minipage}\par
\endgroup

\clearpage\phantomsection\hypertarget{myerson-supplement}{}\pdfbookmark[0]{Mathematical supplement}{myerson-supplement-bookmark}
\begin{center}\vspace*{-3mm}{\fontsize{18}{22}\selectfont\bfseries Mathematical supplement: Sharp permutation-matrix support of semi-magic matrices over the field of three elements\par}\vspace{2mm}{\normalsize Timur Bakhodirkhodzhaev\par}\vspace{1mm}{\small \href{https://orcid.org/0009-0009-0068-8582}{\underline{ORCID}}\quad 16 December 2026\quad\href{https://doi.org/10.5281/zenodo.25262539}{\underline{DOI}}\par}\end{center}\vspace{1mm}
This supplement contains the detailed proofs for the two upper-bound
lemmas of the accompanying article. We use its definitions of
semi-magic matrices over \(\F\), signed lists with budgets \(P,Q\),
category rounding, the exact repair profile and repeated-row
completion. References to numbered lemmas, equations (1) and (C),
Section 3 and Figure 3 are to the article. References to Sections A--C
and named cut equations are internal to this supplement.
The article proves the nonzero-margin branch in order \(3m+2\);
Section A completes the zero-margin branch, Section B proves the
directional bound in order \(3m\), and Section C derives the
reserve-network certificates used by both.

\noindent\textbf{Proof roadmap.} Companion article: \hyperlink{myerson-article}{\texttt{Article.en.pdf}}. For the common definitions and repair profile see Section 3 of the article. Start with \hyperref[sec:cut-data]{Section C} (certificate derivation), then read \hyperref[sec:supp-modtwo]{Section A} (Lemma 10) or \hyperref[sec:supp-modzero]{Section B} (Lemma 11). In B the common flow conditions precede the forward and backward constructions; the \hyperref[sec:backward-common]{factor preparation} and \hyperref[sec:complement]{complementary-cut lemma} connect the terminal cases. 

This work was carried out with substantial assistance from GPT-6.2.
\noindent\textit{License:} \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0 International}.

\appendix
\section{Orders congruent to two: zero common sum}\label{sec:supp-modtwo}
For \(n=3m+2\), \(m\ge2\) and common sum zero, use equal budgets
\((2m+1,2m+1)\) or asymmetric budgets \((2m,2m+3)\),
\((2m+3,2m)\). A zero line is an entire row or column of zeros.
Transposition lets us take a zero row if one exists.
\subsection{The zero-line case}\label{sec:zero-line}
Suppose, after transposition if necessary, that row \(i_0\) is zero.
Write \(P_0=Q_0=2m+1\), \(\mu=(0,2,1)\), and let \(z_\ell,b_\ell\)
count the zeros and twos on line \(\ell\). Put
\(t^0_\ell=\sum_\ell\mu(A_{ij})/3\).
The zero common margin makes these integers, and
\[
 3(P_0-t^0_\ell)=2z_\ell+b_\ell-1\ge0.
\]
Indeed an all-one line has the wrong margin. Use the factor network of
Section~3, with fixed degree \(t^0_\ell\), two-category
cap \(P_0-t^0_\ell\), unit capacities on nonzero cells, and return
capacity \(2D\), where \(D=\sum_i t^0_i=\sum_j t^0_j\).
An integral circulation gives the centered signed lists with zero repairs.

Otherwise the incoming-upper minus outgoing-lower cut difference is
negative. The mixed-terminal cuts are nonnegative for the same reason
as in Section~\ref{sec:cut-data}. For the other cuts use the
normalization there, with \(k=0\) and fixed line degrees, transposing
when both terminals are absent. With labels \(r_i,c_j\in\{0,1,2\}\)
the normalized deficit is a negative integer \(L_0\).
The row and column costs for labels \(0,1,2\) are
\(t^0_\ell,P_0-t^0_\ell,0\); the normalized cell cost is \(\chi\)
of Section~\ref{sec:cut-data}. By its cell identity,
\[
 3L_0=S_0-N_1(r)-N_1(c),\qquad
 S_0=\sum_{i,j}\{\rho(A_{ij},r_i,c_j)
       +2[A_{ij}=0]([r_i=1]+[c_j=1])\}.
\]
Here \([E]\) denotes the indicator of \(E\). This follows by summing
the cell identity using \(3t^0_\ell=\sum_\ell\mu\) and
\(3(P_0-t^0_\ell)=\sum_\ell(2-\mu)-1\), and subtracting \(3D\).
The zero cell costs in the label-\((1,1)\) rectangle are four;
each nonzero cell there costs at least one. All other costs are
nonnegative, so \(S_0\ge N_1(r)N_1(c)\). If both counts are positive,
\(3L_0\ge-1\), since \(ab-a-b=(a-1)(b-1)-1\).
Thus one label vector has no ones. Transpose if needed so that
\(c_j\in\{0,2\}\); the score \(S_0\) is symmetric under this
transposition.

Put \(C=\{j:c_j=2\}\), \(v_j=1+[j\in C]\), and let \(R\) be
\emph{all} rows equal to \(v\), \(h=|R|\). The contribution of a row
of label \(p\) to \(S_0-N_1(r)\) is
\[
 s_i=\sum_j\rho(A_{ij},p,c_j)+(2z_i-1)[p=1].
\]
For \(p=1\), the nonzero-cell costs count exactly the mismatches
with \(v\); a row with a zero has \(s_i\ge1\). For \(p=0,2\)
all contributions are nonnegative. Hence \(s_i\ge-[i\in R]\)
and \(h\ge3\). A repeated row has margin zero, so
\(f=|C|\equiv1\pmod3\); consequently \(1\le f<n\).

Let \(d\) count the zero-free rows. In fact
\(s_i\ge [z_i=0]-2[i\in R]\).
For repeated rows this follows from the preceding bound, and for
rows with zeros it follows from nonnegativity. A zero-free
nonrepeated row of label one differs from \(v\) at least twice:
one mismatch would change the common residue sum. Its score is
therefore at least one. A zero-free row of label zero costs at least
one outside \(C\) (each outside entry contributes its positive
\(\mu\)-mass); one of label two costs at least one on \(C\).
Summation yields \(d+3\le2h\).
This majority of repeated zero-free rows cannot occur in the
transpose of a matrix with a zero row: every transposed row
contains a zero in column \(i_0\).
Thus, in the original orientation, either the centered budget
succeeds or there are \(h\ge3\) equal zero-free rows with \(d+3\le2h\).

\paragraph{Zero lines: choosing repairs and a preliminary selection.}
In the latter case we will use \(P=2m+3,Q=2m\), possibly
after negating \(A\). Let \(U_2\) and \(J_2\) be the rows and columns
with at least two zeros. Every column has at least one zero.
We construct disjoint row sets \(R,U\), a column set \(J\) with
\(|U|=|J|\), and a binary array \(H\) of preselected cells, as follows.

If \(J_2\ne\varnothing\), set \(q=\min(|U_2|,|J_2|)\).
All zero rows can be included in a \(q\)-element subset \(U\) of
\(U_2\): if there is just one zero row then \(q\ge1\); if there are
at least two then \(J_2\) is the entire column set.
Choose any \(q\)-element subset \(J\) of \(J_2\), and let \(H=0\).
Every row outside \(R\cup U\) has at most one zero outside \(J\):
if \(q=|U_2|\) it has at most one zero anywhere, while if
\(q=|J_2|\) every zero of a nonzero row is in \(J_2\), owing to row
\(i_0\). Negate \(A\) if necessary so that the repeated word has
twos on at most half the columns outside \(J\). This preserves all
zero sets, and interchanges ones and twos.

If \(J_2=\varnothing\), each column has exactly one zero and every
row other than \(i_0\) is zero-free. Negate if necessary so that the
repeated word has at most \(n/2\) twos. Its number of twos is
congruent to one modulo three, so choose a column \(j_0\) with
\(v_{j_0}=2\). The number of ones in that column is congruent to
\(2(n-1)\equiv2\pmod3\), hence at least two. Preselect two distinct
ones in this column, defining \(H\) to be their indicator.
Neither selected cell lies in a row of \(R\) or in row \(i_0\). Set \(U=\{i_0\}\),
\(J=\{j_0\}\). Removing one two from the repeated word leaves
at most half the outside columns equal to two, since
\(2(f-1)\le n-2<n-1\).

In either case let \(T\) be the remaining rows,
\(O=J^c\), \(F=\{j:v_j=2\}\), \(C=F\cap O\),
\(L=|T|\), \(f=|C|\), and \(e=d-h\). Then
\[
 |O|=h+L,\quad 2f\le h+L,\quad 0\le e\le h-3 .
\]
Each row of \(T\) has at most one zero in \(O\); \(U\) contains only
rows with at least two zeros. The array \(H\) is supported on ones
in \(T\times(J\cap F)\), with row degrees at most one and column
degrees at most three. For every \(j\in J\) either \(z'_j\ge2\)
or \(v_j=2\) and \(\sum_i H_{ij}\ge2\).

We claim that there is a binary selection \(B\), supported on
nonzero entries, whose row degrees are three on \(T\) and zero
elsewhere. Write
\[
 E_j=\sum_i B_{ij},\qquad E^2_j=\sum_{i:A_{ij}=2}B_{ij}.
\]
It can be chosen so that
\[
 \begin{gathered}
 E_j\le h,\quad E^2_j\le3,\qquad
 \sum_{j:A_{ij}=2} B_{ij}\le2\quad\text{if }z_i=0,\\
 j\in J\ \Longrightarrow\
 E^2_j=0,\quad(z'_j\ge2\ \text{or }(v_j=2,\ E_j\ge2)),\\
 \sum_{j\in F}E_j\ge3f-2h .
 \end{gathered}
\]
If \(L=0\), use \(B=0\). There are no preselected cells; the
column conditions hold, and \(2f\le h\) implies \(3f\le2h\).
Otherwise take \(M=\max(4,L+1)\le h+L=|O|\).
Choose an \(M\)-element subset \(S\) of \(O\) containing
\(\min(M,f)\) columns of \(C\).
Each active row \(i\in T\) has at least \(M-1\) nonzero cells in
\(S\); choose exactly \(M-1\) of them. Give each chosen cell
fractional weight \((3-\sum_j H_{ij})/(M-1)\) and give all
others weight zero. These weights are in \([0,1]\), have the
required integral row totals \(3-\sum_jH_{ij}\), and column
totals at most \(3L/(M-1)\le3\).
Integral bipartite flow gives a binary array on the same allowed
cells with these row totals and column caps three. Add \(H\) to
it; the supports are disjoint. Call the resulting array \(B_0\).

Correct any zero-free row selecting three twos by moving one
selected two to an unselected one in that row. Such a one exists:
an all-two row has the wrong margin, and the three selected
cells were all twos. This preserves row totals and nonzero support,
never increases a two-selection and never removes a preselected
one. There are at most \(e\) corrected rows, since the rows in
\(R\) have no selections. Thus the resulting \(B\) has
\(E_j\le3+e\le h\), two-degrees at most three in each column,
and the desired two-degree and repair-column constraints.
The total load of \(B_0\) is \(3L\); outside \(F\) it is at most
\(3(M-\min(M,f))\), since \(H\) is supported in \(F\).
Each correction loses at most one unit from \(F\).
Consequently
\[
 \sum_{j\in F}E_j\ge 3L-3(M-\min(M,f))-e .
\]
When \(3f\le2h\) the last required inequality is automatic.
Otherwise \(h<3L\) follows from \(2f\le h+L\).
For \(L\ge3\), \(M=L+1\); if \(f\le M\), the right-hand side is
\(3f-3-e\ge3f-2h\). If \(f>M\), it is \(3L-e\), and
\(3f\le3(h+L)/2<h+3L\) with \(e\le h\) gives the result.
For \(L=1,2\), \(h\ge3\), \(h<3L\) and
\(2h<3f\le3(h+L)/2\) leave only
\((L,h,f)=(2,4,3)\). Then \(M=4,e\le1\) and the displayed
lower bound is at least two, which is \(3f-2h\).
This completes the construction of \(B\).

\paragraph{Zero lines: distributing the residual over repeated rows.}
For a row put \(u_i=[i\in U]\), and for a column \(u'_j=[j\in J]\).
They are balanced: \(\sum_i u_i=\sum_j u'_j\).
Use the positive budget \(P=2m+3,Q=2m\) and the corresponding
target \(t_\ell=(\sum_\ell\mu+3)/3\). Put
\[
 D_j=3(1-u'_j)-E_j,\qquad
 x_{ij}=\frac{\mu(A_{ij})+B_{ij}+[i\in R]D_j/h}{3}.
\]
The total load of \(B\) is \(3L\), hence
\(\sum_jD_j=3(n-|J|-L)=3h\).
Since \(0\le E_j\le h\) and \(h\ge3\), we have
\(-h\le D_j\le h\). On repeated rows \(\mu\in\{1,2\}\)
and \(B=0\), while on other rows \(B\) is binary and supported
on nonzero cells. Therefore \(0\le x_{ij}\le1\), with zero
on every zero entry of \(A\).
Summing over a row gives \(t_i-u_i\): a row of \(R\) receives
three units of residual numerator, a row of \(T\) three units
of \(B\), and a row of \(U\) neither. Summing over a column gives
\(t_j-u'_j\), by the definition of \(D_j\).

It remains to check the two-category caps of the exact profile
with \(U_\ell=u_\ell,V_\ell=0\). On any line
\[
 3(P-t_\ell)=b_\ell+2z_\ell+2.
\]
In a row of \(R\), three times the fractional two-subtotal equals
\(b_i+\sum_{j\in F}D_j/h\).
The bias bound gives \(\sum_{j\in F}D_j
=3f-\sum_{j\in F}E_j\le2h\), as required.
In a row of \(T\), the corresponding numerator is
\(b_i+\sum_{j:A_{ij}=2}B_{ij}\).
The extra term is at most two if the row is zero-free and
at most three otherwise, so it is at most \(2z_i+2\).
In a row of \(U\) it is zero, which is at most \(2z_i+2-6\)
since \(z_i\ge2\).
For a column the extra term is \(E^2_j+[j\in F]D_j\).
Outside \(J\) this is at most three: if \(j\in F\) it is
\(E^2_j+3-E_j\le3\); otherwise \(E^2_j\le3\).
Every column has \(z'_j\ge1\), so the bound \(2z'_j+2\) holds.
Inside \(J\), \(E^2_j=0\) and the term is
\(-[j\in F]E_j\). If \(z'_j\ge2\) it is at most zero and
thus at most \(2z'_j+2-6\). If \(z'_j=1\), the construction
ensures \(j\in F,E_j\ge2\), giving the required bound \(-2\).
We have proved the caps \(y_\ell\le P-t_\ell-2u_\ell\) on
every line.

The category-rounding lemma preserves the integral line degrees,
the zero cells and the integral upper caps on residue-two
subtotals. The rounded binary array, with balanced repairs
\(U=u,V=0\), satisfies the exact profile
(1). Lemma~5 yields signed lists
of lengths \(P,Q\), totaling \(4m+3\).
Negation exchanges the two signed lists and transposition
transposes their permutations. This completes the zero-line
case in every order \(3m+2\), \(m\ge2\), independently of
the remaining nonzero-line constructions.

\subsection{Nesting of opposite certificates}\label{sec:nested-reduction}
Suppose no line is identically zero. Apply the asymmetric reserve
network of Section~\ref{sec:cut-data}, with budgets \(2m,2m+3\),
to both \(A\) and \(-A\) (represented again by residues).
A successful circulation for either matrix gives the desired bound.
Otherwise each matrix has a weak certificate, on rows or columns,
by the arithmetic reduction of Section~\ref{sec:cut-data}.

The certificates cannot be on the same axis. Indeed, each repeated-row
set is a strict majority of the same set of zero-free rows, since
negation preserves zeros. Thus the sets intersect. In a common row,
the two distinguished-column sets must be complementary, because
negation interchanges ones and twos. If their sizes are \(f,g\),
this gives \(f+g=n\). But the respective repeated-row counts are
at least \(3f,3g\) and at most \(n\), a contradiction.
The column case follows by transposition.

After transposition if needed the certificates are for \(A\) and
\(-A^{\mathrm T}\). Write \(C,R\) for the distinguished columns
and repeated rows of the first certificate (only rows of nonzero
label count), and \(T,J\) for the distinguished columns and
repeated rows of the second, viewed respectively as rows and
columns of \(A\). All four sets are nonempty. On \(R\times J\)
the two word constraints give
\[
 [j\in C]+[i\in T]=1 \qquad(i\in R,\ j\in J).
\]
Fixing first one row and then one column shows that either
\(J\subseteq C,\ R\cap T=\varnothing\), or
\(J\cap C=\varnothing,\ R\subseteq T\). In the second case replace
\(A\) by \(-A^{\mathrm T}\), interchanging the certificates;
the first alternative then holds. Negation and transposition
preserve the desired bound. We work in this canonical orientation.

Write \(f=|C|,\ h=|R|,\ g=|T|,\ k=|J|\). The weak certificates give
\(f,g\equiv1\pmod3,\ h\ge3f,\ k\ge3g,\ k\le f\).
In particular \(f\ge4\), \(h\ge12\). Every row of \(R\) is
two on \(C\) and one elsewhere; every column of \(J\) is one
on \(T\) and two elsewhere.

We need two more quantitative consequences of the charges.
For a row with nonzero label, each one on \(C\) contributes one
to each of the two sums defining \(g_i\) in
Section~\ref{sec:cut-data}. Its defect therefore dominates the
number of such ones. A row of zero label contributes at most \(f\)
ones there. There is at most one such row, so
\[
 \sum_{i,j}[j\in C,\ A_{ij}=1]\le G+f\le n-2f-1.
\]
For the secondary bound put \(B=-A^{\mathrm T}\), and denote its
row labels by \(u_j\). Call an outside column \(j\notin C\)
a hit if \(A_{ij}\ne0\) for some \(i\in T\), and let \(H\) be the
number of hits. On a hit row of \(B\), the first sum defining
its defect is at least \(h\), because the \(h\) entries from \(R\)
are twos outside \(T\); the second sum plus one is at least two,
because a hit supplies a nonzero entry inside \(T\).
Thus its defect is at least two. In general a nonrepeated row
has a defect of at least one, and a repeated row of nonzero label
belongs to \(J\subseteq C\), so cannot be a hit. For any row \(j\)
of \(B\) we consequently have
\[
 1-2[u_j=0]-[j\in J]+[j\text{ is a hit}]
 \le [u_j\ne0]g_j(B).
\]
For a zero label this follows simply because the left side is
nonpositive. Summing and using the second certificate gives
\(n-2N_0(u)-k+H\le G(B;u,v)\le n-3g-1\).
Since \(N_0(u)\le1\),
\[
 H=|\{j\notin C:\exists i\in T,\ A_{ij}\ne0\}|
 \le k-3g+1.
\]
These two bounds concern the actual entries, not freely
selectable count vectors. Figure~3 displays
the corresponding geometric constraints.

\paragraph{Nonzero lines: exceptional orders.}
The preceding reduction already settles orders eight and eleven,
because a canonical configuration would require \(h\ge12\).
We next dispose of orders fourteen and seventeen. In either
order \(h\ge3f\) and \(f\equiv1\pmod3,\ f\ge4\) force \(f=4\).
The inequalities \(3g\le k\le4\) imply \(g=1\);
write \(T=\{\tau\}\). The hit bound gives \(H\le2\).
Let \(D\) be the number of zero entries of row \(\tau\) outside \(C\).
Then \(D=n-4-H\ge n-6\).
At the \(k\ge3\) columns of \(J\) its entries are ones in \(C\).
Each contributes one to both sums of the defect, and its positive
zero count has \(w(z_\tau)\ge1\). Hence its defect is at least four.

The primary row label of \(\tau\) cannot be zero. Otherwise all
other rows have nonzero labels. At each of the \(D\) zero outside
positions of \(\tau\), at least one other row differs from the
outside word one: if all others were one, the column sum would
be \(n-1\equiv1\pmod3\). For any other row, each column of \(J\)
contains a two, so the second sum defining its defect, plus one,
is at least \(2k+1\ge7\). The total charged defect is
\(G\le n-13\le4\). Thus each of these rows has defect equal to
the first sum, namely its number of nonzero mismatches with the
word plus \(w(z)\). Since \(z\le2w(z)\), the number of outside
mismatches (including zeros) is at most twice that defect.
Summing gives \(D\le2G\le2(n-13)\), contradicting
\(D\ge n-6\) in both orders.

Therefore \(\tau\) is charged and \(4\le g_\tau\le G\le n-13\),
ruling out order fourteen. In order seventeen \(g_\tau=G=4\).
All other charged rows have zero defect and hence equal the
repeated word. Also \(z_\tau\ge11\), so \(w(z_\tau)\ge2\)
(in fact \(2z_\tau-3\lceil z_\tau/3\rceil\ge z_\tau-2\)).
The first sum defining its defect is at least \(k+w(z_\tau)>4\).
The second sum must therefore be three before adding one.
Since the \(k\) ones on \(J\) each cost one, \(k=3\) and
there are no further nonzero entries of \(\tau\) in \(C\).
The hit bound now gives at most one nonzero entry outside \(C\).
The three ones on \(J\) already sum to zero modulo three, so the
row margin forces that outside entry to be zero as well.

There must be a zero-label row \(\eta\ne\tau\): otherwise
all sixteen other rows would equal the word and an outside
column would sum to sixteen, contrary to its margin.
It is unique, and the remaining fifteen rows are the repeated
word. Column margins force row \(\eta\) to be two on \(J\)
and zero elsewhere, since the fifteen equal rows contribute zero
modulo three. We have classified every possible canonical
configuration in order seventeen, up to relabeling.

For completeness the resulting matrix has an explicit feasible
fractional factor with budgets \(P=13,Q=10\) and zero repairs.
Write \(c_j=[j\in C]\), \(b_j=[j\in J]\). Define \(x=F/45\) by
\[
 F_{ij}=\begin{cases}
 45b_j,&i=\tau,\\
 30b_j,&i=\eta,\\
 33-15c_j-2b_j,&\text{otherwise}.
 \end{cases}
\]
Every entry is in \([0,45]\) and vanishes on the zero cells.
The scaled row totals are \(135,90,495\), respectively, giving
targets \(3,2,11\) from \(t_\ell=(\sum_\ell\mu+3)/3\).
Their scaled two-subtotals are \(0,90,66\), respectively, below
the caps \(450,495,90\). The scaled column totals are
\(495-225c_j+45b_j\), giving exactly
\(t_j=11-5c_j+b_j\).
The scaled two-subtotal is \(270c_j\); for \(c_j=0\) the scaled cap
is \(90\), and for \(c_j=1\) it is \(315-45b_j\ge270\).
Thus the fractional selection satisfies all required integral
degree targets and two-category caps. By category rounding and
Lemma~5 it yields signed lists totaling
\(13+10=23=4\cdot5+3\).
This closes every order \(3m+2\) with \(2\le m\le5\).

\subsection{The general nested construction}\label{sec:nested-general}
Assume \(m\ge6\), retaining the canonical sets \(R,C,T,J\) above.
Let \(I=R^c\) be the marked rows, \(r=|I|=n-h\), and \(N=n-f\).
Write \(a_i,b_i,z_i\) for the counts of ones, twos and zeros in
row \(i\), and \(F_i\) for its ones on \(C\).
Let \(q\) count the marked rows with \(a_i\le2\).
Use \(k=|J|\) and \(g=|T|\) as above (the symbol \(k\) here
is a cardinality, not the reserve function \(k(z)\)).
We have \(f\le m\), since \(3f\le h\le n=3m+2\).
Also \(r\ge g\ge1\). Every row of \(T\) has at least \(k\ge3\)
ones, so \(q+g\le r\).

The two arms in the defect of a row are, explicitly,
\[
 F_i+|\{j\notin C:A_{ij}=2\}|+w(z_i),\qquad
 F_i+2|\{j\in C:A_{ij}=2\}|+1.
\]
The first is at least \(N-|\{j\notin C:A_{ij}=1\}|-2\),
by \(w(z_i)\ge z_i-2\). The second, for a row outside
\(T\), is at least \(2k+1\), by the entries in \(J\).
If \(r\ge4\), then \(n-3f\ge r\) and \(n-3f\equiv2\pmod3\),
so \(N\ge2f+5\ge2k+5\).
For a low-one marked row both arms are therefore at least
\(2k+1\): it lies outside \(T\), and has at most two outside
ones. Any other marked row of nonzero label has positive
integer defect, hence at least one.
The assigned lower charge on a low-one row is \(2k+1\),
and on any other marked row it is one. At most one marked row
has label zero, so the sum of assigned charges exceeds the
charged defect \(G\) by at most \(2k+1\).
Summing the lower charges yields
\[
 r+2kq\le G+(2k+1)\le n-3f+2k,\qquad
 2k(q-1)\le h-3f .
\]
Since \(k\ge3\) and \(h-3f\ge0\), this gives
\(6q\le h-3f+6\), including \(q=0\).
Thus \(2q+5\le 2m+3\), using \(h\le3m+2\),
\(f\ge4\) and \(m\ge6\).
If \(r\le3\), we have \(q\le r-g\le2\), giving the same
required bound. These arguments prove the resource inequality
\[
 2q+5\le P,\qquad P=2m+3,\quad Q=2m .
\]

\paragraph{General nested case: rounding the marked twos.}
A low-one marked row is called long when \(b_i\ge3q\);
all other marked rows are called short for this construction.
For every marked two use fractional weight
\[
 \theta_{ij}=\frac13+
 \begin{cases}
 (3-a_i)/(3b_i),& i\text{ is long},\\
 0,&i\text{ is short};
 \end{cases}
\]
set the weight to zero elsewhere. A long row has \(q\ge1\)
and \(b_i>0\). Its increment is at most \(1/(3q)\).
Thus all weights are in \([0,1]\). Long rows have integer
degree \((b_i-a_i+3)/3\) by the margin congruence;
short rows have degree \(b_i/3\).
For each column \(j\), let \(B_j\) be its count of marked
twos; its fractional load is between \(B_j/3\) and
\((B_j+1)/3\), because at most \(q\) rows are long.
For either column block \(K=C,C^c\), the total increment
is at most \(q\), since a long row contributes increment
\((3-a_i)/3\le1\) over all columns.

Use a layered bipartite flow network with an arc from the
source to each marked row, a unit arc for every marked-two
cell to its column, an arc from each column to its block,
and an arc from each of the two blocks to the sink.
On a long row arc impose its exact integral degree; on a
short row arc impose the floor and ceiling of \(b_i/3\).
On a column arc impose bounds
\(\lfloor B_j/3\rfloor,\ \lfloor(B_j+3)/3\rfloor\).
On the block arc, writing \(B_K=\sum_{j\in K}B_j\),
impose bounds
\(\lfloor B_K/3\rfloor,\ \lceil B_K/3\rceil+q\).
Close the network by a sink-to-source arc with bounds
zero and \(n^2\).
The column bound follows from
\((B_j+1)/3\le\lfloor(B_j+3)/3\rfloor\) for integral \(B_j\);
the two block bounds follow from the increment bound \(q\).
Thus the displayed weights satisfy all bounds and conservation. Integral circulation gives binary
marked-two selections \(Y^0\); unmarked rows are zero.
For \(y_i=\sum_jY^0_{ij}\), their guarantees are
\[
 \begin{array}{ll}
 3y_i=b_i-a_i+3,&i\text{ long},\\
 b_i-2\le3y_i\le b_i+2,&i\text{ short},
 \end{array}
\]
and, with \(Y^0_j=\sum_i Y^0_{ij}\),
\[
 B_j-2\le3Y^0_j\le B_j+3,\qquad
 B_K-2\le3\sum_{j\in K}Y^0_j\le B_K+3q+2.
\]
In particular these are simultaneous bounds on actual
bits, not just independently chosen numerical profiles.

\paragraph{General nested case: exact marked-row quotas and trimming.}
Consider one marked row, suppressing its index.
Use \(a,b,z,F,y\) as above, and let \(y_C\) be the number of
its preliminary selected twos in \(C\). In particular
\(F+y_C\le f\), and \(0\le y_C\le y\le b\).
The target \(t=(2a+b+3)/3\) is an integer.
Define
\[
 \begin{aligned}
 Y&=\min\{y,\lfloor(P-F)/2\rfloor\},&
 x&=\max\{F,\min(a,t-Y)\},\\
 U&=\max\{0,t-x-Y\},&
 V&=\max\{0,x+Y-t\}.
 \end{aligned}
\]
We have \(0\le Y\le y\), \(F+2Y\le P\),
\(F\le x\le a\), and \(Y\ge y_C\) because
\(F+2y_C\le2f-F\le P\).
Thus deleting exactly \(y-Y\) of the already selected outside
twos realizes \(Y\), with no change on \(C\).
The quotas \(x\) allow all \(F\) marked ones on \(C\) to be
selected; outside-one routing will be proved separately.
The degree identity \(x+Y=t+V-U\) holds by definition.
To prove the required row cap it suffices to show
\(x+2Y+3U\le P\), since this is precisely
\(Y\le P-t-2U-V\) after using that identity.

For a long row, \(t-y=a\) and
\(3(t+y)=a+2b+6\le2n+6=3P+1\).
As \(t+y\) is integral, \(t+y\le P\).
Consequently \(F+2y\le a+2y=t+y\le P\),
so no trimming occurs and \(x=a,U=V=0\).
The cap follows.

For a short row, the rounding bounds yield
\(3(t+y)\le2a+2b+5\le3P\) and
\(3(t-Y)\ge 2a+1\).
If trimming occurs, \(F+2y>P\), and \(Y=\lfloor(P-F)/2\rfloor\).
Since \(y\ge Y+1\), we get \(t-Y\le P-y-Y\le F\).
In addition, \(t-y<F\), hence
\(2a+1\le3(t-y)\le3F-3\).
It follows that \(a-F\le F-2\). In particular trimming implies
\(x=F\) and \(U=0\).

If \(U>0\), therefore, the row is short and untrimmed,
\(x=a\), \(Y=y\), and \(V=0\).
The inequality
\(3U=2a+b+3-3a-3y\le5-a\) gives \(U=1,a\le2\).
A short low-one row has \(b<3q\), so
\(y\le\lceil b/3\rceil\le q\).
This gives \(x+2Y+3U\le2q+5\le P\).
If \(V>0\), the definition of \(x\) forces \(x=F\), \(U=0\),
so the cap follows from \(F+2Y\le P\).
Also
\(3V=3F-3(t-Y)\le3F-2a-1\le F\).
Finally if both repairs are zero, the cap follows from
\(x+2Y=t+Y\le t+y\le P\).

We have therefore proved all row constraints
\[
 x+Y=t+V-U,\quad Y\le P-t-2U-V,\quad
 0\le U\le1,\quad 0\le3V\le F .
\]
Only short low-one marked rows can have positive \(U\).
A trim implies \(a-F\le F-2\).
For a short row with \(b\le f-2\), \(3y\le b+2\le f\),
so \(F+2y\le5f/3\le P\); long rows were already untrimmed.
Thus no trimming is needed if \(b\le f-2\).

Two further properties are useful for the next network.
If \(a-F\ge F-1\), then
\[
 3(x-F)\ge a-F.
\]
For a long row this follows from \(x=a\).
For a short row both \(a-F\) and \(t-Y-F\) are
at least \((a-F)/3\): for the second use
\(3(t-Y-F)\ge2a+1-3F\ge a-F\).
The definition of \(x\) gives the assertion.

Call a row near the repeated word if it has exactly one zero
in \(C\), one zero outside \(C\), no one in \(C\) and no two
outside \(C\). Such a row has
\(F=0,\ a=n-f-1=3m+1-f,\ b=f-1,\ z=2\).
It is not long since \(a>2\).
As \(f\equiv1\pmod3\), the rounding bounds force
\(y=(f-1)/3\), and the row is untrimmed (directly,
\(2y\le P\)).
Moreover \(t-y=(2a+3)/3\le a\), giving
\(3x=2a+3,\ U=V=0\).
These exact properties also apply to any zero-label marked
row that happens to have this pattern.

On the repeated rows all marked selections and repairs are set
to zero. This proves existence of the entire marked-row
profile, including simultaneous preliminary column and block
bounds and the restrictions on actual trimming. It does not
yet assign column repairs or prove that the outside-one quotas
can be routed; those are the next two admissions.

\paragraph{General nested case: remaining resource inequalities.}
Keep \(r=n-h,\ N=n-f\) and the number \(q\) of low-one
marked rows. From the first resource argument we also have
\[
 N-3q\ge7,\qquad 3N-2k-9q\ge13.                    \tag{R}
\]
Indeed, if \(r\ge4\), then \(6q\le h-3f+6\), giving
\(N-3q\ge(n+f)/2-3\) and
\(3N-2k-9q\ge3n/2-f/2-9\), since \(h\le n\) and \(k\le f\).
These lower bounds suffice using \(n=3m+2,\ 4\le f\le m,\ m\ge6\).
If \(r\le3\), then \(q\le2\). The bounds are then at least
\(2m-4\) and \(4m-12\) respectively; for \(m\ge7\) these
suffice, and for \(m=6\) use \(f=4,\ k\le4\) directly.

Let \(\nu\) count the near marked rows defined above, and
\(r_0=r-\nu\). Call a marked row bad if it is outside \(T\)
and its outside-one count is at most \(F_i-2\). Write \(b_*\)
for the number of these bad rows. In the case \(h<P\) we claim
\[
 h-r_0\ge3f-1,\qquad h-r_0\ge g+3b_*+8.            \tag{G}
\]
Here \(r\ge m\ge6\) and \(r>f\), because \(h\le2m+2\)
and \(3f\le h\) give \(f<m\).

We justify the row charges needed for (G).
A row in \(T\) has at least \(k\) ones in \(C\), and at
least one outside zero: there are at most \(k-3g+1\)
outside hit columns. Its defect is therefore at least \(k+1\).
Every row in \(T\) is marked and is not near. For a row
outside \(T\), the second defect arm is at least \(2k+1\).
A charged marked row outside \(T\) has a defect of at least one.
If its defect equals one, its first arm is one. With no
zeros this would give exactly one nonzero mismatch from the
repeated word, impossible by the margin congruence. With a
positive number of zeros, \(w(z)\ge1\), and \(w(z)=1\) only
for \(z=2\). Thus there are precisely two zeros and no nonzero
mismatches. They must occupy one position in each block,
since deleting two equal nonzero residues would change the
margin. This is precisely a near row. All other charged
marked rows outside \(T\) have a defect of at least two.

A bad row is not near. Its first defect arm is at least
\(N-F_i\ge n-2f\ge 2k+1\), using \(r>f,\ h\ge3f\);
its second arm is at least \(2k+1\) as well.
Hence, assigning ordinary marked rows a charge two, near
rows a charge one, and adding \(k-1\) on the rows of \(T\),
the lower charges are valid on every charged row.
The one possible zero-label row can cost at most \(k+1\)
in these assigned charges. Consequently
\[
 2r-\nu+(k-1)g\le G+k+1.
\]
If we add a further \(2k-1\) units of charge on each bad row, the same
argument gives
\[
 2r-\nu+(k-1)g+(2k-1)b_*\le G+2k+1.
\]
Here the bad rows are disjoint from \(T\) and from the near
rows. Using \(G\le n-3f-1\), we obtain
\[
 \begin{aligned}
 h-r_0&\ge3f+(k-1)g-k,\\
 h-r_0&\ge3f+(k-1)g+(2k-1)b_*-2k.
 \end{aligned}
\]
The first bound implies \(h-r_0\ge3f-1\).
If \(b_*=0\), this also implies \(h-r_0\ge g+8\)
since \(f\ge4,\ 3g\le k\le f\).
If \(b_*\ge1\), subtracting \(g+3b_*+8\) from the
second lower bound gives
\[
 3f+(k-2)g+(2k-4)b_*-2k-8
 \ge 3f+k-14\ge0 .
\]
This proves (G).

\paragraph{General nested case: capacities for balanced column repairs.}
Let \(p\) count the short low-one marked rows; thus \(p\le q\)
and \(p\le r_0\), because near rows have more than two ones.
Write
\[
 U_*=\sum_i U_i,\qquad V_*=\sum_i V_i .
\]
The marked-row quotas and the primary ones bound give
\[
 0\le U_*\le p,\qquad
 0\le3V_*\le n-2f-1.
\]
Let \(D\) be the outside columns on which every row of \(T\)
is zero, and set \(d=|D|\). The secondary hit bound gives
\[
 d\ge N-k+3g-1.
\]
Since \(q+g\le r\) and \(h\ge3f\), this implies \(d\ge q\).
We need the stronger slot inequality \(V_*\le d-U_*\).
If \(h\ge P\), then
\[
 d-U_*\ge h-f-k+4g-1.
\]
Three times this lower bound minus \(n-2f-1\) is at least
\(3h-4f+12g-2-n\), which is positive:
\(f\le h/3,\ g\ge1,\ h\ge2m+3\) give a lower bound
\(5h/3+10-n>0\).
If \(h<P\), (G) gives \(U_*\le r_0\le h-3f+1\).
Thus \(d-U_*\ge r+2f-k+3g-2\ge r+f+1\);
using \(r\ge m\) again gives \(3(d-U_*)\ge n-2f-1\).
Both cases establish the slot inequality.

For each column \(j\) use \(A_j,B_j,Z_j\) for the numbers
of marked ones, twos and zeros. Put \(Y_j=\sum_i Y_{ij}\)
for the trimmed marked-two load, and define the integer
capacity
\[
 c_j^*=\begin{cases}
 0,&j\in C,\\
 P-t_j-Y_j,&j\notin C.
 \end{cases}
\]
For \(j\notin C\), all repeated entries are ones, so the
margin and \(a+b+z=n\) imply
\[
 3t_j=2h+2A_j+B_j+3,\qquad
 3c_j^*=B_j+2Z_j+2-3Y_j .
\]
The preliminary column bound and trimming give
\(3Y_j\le B_j+3\). Therefore \(3c_j^*\ge2Z_j-1\),
so \(c_j^*\ge0\) by integrality. On \(D\) there are at least
\(g\) marked zeros, whence \(c_j^*\ge1\).
If \(g\ge4\), then \(c_j^*\ge3\) on \(D\) as well.

We now prove
\[
 U_*\le\sum_j\lfloor c_j^*/2\rfloor .                \tag{H}
\]
For \(g\ge4\), the sum is at least \(d\ge q\ge U_*\).
The other possibility is \(g=1\), since \(g\equiv1\pmod3\).
If \(p=0\) there is nothing to prove. Assume \(p\ge1\).
Write \(Z=\sum_{j\notin C}Z_j\) for the total outside zeros.
The single row of \(T\) contributes at least \(d\) such
zeros. A short low-one row has at most two ones and fewer
than \(3q\) twos and is disjoint from \(T\); it therefore
contributes at least \(N-3q-4\) outside zeros (a deliberately
weaker lower bound than counting all its possible nonzeros).
All repeated rows are zero-free. Hence
\[
 Z\ge d+(N-3q-4)p .
\]
The preliminary outside-block bound gives
\(3\sum_{j\notin C}Y_j\le\sum_{j\notin C}B_j+3q+2\);
consequently \(3\sum_j c_j^*\ge2Z+2N-3q-2\).
Since \(2\lfloor c/2\rfloor\ge c-1\) for every nonnegative
integer \(c\), and the capacities on \(C\) vanish,
\[
 6\sum_j\lfloor c_j^*/2\rfloor\ge2Z-N-3q-2 .
\]
Subtracting \(6p\) from the last lower bound, and using
\(d\ge N-k+2\), gives at least
\[
 N-2k-3q+2+2(N-3q-7)p
 \ \ge\ 3N-2k-9q-12\ \ge\ 0 ,
\]
where the two inequalities use \(p\ge1\) and (R).
This proves (H), since \(U_*\le p\).

Finally allocate \(U_*\) positive repair units greedily to
columns with capacities \(\lfloor c_j^*/2\rfloor\).
Every integer total from zero to the sum of those capacities
is attainable: fill each successive column up to its cap or
the remaining total, whichever is smaller.
Write the allocations as \(U'_j\). The remaining capacity
\(c_j^*-2U'_j\) is nonnegative. Every column of \(D\) that
has lost all its capacity has consumed at least one positive
unit, so at most \(U_*\) such columns disappear.
At least \(d-U_*\ge V_*\) distinct columns of \(D\) still
have capacity at least one. Select \(V_*\) of them and let
\(V'_j\) be their indicator.
We have constructed actual separately balanced repairs,
with both arrays zero on \(C\), and
\[
 \sum_j U'_j=U_*,\quad \sum_j V'_j=V_*,
 \qquad U'_j,V'_j\ge0,\quad V'_j\le1,\quad
 2U'_j+V'_j\le c_j^* .
\]
This explicit construction proves the feasibility of the column repairs.
The total half-capacity bound alone would not have guaranteed
enough distinct columns for the negative repairs.

\paragraph{General nested case: routing the outside ones.}
For each marked row let \(a_i^{\rm out}=a_i-F_i\) and
\(\xi_i=x_i-F_i\), with \(0\le \xi_i\le a_i^{\rm out}\).
Assign weight \(\xi_i/a_i^{\rm out}\) to every outside-one
cell of that row when \(a_i^{\rm out}>0\), and zero otherwise.
All other cells receive zero. Denote the resulting fractional
array by \(W^*\) and its column sums by \(w_j^*\).
These weights are between zero and one and have exact row
totals \(\xi_i\). For each outside column define the integer
demand
\[
 d_j=t_j+V'_j-U'_j-Y_j .
\]
We will show \(d_j-h\le w_j^*\le d_j\).
This permits rounding on exactly the allowed marked
outside-one cells, with fixed row degrees \(\xi_i\) and
column intervals \([\max(0,d_j-h),d_j]\).

Fix an outside column and abbreviate \(A_j=a\) (its marked-one
count), \(e=\sum_i Y^0_{ij}-Y_j\ge0\), and \(z_*=|\{i:
i\text{ is near and }A_{ij}=1,\ i\notin R\}|\).
There are at most \(r_0\) non-near marked rows, so
\(0\le z_*\le a\), \(a-z_*\le r_0\), and \(a\le r\).
The column target identity, the preliminary column rounding
bounds, and \(V'_j\le1\) give
\[
 3d_j\ge2h+2a-3U'_j,\qquad
 3(d_j-h)\le2a-h+8+3e.                              \tag{O}
\]
Indeed \(3t_j=2h+2a+B_j+3\) and
\(B_j-2\le3(Y_j+e)\le B_j+3\).
Also \(U'_j\le U_*\le q\).

If \(h\ge P\), the repair cap gives
\(d_j=t_j+V'_j-U'_j-Y_j\le P-3U'_j-2Y_j\le h\).
Moreover \(a\le r,\ U'_j\le q\le r-g\), so
\[
 2h-a-3U'_j\ge2h-4r+3g
 =6h-4n+3g>0
\]
using \(h\ge2m+3,\ n=3m+2\). The first inequality of
(O) gives \(d_j\ge a\), and \(0\le w_j^*\le a\)
by the cell weights. This proves both interval bounds.

Suppose now that \(h<P\).
Call a marked outside-one cell exceptional if its row
belongs to \(T\) or is bad as defined in the preceding
resource estimate. Let \(b_j^*\) count such cells in this
column. No row in \(T\) has any trimmed two: it has at least
\(k\) ones in \(C\) and nonzero outside entries only in the
at most \(k-3g+1\) hit columns, so its total number of twos
is at most \(f-k+(k-3g+1)=f-3g+1\le f-2\).
The no-trimming property proved above applies.
Every actual trim therefore occurs in a bad row, because
trimming implies the outside-one count is at most \(F_i-2\).
A trimmed cell is a two, not a one, so it cannot also be
an exceptional one in this same column. A row in \(T\)
contributes at most one to \(b_j^*\) and zero to \(e\);
a bad row contributes at most three to \(b_j^*+3e\);
all other rows contribute zero. Thus
\[
 b_j^*+3e\le g+3b_* .
\]

An ordinary nonexceptional marked outside-one cell has
weight at least \(1/3\), because the row's outside-one
count is at least \(F_i-1\), and its quota was proved to
be at least one third of that count. A near row is neither
in \(T\) nor bad; each of its outside ones has weight
exactly \(2/3+1/(N-1)\) by its explicit quota.
All exceptional weights are nonnegative. It follows that
\[
 3w_j^*\ge a-b_j^*+z_* .
\]
Using \(a-z_*\le r_0\), the bound on exceptional cells
and trims, and (G), we obtain
\[
 2a-h+8+3e\le a-b_j^*+z_* .
\]
Together with (O) this gives \(w_j^*\ge d_j-h\).

For the upper bound, non-near cells have weight at most one,
whereas the near cells have the exact weight just calculated.
Consequently
\[
 3w_j^*\le3a-z_*+\frac{3z_*}{N-1}
           \le3a-z_*+3,
\]
because \(z_*\le r=n-h\le N-1\) follows from \(h\ge3f\).
Since \(h<P\), we have \(r\ge m\ge6\), so the first resource
argument gives \(6q\le h-3f+6\).
Together with \(r_0\le h-3f+1\) from (G), this implies
\[
 2h-r_0-3q-3
 \ge \tfrac12 h+\tfrac92 f-7\ge0 .
\]
In particular \(2h-(a-z_*)-3U'_j-3\ge0\).
The first inequality of (O) now gives
\(3d_j\ge3a-z_*+3\ge3w_j^*\), proving the upper bound.

In both density cases the fractional array is feasible in
a bipartite flow network: source-to-row arcs have fixed
integral degrees \(\xi_i\); only marked outside-one cells
have unit row-to-column arcs; outside-column-to-sink arcs
have the intervals proved above. These intervals are
nonnegative and nonempty because the exhibited fractional
load lies in them. A return arc of capacity \(n^2\) closes
the circulation. Integral circulation supplies a binary
array \(W\) with the same row degrees and with column
residuals \(d_j-\sum_iW_{ij}\) between zero and \(h\).
This proves the last existence admission.

\paragraph{General nested case: completion of the repeated rows.}
On each marked row use the disjoint union of the trimmed
marked-two selections \(Y\), the outside-one selections
\(W\), and every marked one in \(C\). Let \(B\) denote
their binary array, zero on \(R\).
The marked row equations and caps are those already proved.
For an outside column the repeated entries are ones, so
the needed residual degree is
\(D_j=d_j-\sum_i W_{ij}\), between zero and \(h\).
The column two-cap is exactly the proved repair cap:
\(Y_j\le P-t_j-2U'_j-V'_j\), since none of the repeated
entries are twos there.

For \(j\in C\) there is no column repair and no \(W\).
The needed residual is \(D_j=t_j-A_j-Y_j\);
all repeated entries are twos.
As the preliminary selections on \(C\) were not trimmed,
\(B_j-2\le3Y_j\le B_j+3\).
Using \(3t_j=h+2A_j+B_j+3\) gives
\[
 h-A_j\le3D_j\le h-A_j+5 .
\]
Here \(A_j\le h\): if \(h\ge P\) then
\(A_j\le r\le m-1<h\), while if \(h<P\) there are no
near ones in \(C\), so \(A_j\le r_0\le h-3f+1\).
Since \(h\ge12\), the displayed bounds imply \(0\le D_j\le h\).
The total two-degree required on this column is
\(Y_j+D_j=t_j-A_j\).
It is at most \(P-t_j\): writing \(Z_j\) for the marked zeros
and using \(h+A_j+B_j+Z_j=n\) gives
\[
 3(2t_j-A_j-P)=1-A_j-2Z_j\le1 .
\]
The left side is an integer multiple of three and is
therefore nonpositive.

All repairs on the repeated rows vanish; the repairs are separately
balanced. The repeated-word target is \(t_R=(2n-f+3)/3\). Since \(3(P-t_R)=f+2\) and \(h\ge3f\),
\[
 3\sum_{j\in C}D_j\le f(h+5)\le h(f+2).
\]
The marked row conditions, column intervals and two caps proved
above are exactly the remaining hypotheses of Lemma~6.
It gives signed lengths \(P=2m+3,Q=2m\).

This completes the general nested case for all \(m\ge6\).
Together with the exceptional orders and the zero-line
case, the preceding classical arguments establish the
zero-common-margin branch of order \(3m+2\).
The nonzero-common-margin branches were proved in the accompanying
article. This proves Lemma~10 together with that argument.

\section{Orders divisible by three: directional cut admissions}\label{sec:supp-modzero}

\subsection{Common flow and row-recovery conditions}\label{sec:common-tools}
In the integral-capacity network let \(d_i\) be the capacities
of all source-to-row arcs, and \(c(J)\) the minimized internal
cut capacity for source-side rows \(J\), excluding source arcs.
One integral flow meets integral minima \(0\le\lambda_i\le d_i\)
and total \(\ge\sum_i d_i-L\), \(L\ge0\), precisely when
\[
 c(J)\ge\sum_{i\in J}\lambda_i,\qquad
 c(J)+L\ge\sum_{i\in J}d_i\quad\text{for all }J .
 \tag{B-flow}\label{eq:common-flow}
\]
These are the cut criteria for saturating the minima and for
the required total, respectively. Saturate the minima first,
restore capacities \(d_i\), and augment to a maximum flow.
Simple augmenting paths never return to the source, preserving
the minima. Likewise, if the forward network can saturate row
supplies and its reverse can saturate column minima, reverse
the latter partial flow and augment to full row supply.
No simple augmenting path leaves the sink, so column minima hold.

\paragraph{Positive row recovery.}
Let \(n=3m,\ P=2m+2,\ Q=2m-2\), and take a row of common
sum one modulo three, with counts \(a_1,b_1,z\) of ones, twos,
zeros and integral target \(t=(2a_1+b_1+4)/3\).
For rounded degree \(s\) and one subtotal \(x\), fix a nonnegative
integer \(V\) and put \(U=t+V-s\). The degree equation in (1)
is then automatic; its remaining row conditions are equivalent to
\[
 U\ge0,\qquad s+x\ge3(t+V)-P .
 \tag{B-row}\label{eq:common-row}
\]
For \(V=0,\ t-k\le s\le t\), \(k\) integral and nonnegative,
a scaled fractional one subtotal \(\ge2a_1+c\) suffices if
\(c\ge2-2z+3k\): rounding gives
\(x\ge\lfloor(2a_1+c)/3\rfloor\ge2t+k-P\).
Here \(3(2t+k-P)=2a_1+2-2z+3k\).
Thus use \((k,c)=(0,2)\) for \(z=0\), \((0,0)\) for \(z\ge1\),
\((1,1)\) for \(z=2,3\), and \((2,0)\) for \(z\ge4\).
An exactly filled trimmed row with \(V=0\) also works
if its two subtotal is at most \(\lceil b_1/3\rceil\),
since \(3(P-t)=b_1+2z+2\). For \(V>0\), selecting only
\(t+V=F\le P\) ones suffices. No construction-specific
charge inequality is needed for these local implications.

\subsection{Orders divisible by three: directional reduction}\label{sec:directional}
For integer representatives of \(A\), write \(W_K(A)\) for the existence of signed permutation lists with combined length at most \(K\), in the sense of Lemma~2. The initial network uses \(P=2m-1,Q=2m+1\), whose line difference is \(-2\equiv1\pmod3\). The complementary budget \(2m+2,2m-2\) has the same total and difference \(4\equiv1\pmod3\). Thus a failure of the first budget does not exclude the second. The reserve network of Section~\ref{sec:cut-data} uses the initial budget. Its exact cut theorem yields either \(W_{4m}(A)\), or a deficient-cut certificate with row and column labels \(r_i,c_j\), for \(A\) or its transpose. Transposition does not change the desired bound. Here \(c_j\in\{0,2\}\), \(r_i\in\{0,1,2\}\), and at most one row label is zero. Set \(C=\{j:c_j=2\}\), \(f=\card C\), and let \(R\) consist of the rows of nonzero label whose word is two on \(C\) and one elsewhere. Put \(h=\card R\) and call the other rows marked. The certificate implies \(f\equiv1\pmod3,\ f\ge1,\ h\ge2f+1\). It also includes a directional cut inequality and a bound on the total row charge. These conditions are part of the certificate, not additional assumptions on the input matrix. The charge and density inequalities, with their precise cell costs and zero counts, are written in Section~\ref{sec:cut-data}. The forward and backward inequalities distinguish which directed capacity inequality has failed; the forward case retains an extra reserve in the outside columns. The reduction must preserve this orientation. Discarding it and retaining only \(h\) and \(f\) would not justify the later repairs.

\paragraph{One marked row, in every order.}
Not all rows can be the repeated word: its constant columns
would have sum zero in order \(3m\), contrary to common
sum one. If \(h=n-1\), let \(i_0\) be the remaining row.
The column congruences force that row to be zero on \(C\)
and two outside \(C\). Write \(f=3l+1\), \(l\ge0\).
The inequality \(2f+1\le h=3m-1\) gives \(2l+1\le m\).
Use \(P=2m+2,Q=2m-2\), with no repairs.
The row targets for the marked row and repeated word are
\(m+1-l\) and \(2m+1-l\), respectively.
The column targets are \(m+1\) on \(C\) and \(2m+1\) elsewhere.
Choose \(m+1-l\) outside cells of the marked row; this is
possible since \(0\le m+1-l\le3m-f\).
Its entire degree is on twos, and is at most its cap
\(P-(m+1-l)=m+1+l\).
The remaining column degrees are \(m+1\) on \(C\) and
\(2m+1-[j\text{ chosen}]\) outside, all between zero and \(h\)
since \(m\ge2\). The column two-cap holds on \(C\) because
\(m+1=P-(m+1)\); outside it is at least one.
Finally the required total on \(C\) satisfies
\[
 h(P-t_R)-f(m+1)=2(m-2l-1)\ge0.
\]
Repeated-row completion (Lemma~6) gives the
signed representation for either directional certificate.

\paragraph{Two or three marked rows with one distinguished column.}
Suppose \(C=\{j_0\}\), and \(r=n-h=2\) with \(m\ge2\),
or \(r=3\) with \(m\ge3\).
We prove the bound for every such matrix, without needing
its directional charge. Keep \(P=2m+2,Q=2m-2\).
Use the following fractional construction on the marked rows.
For a row with \(a,b,z\) ones, twos and zeros, respectively,
let \(s'=a+2b\) be its integer sum and \(t=(2a+b+4)/3\).
Since \(s'\equiv1\pmod3\), either \(s'=1\) or \(s'\ge4\).
Take scaled weights \(F_{ij}=\mu(A_{ij})+L_{ij}\), where
\(0\le L_{ij}\le A_{ij}\) are integers.
First set \(L_{ij_0}=A_{ij_0}\); then fill the remaining
boost \(d-A_{ij_0}\), with \(d=\min(4,s')\), on outside
ones first and outside twos second. The available capacities
sum to \(s'-A_{ij_0}\), so this is possible.
All repeated rows receive zero for now.
If \(u=A_{ij_0}\) and \(v=[u=1]\), the boost on ones is
\[
 E=v+\min(d-u,a-v).
\]
In each marked row the sum of \(F\) is
\(2a+b+d=3(t-U_i)\), with \(U_i=[s'=1]\).
The one subtotal is \(2a+E\).
If \(s'\ge4\) and \(z=0\), the congruence implies \(a\ge2\),
and the formula gives \(E\ge2\).
If \(z\ge1\), then \(E\ge0\ge2-2z\).
Thus in both cases \(E\ge2-2z\), and
\[
 2a+E\ge3(2t-P)=2a+2-2z.
\]
Round \(F/3\), on the marked rows only, preserving the
integer row totals, and rounding each row and column
category total and each column total to its floor or
ceiling. Use the network in the proof of
Lemma~3, replacing each fixed column arc by
the floor/ceiling interval of its fractional total. The
row arcs are fixed at their integer totals; the category
arcs have floor/ceiling intervals and the return arc carries
the integer total of all rows. The given fractional flow is
feasible, so integral circulation applies. There is no
further block constraint because \(C\) is a singleton.
Denote the rounded bits by \(X\).
The row's selected ones number at least \(2t-P\) for
\(s'\ge4\), so its selected twos are at most \(P-t\).
For \(s'=1\), there is a single one, fully selected;
\(t=2,U_i=1\) and the two subtotal is zero, at most
\(P-t-2U_i=P-4\). Thus every marked row satisfies
(1) with its stated \(U_i\) and \(V_i=0\).

For a column write \(a,b,z\) for the counts on marked rows
only, and \(t\) for the full column target. The column
scaled total lies between \(2a+b\) and \(3(a+b)\);
on \(C\) it is exactly \(3(a+b)\), and its one subtotal
is exactly \(3a\).
Reserve one unit of column repair if an outside column
has \(z\ge2\). On \(C\) reserve one unit if \(r=3\)
and \(a+2b=1\). Otherwise reserve zero.
Write \(\epsilon_j\) for this reserve. The complete list
of possible count triples follows directly from
\(a+b+z=r\) and the column congruence:
\[
\begin{array}{c|c|c|c|c}
r&\text{position}&(a,b,z)&t&\epsilon_j\\ \hline
2&\text{outside}&(0,0,2)&2m&1\\
2&\text{outside}&(1,1,0)&2m+1&0\\
2&C&(0,1,1)&m+1&0\\
2&C&(2,0,0)&m+2&0\\ \hline
3&\text{outside}&(0,2,1)&2m&0\\
3&\text{outside}&(1,0,2)&2m&1\\
3&\text{outside}&(2,1,0)&2m+1&0\\
3&C&(0,2,1)&m+1&0\\
3&C&(1,0,2)&m+1&1\\
3&C&(2,1,0)&m+2&0
\end{array}
\]
On every outside column the table gives
\[
 a+b+\epsilon_j\le t,\qquad
 t-\lfloor(2a+b)/3\rfloor\le h,\qquad
 b+2\epsilon_j\le P-t.
\]
For \(r=2\) the tight residual bound is \(2m\le3m-2\);
for \(r=3\) it is \(2m\le3m-3\).
On \(C\) the table gives \(a+b+\epsilon_j\le t\),
\(t-(a+b)\le h\), and \(2t+\epsilon_j-P\le a\).
These verify the needed column bounds for any rounded
bits: if \(0\le U'_j\le\epsilon_j\), its remaining
degree \(D_j=t-U'_j-\sum_iX_{ij}\) lies in \([0,h]\).
Outside \(C\) its two subtotal is at most \(b\le P-t-2U'_j\);
on \(C\) the full selected two subtotal is
\(t-U'_j-a\le P-t-2U'_j\), using the exactly selected
marked ones. Also \(D_{j_0}\le h=h(P-t_R)\) since
\(t_R=2m+1\).

It remains to show that the reserves can fund the row repairs.
Let \(w_*\) count the marked rows of integer sum one,
and \(K\) be the outside columns having at least two
zeros. Every such row has at most one nonzero entry,
so contributes at least \(n-2\) outside zeros.
If \(r=2\), the table shows there are only zero-free
outside columns or columns with two zeros. Hence
\((n-2)w_*\le2|K|\), giving \(|K|\ge w_*\).
For \(r=3\), there are at most \(1+2[j\in K]\) zeros
per outside column. Thus
\[
 (n-2)w_*\le n-1+2|K|.
\]
For \(w_*\ge2\) this implies \(|K|\ge w_*\) since \(n\ge9\);
for \(w_*=0\) it is unnecessary.
The only remaining possibility is \(w_*=1,\ K=\varnothing\).
Let \(i_0\) be the singleton-one row. We claim that no
marked row has a two on \(C\). Otherwise take such a row
\(i\ne i_0\). In each outside column there is at most one
zero among the three marked rows and their sum is one
modulo three. If the \(i_0\) entry is zero, the other
two must both be two; if it is one, the other two sum
to three and each is at least one. Therefore
\(2-A_{ij}\le A_{i_0j}\) in every outside column.
Summing gives \(\sum_j A_{ij}\in[2n-1,2n]\), since
\(A_{ij_0}=2\). Neither possible integer is one modulo
three. This contradiction proves the claim.
The inside-column congruence and the absence of twos
now force exactly one marked one on \(C\); the inside
reserve is one. In all cases \(\sum_j\epsilon_j\ge w_*\).
Allocate \(w_*\) units to distinct reserved columns.
The resulting \(U'_j\) balance the \(U_i\), and all
\(V\)'s vanish. Lemma~6 completes the
repeated rows and yields the required signed lists.

\paragraph{Small-order reduction.}
For \(n=6\) any certificate has \(f=1,\ h\ge3\).
A backward certificate has \(h\ge2f+3=5\), hence one
marked row. In the forward case the preceding arguments
cover \(h=4,5\). For \(h=3\) the forward resource inequality
of Section~\ref{sec:cut-data}, with \(G\ge n-e-h\), gives
\(E+K_C\le2e-2\). Thus \(e=1,E=K_C=0\), and the
three-repeated-row construction below applies.
For order nine, \(f=1\); the only remaining backward case
has four marked rows, treated next.

For a backward certificate the charge bounds in Section~\ref{sec:cut-data} give the stronger resource
\[
 e=0,\qquad
 0\le \sum_{i\notin R}(g_i-1)=G-(n-h)\le h-2f-3 .
\]
In particular \(h\ge2f+3\); each zero-free marked row contributes at least one unit to this resource. 

\paragraph{The four-marked-row backward case in order nine.}
We first record a charge bound for any backward certificate
with \(f=1\). On a marked row let \(u=A_{ij_0}\) be its
distinguished entry, \(b\) its outside-two count, and \(z\)
its zero count. Since \(e=0\), the row is not the repeated
word and has \(g_i\ge1\). The two arms of its charge are
\[
 [u=1]+b+w(z),\qquad [u=1]+2[u=2]+1.
\]
We claim \(g_i-1\ge u\).
For \(u=0\) this is immediate. For \(u=1\) the second
arm is two and \(b+w(z)\ge1\): if \(z>0\) this follows
from \(w(z)>0\); if \(z=0\), the all-one row is not
compatible with common sum one. For \(u=2\), the second
arm is three and the row congruence gives \(b\equiv z
\pmod3\). If \(z=0\), nonrepetition gives \(b\ge3\).
For \(z=1,2,3,4\) the values of \(w(z)\) are \(2,1,3,2\)
respectively, so \(b+w(z)\ge3\) by this congruence.
For \(z\ge5\), use \(w(z)\ge z-2\ge3\).
This proves the claim. Summing with the backward resource
bound yields
\[
 \sum_{i\notin R} A_{ij_0}\le h-5 .
\]
For \(n=9\), the only backward case not already handled
has \(h=5\). Hence every marked entry on \(C=\{j_0\}\)
is zero.

We now give the complete construction for these five
repeated rows and four marked rows, with \(P=8,Q=4\).
Let \(O=C^c\), of size eight. On the marked rows start
with scaled weights \(F_{ij}=\mu(A_{ij})\), and add
integer boosts \(L_{ij}\) in \([0,A_{ij}]\), only outside
\(C\). Give each marked row a boost capacity four;
require exactly four if its total number of zeros is at
most three (call these rows mandatory).
For an outside column let \(a,b,z\) count its marked ones,
twos and zeros. The congruence \(a+2b\equiv2\pmod3\)
and \(a+b+z=4\) give the complete list
\[
 (a,b,z)=(3,1,0),(0,4,0),(1,2,1),(2,0,2),(0,1,3).
\]
Set \(\epsilon_j=[z\ge2]\), and set \(\epsilon_{j_0}=2\).
Use the outside column boost caps
\[
 H_j=14-3\epsilon_j,\qquad
 B_j=2z+2-6\epsilon_j
\]
for the total and the two subtotal, respectively.
Write \(E_*=\sum_j\epsilon_j\). We require total boost
at least \(\max(0,16-3E_*)\).

To show existence of the boosts, use a network with
source-to-row arcs of capacity four, row-to-column arcs
of capacity \(A_{ij}\) in the appropriate nonzero category,
and column two arcs of capacity \(B_j\), followed by
column total arcs of capacity \(H_j\).
For a subset \(T\) of marked rows write \(q=|T|\), and
\(x,y,w\) for its ones, twos and zeros in a particular
outside column. Its minimized column cut contribution is
\[
 g_j(T)=\min\{H_j,x+\min(B_j,2y)\}.
\]
The five column patterns give \(B_j=2,2,4,0,2\),
respectively. Since \(H_j\ge11\) and \(x+2y\le8\), the
outer minimum is redundant. Each pattern therefore gives
\[
 \begin{split}
 g_j(T)&\ge\min(2,q-w),\\
 q=4&\ \Longrightarrow\ g_j(T)\ge2,\\
 q=2&\ \Longrightarrow\ g_j(T)+3\epsilon_j\ge1,\\
 q=3&\ \Longrightarrow\ g_j(T)+3\epsilon_j\ge2 .
 \end{split}
\]
For the last two implications, when \(\epsilon_j=0\) there
is at most one zero in the whole column, so the first
bound suffices; otherwise the reserve contributes three.
For the first bound, if \(z=2\) there are no twos;
in the other patterns the two cap is at least two.

For any subset of mandatory rows, the sum of its outside
zeros is at most \(2q\), since each has its obligatory zero
on \(C\). If \(q=1\), summing the first bound gives at least
six. If \(q=2\), it gives at least \(16-2q=12\).
If \(q=3\), use \(3\min(2,q-w)\ge6-2w\), giving
\(3\sum_jg_j(T)\ge48-2(2q)=36\).
If \(q=4\), the second bound gives at least sixteen.
Thus every mandatory subset has capacity at least \(4q\).
For any subset of all marked rows the cut conditions are
\[
 4q\le6+\sum_{j\in O}(g_j(T)+3\epsilon_j)
      =\sum_{j\in O}g_j(T)+3E_*.
\]
For \(q\le1\) the six alone suffice; for \(q=2,3,4\)
the displayed column bounds give at least \(14,22,22\),
respectively. Apply \eqref{eq:common-flow} with \(d_i=4\), minima four
on mandatory rows and zero otherwise, and \(L=3E_*\).
Both required cut families hold by the preceding estimates
and monotonicity on the mandatory subsets. One integral boost
therefore meets the mandatory minima and has total at least
\(16-3E_*\).

Put \(Z_{ij}=(\mu(A_{ij})+L_{ij})/3\) on the marked
rows and zero on repeated rows. These weights are in
\([0,1]\) and vanish on zero cells. Round with the same
category circulation as above, but this time give both
row and column line arcs their floor/ceiling intervals,
and the return arc the floor/ceiling interval of the
total weight. The fractional flow itself proves
feasibility. For the resulting marked bits \(X\), set
\(U_i=t_i-\sum_jX_{ij}\) on marked rows and zero
elsewhere. All \(U_i\ge0\), since the scaled row sum is
at most \(3t_i\).

Use \eqref{eq:common-row} with \(V=0\). Every marked row
has \(z\ge1\) and its scaled one subtotal is at least the
baseline. Mandatory rows have exact degree; other rows
have \(z\ge4\) and rounded shortfall at most two. The pairs
\((0,0)\), \((2,0)\) therefore establish all row caps.

The total fractional degree on the marked rows is
\(\sum_{i\notin R}t_i- (16-\sum_{ij}L_{ij})/3\).
By the boost lower bound and total-preserving interval
rounding, \(\sum_i U_i\le E_*\).
Allocate that many column repairs \(U'_j\) with
\(0\le U'_j\le\epsilon_j\), balancing the row repairs.
For an outside column the target is \(t_j=(14+2a+b)/3\).
Its marked rounded degree lies between
\(\lfloor(2a+b)/3\rfloor=t_j-5\) and \(t_j-\epsilon_j\),
by its total boost cap. Thus its residual degree is
between zero and five. Its two subtotal is at most
\(\lceil(b+B_j)/3\rceil=8-t_j-2\epsilon_j\).
These bounds imply the column constraints with the actual
repair \(U'_j\). On \(C\) the marked selection is zero,
the target is three, and the residual degree is
\(3-U'_{j_0}\in[1,3]\); this is at most its cap
\(8-3-2U'_{j_0}\) since \(U'_{j_0}\le2\).
Finally the repeated-row target is seven, so its total
available two-cap is \(5(8-7)=5\), more than the required
residual on \(C\).
Lemma~6 therefore yields twelve signed
occurrences. This closes every backward certificate in
order nine, including the last four-marked-row case.

\paragraph{Removing forward certificates without a zero-label row.}
Recall the symmetric cell cost \(\rho(a,p,q)\) from
Section~\ref{sec:cut-data}. When \(e=0\), transposing the
matrix and exchanging the two label vectors preserves the
cell sum and the label-one charges. The original columns
have only labels zero and two; the original rows have no
zero label. Thus exactly the original outside-column
reserve is removed from the score:
\[
 S(A;r,c)-S(A^{\mathrm T};c,r)=K_C\ge0.
\]
The remaining label-count term is unchanged. Consequently
a forward certificate with \(e=0\) is already a backward
certificate on the same matrix and labels. This implication
does not transfer any extra forward reserve assumption to
arbitrary backward certificates.

\subsection{Exceptional forward certificates}\label{sec:forward}
Suppose \(e=1\), let \(i_0\) be the zero-label row, and
let \(W\) be the marked rows other than \(i_0\). Write
\[
 S_*=\sum_{i\in W}(g_i-1),\qquad
 E=\sum_{j\notin C}\mu(A_{i_0j}),\qquad
 B_*=\sum_{j\notin C}\max(z'_j-1,0).
\]
Each term is nonnegative, since no row of \(W\) is
the repeated word. The actual forward inequality and
\(G=|W|+S_*\) give
\[
 S_*+E+B_*\le S_*+E+K_C\le h-2f-1.                 \tag{F}
\]
Here \(B_*\le K_C\) follows from \(3k(z)\ge z-1\).
Every zero-free row of \(W\) costs at least one unit of
\(S_*\). The exceptional row is not zero-free since
\(E\le h-2f-1<n-f\).
If \(f=1\), the charge proof just given for a distinguished
entry applies to every row of \(W\), independently of
orientation, and gives
\[
 \sum_{i\in W}A_{ij_0}\le S_* .
\]

\paragraph{Three repeated rows, in arbitrary order.}
If \(h=3\), then \(f=1\) and (F) forces \(S_*=E=K_C=0\).
Thus the zero-label row has one at \(j_0\) and zeros
outside; every row of \(W\) has zero at \(j_0\), and is
nonzero at every outside column (where at most one zero
is possible). Write \(N=n-1\), so \(|W|=N-3\).
Use \(P=2m+2,Q=2m-2\). Select the exceptional one, with
\(U_{i_0}=U'_{j_0}=1\), and all other repairs zero.
On every outside cell of \(W\) use the fractional weight
\[
 \frac{\mu(A_{ij})+4/N}{3}.
\]
It lies in \([0,1]\) since \(N\ge5\).
Every row in \(W\) has exactly one zero, and its degree
is its target \(t\). If its number of twos is \(b\),
the two subtotal is \(b(1+4/N)/3\le(b+4)/3=P-t\).
For an outside column the marked contribution leaves
the repeated degree \(2+4/N\in[0,3]\); that column also
has exactly one zero, so the same two-subtotal estimate
applies. At \(j_0\) the target is three, the residual
degree is one and its cap is \(P-3-2=P-5\ge1\).
The repeated word's two-cap is one and its required
total on \(C\) is one, at most three. Hence
Lemma~6 gives the claimed representation.
This also completes the outstanding forward case for order six.

\subsection{General directional admissions}\label{sec:general-directional}
We first complete the exceptional forward certificates for
\(m\ge3,\ h\ge4\), including order nine. The one-marked-row
case and the two- and three-marked-row cases for \(f=1\)
were established above.
We use \(r=n-h\), \(O=[n]\setminus C\), and \(N=n-f\).
The notation \(g_i\) and \(w(z)\) is the charge notation
in Section~\ref{sec:cut-data}. All weights called scaled
below are three times the fractional selections in Lemma~6.
\paragraph{General exceptional forward certificates: preparing marked rows.}
We now treat the remaining exceptional forward case, retaining
(F). The argument below applies for \(h\ge4\), \(m\ge3\),
and at least two marked rows. This includes \(h=4,5\)
(with \(f=1\)); no additional height restriction is needed.
The one-marked-row case and \(h=3\) were settled above.
There cannot be exactly two marked rows: then
\(h=n-2\equiv1\pmod3\), and every outside column where
\(i_0\) is zero must also be zero in the other marked row.
This would imply \(B_*\ge N-E\), where \(N=n-f\), contrary
to (F). Hence \(r_*=n-h\ge3\), and
\(N\ge f+4\). Write \(f=3l+1\), and use
\(P=2m+2,Q=2m-2\) as before.

For a marked row let \(F,T,a,b\) denote its counts of
ones and twos on \(C\) and on its complement, respectively;
let \(z\) be its number of zeros, and \(M=2a+b\).
Its defect is
\[
 g_i=\min(F+b+w(z),\,F+2T+1).
\]
For an ordinary marked row (one in \(W\)), \(g_i\ge1\),
and if \(z=0\) then \(g_i\ge2\), as proved in the
appendix. If \(z>0\), \(g_i-1\ge F\).
There is a stronger consequence of (F) for each ordinary
marked row \(i\). Partition its outside zeros according to
whether \(A_{i_0j}\) is nonzero or zero. The first class has
size at most \(E\), since every nonzero exceptional entry
contributes at least one unit of exceptional mass. Each
column in the second class contains at least two zeros,
so contributes at least one unit to \(B_*\). Thus
\[
 a+b\ge N-E-B_*\ge r_*+f+1+S_*
 \ge r_*+f+1>f.                                      \tag{F-S}\label{eq:dir-f-s}
\]
In particular \(M\ge a+b>f\ge F\). Every ordinary row
has integer sum at least four, and all its necessary
trimming can be performed outside \(C\). No ordinary
row needs a negative repair. The exceptional row is
sparse, as already proved.

Use scaled weights, with baseline \(\mu=(0,2,1)\).
First select all marked ones in \(C\) completely, adding
one scaled unit on each such cell. On every ordinary row
set \(L_i=\max(0,F-4)\) and \(V_i=0\), and remove \(L_i\)
units exclusively from its outside baseline weights.
By \eqref{eq:dir-f-s}, their total \(M\) exceeds \(F\), so a greedy
integer allocation suffices. No ordinary \(C\)-cell is
trimmed. On the exceptional row instead put
\[
 L_{i_0}=\min(\max(0,F-4),T+M),\qquad
 V_0=V_{i_0}=\max(0,F-4-T-M)/3 .
\]
The positive numerator is divisible by three:
\(F+2T+a+2b\equiv1\pmod3\) implies
\(F-T-2a-b-4\equiv0\pmod3\).
Remove \(L_{i_0}\) units from the outside baseline
and the \(C\)-twos, whose available mass is \(T+M\).
No selected \(C\)-one is ever trimmed. For every marked
row we have \(L_i+3V_i=\max(0,F-4)\).
When \(V_0>0\) all these exceptional baseline weights
have been exhausted: the row consists precisely of
the fully selected \(C\)-ones. Its repaired degree is
\(t_{i_0}+V_0=F\le f\le P\), and its two subtotal is
zero. Here \(f\le P\) follows from \(2f+1\le h<n=3m\).

Write \(D\) for the number of dense ordinary marked rows.
Their excess charges and the exceptional formula give
\[
 D\le S_*,\qquad V_0>0\ \Longrightarrow\
 3V_0\le f-4-E .
\]
Also \(\max(0,F-4)\le g_i-1\) on each ordinary marked
row, since \(g_i\ge F\) and \(g_i\ge1\).
On \(i_0\) it is at most \(\max(0,f-4)\).
For \(f\le4\) all trimming and surplus vanish;
for \(f>4\), (F) bounds their weighted sum by
\(S_*+f-4\le h-f-5\). Hence for \(h\ge4\),
\[
 \sum_{i\notin R}L_i+3V_0\le h-4.                    \tag{F-T}\label{eq:dir-f-t}
\]

On an ordinary row with \(F\le4\), the remaining boost
is \(4-F\). On a dense row allocate
\(o_i=\min(4-F,a)\) units to distinct outside ones.
The number \(F+a\) is two modulo three (from the full
row margin and the absence of zeros); thus either all
the remaining boost is on ones, or \(F+a=2\) and
exactly two units remain. In the latter case \(a\le2\);
place both units on one outside two, in a column to
be selected below. Thus the dense row receives at
least two units on ones altogether. On a sparse
ordinary row with \(F\le4\), leave its entire remaining
demand \(4-F\) for the outside network below.

The exceptional row is handled separately, without
using any of the ordinary network's capacity. If its
integer entry sum is one, select that one, and put
\(U_{i_0}=1\); otherwise put \(U_{i_0}=0\).
If \(F\le4\), after selecting its \(C\)-ones add
\(\min(4,\sum_j A_{i_0j})-F\) units anywhere in its
remaining cell capacities (zero on those already
selected ones, \(A_{i_0j}\) elsewhere). Their sum
is \(\sum_j A_{i_0j}-F\), which suffices. For \(F>4\)
use only the trimming construction. All other row
positive repairs are zero.

These row operations keep scaled weights in \([0,3]\)
and zero at zero cells. Their final totals, after
the remaining boosts are routed, are
\(3(t_i+V_i-U_i)\).
For a line with \(b_{\rm all}\) twos and \(z\) zeros,
\[
 3(P-t_i)=b_{\rm all}+2z+2.
\]
The required scaled two-cap is
\(3(P-t_i)-6U_i-3V_i\).
A sparse nonsingleton with no surplus or repair has
\(z\ge1\), hence can add four units on twos; a dense
row can add two. A trimmed row without surplus only
decreases its two subtotal. A singleton has zero
two subtotal, target two, and repaired cap
\(P-4\ge0\). The exceptional surplus row has zero
two subtotal and cap \(P-t_{i_0}-V_0=P-F\ge0\).
Thus every marked row satisfies the exact profile
after its outstanding boost is supplied.

\paragraph{The good-column pool, repair slots, and all positive cuts.}
Call an outside column good if its \(i_0\) entry is zero;
let \(\mathcal G\) be their set. Since the exceptional
outside support is at most \(E\),
\(|\mathcal G|\ge N-E\).
Only \(V_0\) negative repair units need column slots.
The charge bounds imply
\[
 |\mathcal G|\ge D+V_0+B_*+r_*+2.                   \tag{F-P}\label{eq:dir-f-p}
\]
Indeed \(N-E-D-V_0-B_*-r_*=
h-f-E-D-V_0-B_*\ge f+1-V_0\) by (F).
This is at least two if \(V_0=0\), and the bound
\(3V_0\le f-4-E\) gives the same conclusion otherwise.

For an inside column let \(\alpha_j\) be its number
of marked ones and \(z'_j\) its zero count. Because
\(n\equiv0\pmod3\) and its margin is one,
\(\alpha_j+2z'_j\equiv2\pmod3\), hence is at least two.
If the exceptional row is a singleton, choose one
positive-repair column \(K\), either an inside column
with \(\alpha_j+2z'_j\ge5\), or an outside column
with \(z'_j\ge2\). If none exists, use the independent
exchange construction below. If there is no singleton,
take \(K=\varnothing\). In the current construction
write \(U'_j=[j\in K]\).
Select \(V_0\) distinct good columns outside \(K\)
and give each \(V'_j=1\), all other \(V'_j=0\).
This is possible by \eqref{eq:dir-f-p}.

Next assign distinct outside-two columns for the dense
rows requiring the two-unit boost, from the remaining
good columns, avoiding the repair columns. Each such row
has at most two outside ones and no zeros, hence excludes
at most two candidates. By \eqref{eq:dir-f-p} there are at least \(D+2\)
remaining candidates before these placements (in fact
at least \(D+B_*+r_*+1\)). There are at most \(D\) rows
requiring placements, so sequential distinct choices exist.
Let \(\mathcal S\) be the good columns after removing
both kinds of repair slots and the assigned dense-two
columns. Then
\[
 |\mathcal S|\ge B_*+r_*+1,\qquad
 \sum_{j\in\mathcal S}\sum_{i\in W}[A_{ij}=0]\le B_* .
\]
The latter inequality holds because each such column
already has a zero in \(i_0\); all ordinary zeros are
therefore counted in the excess \(B_*\).

Route every remaining sparse ordinary demand (at most
four) into \(\mathcal S\), using cell capacity \(A_{ij}\)
and total column capacity four. For a subset \(H\) of
\(q\) active rows, let \(w_j\) count their zeros in column
\(j\). The minimized column contribution is
\(\min(4,\sum_{i\in H} A_{ij})\), at least
\(\min(4,q)-w_j\).
Hence the cut capacity is at least
\[
 |\mathcal S|\min(4,q)-B_*\ge4q
 \qquad(q\ge1).
\]
For \(q\le4\), use \(|\mathcal S|\ge B_*+4\);
for \(q\ge4\), use \(|\mathcal S|\ge B_*+r_*+1\)
and \(q\le r_*\). The empty cut is trivial.
The max-flow min-cut theorem and integrality now give
all actual cell boosts simultaneously, including the
cases with arbitrarily many active rows.
Only good columns receive these boosts, so the exceptional
row's independently chosen weights do not consume their
capacities. The excluded columns allow the fixed dense
two allocations and both sorts of repairs to coexist
with this common flow.

\paragraph{General exceptional forward: exact column recovery.}
Let \(G_{ij}\) denote the constructed scaled weights on marked rows,
with zero weights on \(R\). For each column write
\[
 \delta_j=\sum_{i\notin R}(G_{ij}-\mu(A_{ij})),\qquad
 \delta_{2j}=\sum_{\substack{i\notin R\\ A_{ij}=2}}
                   (G_{ij}-\mu(A_{ij})).
\]
The positive part of the corrections on an inside
column is at most \(S_*+2\): an ordinary \(C\)-one
contributes one only if \(g_i-1\ge1\), by sparsity
or the dense charge bound; the exceptional row adds
at most two units per cell. No ordinary other boosts
are made there. On an outside column the positive
part is at most \(D+4\): the dense-one contribution
is at most \(D\), and the dense-two contribution,
the routed boost, and the exceptional boost occur
in disjoint column pools, each bounded by four.
Every negative correction is part of the total
trimming in \eqref{eq:dir-f-t}. Therefore
\[
 \begin{array}{ll}
 j\in C:&-\sum_i L_i\le\delta_j\le S_*+2,\\
 j\notin C:&-\sum_i L_i\le\delta_j\le D+4 .
 \end{array}
\]
All \(C\)-ones are fully selected. On an outside
column the two correction satisfies
\[
 \delta_{2j}+6U'_j+3V'_j\le2z'_j+2 .               \tag{F-C}\label{eq:dir-f-c}
\]
To see this, on a positive repair slot there are no
ordinary two boosts (fixed or routed), and the singleton
has no two; the required \(z'_j\ge2\) suffices.
On a negative repair slot the exceptional entry is
zero and ordinary two boosts are excluded, so \(z'_j\ge1\)
suffices. On other good columns the two boosts total
at most four, since the fixed and routed pools are
disjoint; on non-good columns only the exceptional
row can add two boost units. All trims can only reduce
the two correction. These cases prove \eqref{eq:dir-f-c}.

The required repeated degrees are
\[
 D_j=\begin{cases}
 (h+4-\delta_j)/3-U'_j,&j\in C,\\
 (2h+4-\delta_j)/3+V'_j-U'_j,&j\notin C .
 \end{cases}
\]
On \(C\), \(V'_j=0\) and \(\delta_j+3U'_j\le
S_*+5\le h-2f+4\le h+4\), proving nonnegativity.
The trim bound \eqref{eq:dir-f-t} gives
\(3D_j\le h+4+(h-4)=2h\le3h\).
Since all marked ones on \(C\) are fully selected and
the repeated entries are twos, the full two subtotal
after repeated-row completion is \(t_j-U'_j-\alpha_j\).
Moreover \(t_j=(n+\alpha_j-z'_j+4)/3\).
Its required cap is \(P-t_j-2U'_j\), equivalent after
substitution to \(3U'_j\le\alpha_j+2z'_j-2\).
This was established by the congruence and slot choice.
On the outside columns
\(\delta_j+3U'_j-3V'_j\le D+7\le h-2f+6\le2h+4\);
and \(-\delta_j+3V'_j\le h-4\) by \eqref{eq:dir-f-t}.
Consequently \(0\le D_j\le h\).
If \(b_j\) counts the twos in an outside column, all
of them are marked. Its scaled two subtotal is
\(b_j+\delta_{2j}\). Using
\(3(P-t_j)=b_j+2z'_j+2\), its repaired two-cap is
exactly \eqref{eq:dir-f-c}.
Finally the sum of corrections over \(C\) is nonnegative:
ordinary rows have no inside trimming by \eqref{eq:dir-f-s}, and
the exceptional row's \(F\) one-boost units dominate
its at most \(\max(0,F-4)\) trim units there.
Thus
\[
 \sum_{j\in C}D_j\le f(h+4)/3\le h(l+1),
 \qquad P-t_R=l+1 .
\]
The inequality follows from \(f=3l+1\) and
\(h\ge2f+1\), since \(4f\le2h\).
Repairs vanish on \(R\); the positive sums are zero or one
on both sides, and the negative sums both \(V_0\).
The established marked-row conditions and column bounds
give Lemma~6, hence signed length \(P+Q=4m\).

\paragraph{The singleton with no available repair slot.}
It remains to consider the exceptional singleton \(i_0\)
with its one at \(j_0\), such that all inside columns
have \(\alpha_j+2z'_j=2\) and all outside columns
have \(z'_j\le1\). On \(C\) the equality forces all
ordinary marked entries to be twos, except for precisely
one ordinary one at \(j_0\) if \(j_0\in C\).
There are no ordinary zeros there. Outside \(C\)
every ordinary marked entry is nonzero except possibly
one zero at \(j_0\) if \(j_0\notin C\).
Consequently
\[
 \sum_{i\in W}(F_i+z_i)\le1,
\]
and if any outside column has no zero this sum is zero.
Every outside column other than \(j_0\) has one zero,
namely at \(i_0\); the number of twos there is
two modulo three by its margin, hence at least two.

For a row of \(W\) with \(F=z=0\), the count \(b\) of
outside twos is a positive multiple of three: the
margin gives the congruence, and \(b=0\) would make
the row repeated. Thus \(g_i\ge3\). A row with \(F=1\)
and \(z=0\) is dense and costs at least two; one with
\(F=0,z=1\) has \(b\equiv1\pmod3\), hence
\(b+w(1)\ge3\), and also costs at least two.
In all cases \(g_i-1\ge2-(F_i+z_i)\).
Summing and applying (F) yields
\[
 2|W|\le S_*+1\le h-2f\le h-2.                    \tag{F-X}\label{eq:dir-f-x}
\]
This constrains the actual geometry rather than assuming
a large repeated block.

We will create a repair slot by a same-color exchange.
For each ordinary row, \(F+T=f\) and \(F+z\le1\).
Define nonnegative boost quotas on the \(C\)-twos,
outside ones and outside twos, respectively, by
\[
 x=\begin{cases}
 \min(1,2(f-1)),&F=1,\\
 2,&F=z=0,\\
 \min(4,2f),&F=0,\ z=1,
 \end{cases}
 \quad y=\min(4-F-x,a),\quad v=4-F-x-y .
\]
The row congruences give \(F+a\equiv z-1\) and
\(T+b\equiv z+1\pmod3\).
Here are the three cases explicitly.
If \(F=z=0\), then \(a\ge2\) and \(b\ge3\);
\(x=y=2,\ v=0\).
If \(F=1,z=0\), then \(a\equiv1,\ b\equiv1\pmod3\).
For \(f=1\) we have \(x=0\), \(y=\min(3,a)\),
so \(v=2\) if \(a=1\) and zero otherwise;
for \(f\ge4\), \(x=1,\ y=\min(2,a)\), so \(v\le1\).
If \(F=0,z=1\), then \(a\equiv0,\ b\equiv1\pmod3\).
For \(f=1\), \(x=2,\ y=\min(2,a)\), so \(v\) is two
or zero; for \(f\ge4\), \(x=4,y=v=0\).
These cases establish
\[
 0\le x\le2T,\quad 0\le y\le a,\quad
 0\le v\le2(F+z),\quad x+v\le2z+2,
 \quad b=1\ \text{or}\ b\ge3 .
\]
In particular only the at most one ordinary row
with \(F+z>0\) could have \(b=1\).

Choose a column \(j_*\notin C\), distinct from \(j_0\),
also avoiding the unique outside two of that possible
row with \(b=1\). Such a column exists since \(N\ge5\).
It has at least two ordinary twos; choose two distinct
rows containing them. Write \(u_i=1\) on these two rows
and zero elsewhere. For each row allocate the \(x\)
units on its \(C\)-twos (capacity two), and \(y\) on its
outside ones (capacity one). Allocate \(v+u_i\) units
on outside twos other than \(j_*\), with capacity two
per cell. If \(b=1\) the sole two was avoided and \(u_i=0\);
if \(b\ge3\) the remaining capacity is at least four.
In either case \(v+u_i\le2(b-[A_{ij_*}=2])\).
Subtract \(u_i\) from the baseline at \(j_*\).
Together with selecting all \(C\)-ones, the total
boost minus trim is \(F+x+y+v=4\), and the two
correction is \(x+v\le2z+2\). Thus every ordinary
row has the exact target and satisfies its two-cap,
with weights in \([0,3]\). Select the exceptional one,
with \(U_{i_0}=1,\ U'_{j_*}=1\); all negative repairs
vanish.

The total outside-two boost away from \(j_*\) is
\(\sum_{i\in W}(v_i+u_i)\le4\). At \(j_*\) the
two correction is exactly \(-2\), so adding the
repair cost six gives four, within \(2z'_{j_*}+2=4\).
On any other outside column with a zero the correction
is at most four; if it is zero-free, all \(F_i+z_i=0\)
and the boost total is at most two, as required.
This proves \eqref{eq:dir-f-c} in the exchange case as well.

Every column's total correction lies between
\(-2[j=j_*]\) and \(2|W|+1\le h-1\), by \eqref{eq:dir-f-x},
including the exceptional one. The inside corrections
are nonnegative and all inside ones fully selected.
Using the same repeated-degree formulas, the inside
degrees are between zero and \(h\), with the two-cap
from \(\alpha_j+2z'_j=2\). The outside degrees are
nonnegative since \(\delta_j+3U'_j\le h+2\le2h+4\),
and at most \(h\) because
\(-\delta_j-3U'_j\le0\) and \(h\ge4\).
The outside two-cap follows from \eqref{eq:dir-f-c}; the inside
aggregate is again at most \(f(h+4)/3\le h(l+1)\).
Hence Lemma~6 concludes, without
invoking a backward construction.

The exceptional forward proof is now complete, including
order nine: the cases with at most three marks and \(h=3\)
were proved above, and all other exceptional forward cases
have \(h\ge4\) and \(m\ge3\). Forward certificates without
an exceptional row reduce to backward certificates by the
score transfer. Backward certificates in orders six and nine
were already settled, so only \(m\ge4\) remains below.
There are at least two marked rows, and at least four if \(f=1\),
by the few-mark completions. The low-zero singleton fallback
in this backward regime is treated separately below.

\subsection{Backward certificates: direct admissions}\label{sec:backward-direct}
For a backward certificate all marked rows differ from
the repeated word, and there is no exceptional label.
Write \(I\) for the marked rows and \(O=C^c\).
The backward resource, in the notation above, is
\[
 S=\sum_{i\in I}(g_i-1)\le h-2f-3,\qquad
 h\ge2f+3.                                             \tag{B-R}\label{eq:dir-b-r}
\]
Each summand is nonnegative, at least one on a dense
marked row and at least \(F_i\) on a sparse marked row.
The cases of one marked row and orders six and nine
have already been covered. Suppose a marked row \(i_0\)
has integer entry sum one, and every outside column
has at most one zero. Designate this row as exceptional
for the construction of (F), without changing the
matrix or repeated rows. Then
\[
 S_* = S-(g_{i_0}-1),\qquad
 E\le2,\qquad B_*=0,\qquad
 S_*+E+B_*\le h-2f-1.
\]
Every other marked row retains the required ordinary
charge and differs from the repeated word. The
exceptional row is a singleton, and the hypotheses
of the general exceptional construction hold
(\(m\ge3,\ h\ge5\); the previously settled cases
remain available). That construction, including its
no-slot exchange if necessary, gives the original
signed representation. No forward score or forward
label condition is asserted for the original backward
certificate: only the exact hypotheses of the
construction are used.

\paragraph{Backward certificates with a genuine surplus row.}
For each marked row use the counts \(F,T,a,b,z\) and
\(M=2a+b\) defined above. Set
\[
 V_i=\frac{\max(0,F_i-4-T_i-M_i)}3,\qquad
 L_i=\min\{\max(0,F_i-4),T_i+M_i\}.
\]
The congruence of the row sum makes \(V_i\) integral,
and \(L_i+3V_i=\max(0,F_i-4)\).
Suppose \(V_W>0\) for a marked row \(W\). The positive
numerator is at least three, so \(F_W\ge7\), \(f\ge7\)
and \(a_W+b_W\le M_W\le f-7\). Since \(N=n-f>f\),
\(W\) has zeros and its ordinary excess charge is at
least \(F_W\). Hence
\[
 h\ge 2f+10,\quad
 L=a_W+b_W\le f-7,\quad
 D\le S,\quad V=\sum_{i\in I}V_i,
\]
where \(D\) counts dense marked rows. In this backward
branch we have no bound of type (F) on outside zeros;
in particular multiple ordinary \(V_i\) may be positive.

Use \(P=2m+2,Q=2m-2\). Put the scaled baseline
\(\mu(A_{ij})\) on marked cells. Fully select every
marked one in \(C\), adding one unit on each such
cell. For \(F_i>4\), trim \(L_i\) units using the
actual baseline capacities on outside cells and
\(C\)-twos. If \(V_i>0\), this exhausts those capacities;
the row consists precisely of its fully selected
\(C\)-ones and has degree \(t_i+V_i=F_i\le f\le P\).
For \(F_i\le4\) and a dense row, allocate
\(\min(4-F_i,a_i)\) units to outside ones first.
The full one count is two modulo three. The remaining
demand is therefore either zero or two. In the latter
case \(F_i+a_i=2\), \(a_i\le2\), and both units go on
one outside two. Write \(d_{2i}=2\) for such a row
and zero otherwise. For a sparse row with \(F_i\le4\)
leave the residual demand \(d_i=4-F_i\) to the
outside network. All other residual demands are zero.

The fixed two-boost charge satisfies \(d_{2i}\le
g_i-1\) when it is positive: \(F_i\le2\), \(T_i=f-F_i\),
\(b_i=N-a_i\ge N-2\), so both arms of \(g_i\)
are at least three. In all other rows
\(L_i+3V_i\le g_i-1\) by nonnegativity and \(g_i\ge F_i\).
The classes with \(d_{2i}>0\) have \(L_i=V_i=0\).
Thus the single resource estimate is
\[
 \sum_i L_i+3V+\sum_i d_{2i}\le S.                    \tag{B-S}\label{eq:dir-b-s}
\]
Every \(V_i>0\) row is inactive, in particular \(W\).
Choose \(V\) distinct columns outside \(C\) where \(W\)
is zero, and set \(V'_j=1\) there. This is possible
since there are at least \(N-L\) choices and
\(3V\le S\le h-2f-3\).
Assign the dense two boosts to distinct outside
columns avoiding these slots. Each row needing one
excludes at most two other columns, and
\(N-V-2\ge r\), where \(r=n-h\), by \eqref{eq:dir-b-r}.
There are at most \(r\) such rows, so greedy distinct
assignment suffices.

Let \(p_j\) be the total positive fixed outside
boost, \(p_{2j}\) its two part, \(H=2h+4\), and
\(\lambda_j=p_{2j}+3V'_j\). We have
\(p_j\le D+2,\ p_{2j}\le2,\ \sum_{j\in O}\lambda_j\le S\),
and a negative-repair slot has a zero in \(W\)
and no fixed two boost. Put
\[
 u_j=\min\left\{
 \left\lfloor\frac{H-p_j-5}{3}\right\rfloor,
 \max\left(0,\left\lfloor\frac{z'_j-1}{3}\right\rfloor\right)
 \right\},\quad j\in O .
\]
If their sum is below eight, raise zero \(u_j\) to
one at available columns with \(z'_j\ge2\) and
\(\lambda_j=0\), stopping at eight or when no such
column remains. Call the changed columns special,
and let \(s_0\le8\) be their number. The first
floor is at least two by \eqref{eq:dir-b-r} and \(p_j\le D+2\).
Consequently a nonspecial column with \(u_j=0\)
has \(z'_j\le3\), and one with \(u_j=1\) has
\(z'_j\le6\). A special column has two or three zeros.
All outside total caps \(H-p_j-3u_j\) are at least five.
The two cap \(2z'_j+2-6u_j-\lambda_j\) is nonnegative:
on a nonspecial column with a zero the uncorrected
cap is at least four, and \(\lambda_j\le3\); on a
zero-free column \(V'_j=0\) and \(p_{2j}\le2\).
On special columns the cap is zero or two.

\paragraph{One integral boost satisfying both cut families.}
The active rows are the sparse rows of positive
residual demand. A row is mandatory if its full zero
count is at most three. It must receive all \(d_i\)
units; every other active row may receive any integer
amount between zero and \(d_i\le4\). For a subset
\(J\) of active rows, put \(q=|J|\) and write
\(a_{Jj},b_{Jj},z_{Jj}\) for its outside column
counts. The minimized cut contribution of column \(j\)
in the category network is exactly
\[
 c_j(J)=\min\{H-p_j-3u_j,\;
       a_{Jj}+\min(2b_{Jj},2z'_j+2-6u_j-\lambda_j)\}.
\]
It suffices to prove
\[
 \sum_{j\in O}(c_j(J)+3u_j)\ge4q,\qquad
 \sum_{j\in O}c_j(J)\ge4q\quad
 \text{if all rows are mandatory}.            \tag{B-C}\label{eq:dir-b-c}
\]
The first inequality may include all active subsets;
the second is only for mandatory subsets. Here is a
proof with the actual slot losses retained.

For \(q\ge7\), temporarily omit \(\lambda_j\).
On a nonspecial column with a zero, if \(u_j=0\)
at least four of the \(q\) entries are nonzero and
the two cap is at least four. If \(u_j=1\) at least
one entry is nonzero and the two cap is at least four;
the reserve supplies three more units. If \(u_j\ge2\)
the credit alone suffices. Thus \(c_j+3u_j\ge4\)
before loss. A zero-free column contributes at least
two, and a special column at least three including its
credit. There are at most \(L\) zero-free columns.
Restoring \(\lambda_j\) decreases the minimum by at
most \(\lambda_j\). Therefore the first sum is at
least \(4N-2L-S-s_0\), which exceeds \(4r\) because
\[
 4(h-f)-2(f-7)-(h-2f-3)-8=3h-4f+9>0 .
\]
For \(1\le q\le6\), if \(\sum u_j\ge8\) the credit
alone suffices. Otherwise there are at most seven
columns with positive \(u_j\). Omit the at most \(L\)
nonzeros of \(W\), columns with \(\lambda_j>0\)
(at most \(S\)), and these at most seven columns.
At least \(N-L-S-7\ge r+3\) remain. Each has
\(z'_j=1\), by exhaustion of special slots and the
zero in \(W\); all active entries there are nonzero,
and there is no reserve or loss. Each contributes
at least \(\min(q,4)\), giving \(4q\).
The empty subset is immediate.

For the mandatory inequalities, \(\sum_{j\in O}
z_{Jj}\le3q\). If \(q\ge4\), before losses each
nonspecial column with a zero contributes at least
\(\min(4,q-z_{Jj})\ge4-4z_{Jj}/q\).
Zero-free columns lose at most two from this
baseline. Special columns lose at most four.
Consequently
\(\sum c_j\ge4N-2L-12-S-4s_0\).
Since \(W\) is inactive, \(q\le r-1\); subtracting
\(4q\) leaves at least \(3h-4f-23>0\).
For \(q=2,3\) use the baseline
\(\min(2,q-z_{Jj})\ge2-2z_{Jj}/q\).
The resulting sum is at least
\(2N-6-S-2s_0\ge h+2r-19\ge4q\), since
\(h\ge24\) and \(r\ge q+1\).
For a single mandatory row, there are at least
\(N-3\) supported outside entries. The fixed-two
slots number at most \(r-2\) (both \(W\) and the
mandatory row are sparse), negative-repair slots at
most \(S/3\), and specials at most eight. Every
remaining supported cell contributes at least one.
Their number is at least
\[
 N-3-(r-2)-S/3-8
 \ge (2h-f+3)/3-9\ge4 ,
\]
using \(h\ge2f+10,\ f\ge7\). This proves \eqref{eq:dir-b-c}.

Apply \eqref{eq:common-flow} with
\(\lambda_i=d_i\) on mandatory rows and zero elsewhere,
\(L=3\sum_Ou_j\). The inequalities \eqref{eq:dir-b-c} imply
both required families: for the minimum family restrict any
subset to its mandatory rows, using monotonicity of cut capacity.
Thus one integral boost has
\(E_{\rm flow}\ge\sum_i d_i-3\sum_Ou_j\)
and saturates all mandatory demands.

\paragraph{Balanced repairs after rounding.}
Add the boosts to the fixed marked weights and divide
by three. Round using an integral circulation: the
row total and its two category arcs, each column
total and its two category arcs, the two block totals
on \(C,O\), each supported cell and the return arc
are given their fractional floor/ceiling intervals.
The fractional flow itself proves feasibility. Integral
circulation preserves these brackets and all zero
cells; fully selected cells remain one. Denote the
rounded marked bits by \(X\).

Use the positive row recovery inequality \eqref{eq:common-row}.
For untrimmed rows the scaled one subtotal is at least its baseline.
Dense completed rows have two extra units of weight on ones; sparse rows with
\(z\le3\) are completed, while \(z\ge4\) gives a rounded shortfall
at most two because \(d_i\le4\). Thus the corresponding
\((k,c)\) pairs apply. Trimmed rows have exact degree;
if \(V_i=0\) their two subtotal does not exceed the rounded
baseline, and if \(V_i>0\) only the \(F_i=t_i+V_i\le P\) ones
remain. This proves every row cap with
\(U_i=t_i+V_i-s_i\ge0\), where \(s_i\) is the rounded degree.

Global rounding ensures
\[
 \sum_i U_i\le
 \left\lceil(\sum_i d_i-E_{\rm flow})/3\right\rceil
 \le\sum_{j\in O}u_j .
\]
Distribute this integer total among the outside
column reserves, with \(0\le U'_j\le u_j\);
no \(U'_j\) or \(V'_j\) occurs on \(C\).
The negative repair totals already balance.
There are no repairs on repeated rows.

On \(C\) the net fixed correction in column \(j\)
has absolute value at most \(S\): marked one boosts
are charged to their row excess, and all trims
are bounded by \eqref{eq:dir-b-s}. Its repeated degree after
rounding is in the floor/ceiling bracket of
\((h+4-\delta_j)/3\), hence in \([0,h]\).
All marked \(C\)-ones are fully selected, so the
column two-cap follows from
\(3(P-2t_j+\alpha_j)=\alpha_j+2z'_j-2\ge0\)
by the column congruence. Net total correction
over \(C\) is nonnegative: each row's inside trim
is at most its inside one boost. The simultaneous
block rounding gives
\[
 \sum_{j\in C}D_j\le\left\lceil f(h+4)/3\right\rceil
 \le h(l+1)=h(P-t_R).
\]
On \(O\) the repeated degree before positive repair
is in the bracket of \((H+3V'_j-\delta_j)/3\),
where \(\delta_j\) is the net marked correction.
The total boost cap gives a lower bound \(u_j\);
\eqref{eq:dir-b-s} gives an upper bound \(h\). Both bounds are
integers and survive rounding. Subtracting \(U'_j\)
leaves a degree in \([0,h]\). The two subtotal
before rounding is at most
\((b_j+2z'_j+2-3V'_j-6u_j)/3\); its ceiling is
at most \(P-t_j-V'_j-2U'_j\), an integer.
The marked-row conditions, balanced repairs and all column
bounds thus give Lemma~6 and signed length \(4m\).
This completes the genuine-surplus backward branch
for arbitrary \(f\) and arbitrary total \(V\).
The zero-\(C\) branch and the no-surplus residual
must not import these surplus-specific cut estimates.

\subsection{Zero marked block on the distinguished columns}\label{sec:zero-c}
Suppose every marked entry on \(C\) is zero.
We prove the signed bound without a forward resource
or a bound on the number of different marked rows.
As before \(n=3m\ge12,\ f=3l+1,\ r=n-h,\ N=n-f\).
The \(C\)-column congruence gives \(h=3k+2\),
\(r\equiv1\pmod3\). Since \(h\ge2f+1\), it follows
that \(h\ge2f+3,\ h-f\ge4\). The one-marked-row
case was settled above; now \(r\ge4,\ N\ge11\).
Put \(K=(h-2f)/3=k-2l\ge1\).
All zero counts on marked rows include their \(f\)
zeros in \(C\).

Use the positive sign \(P=2m+2,Q=2m-2\).
The scaled baseline on a marked cell is \(\mu(A_{ij})\).
Allow boosts of at most \(A_{ij}\) per cell on \(O\),
with row total at most four, and with total four
mandatory when the full row has at most three zeros.
There is no marked boost on \(C\). Set
\[
 c=\min((h+4)/3,(2r-2)/3),\quad
 u_j=\min\{\lfloor2h/3\rfloor,
                \max(0,\lfloor(z'_j-1)/3\rfloor)\}.
\]
Each \(C\) column has reserve \(c\ge2\).
Set \(H=2h+4\). The outside total and two-boost caps
are \(H-3u_j\) and \(2z'_j+2-6u_j\).
If \(fc+\sum u_j<4\), raise zero outside reserves to
one at columns with \(z'_j=2,3\) until the reserve
total reaches four or no such column remains.
At most two columns become special, at most one if
\(r\ge7\), and none if \(f\ge4\).
If \(r=4\) and every row is mandatory, omit specials:
saturating all mandatory demands is sufficient.
On every column the total cap is at least five
(\(h\equiv2\pmod3\)). Nonspecial two caps are at least
four when \(z'_j>0\), at least two when \(z'_j=0\).
On specials the two cap is zero or two.

For a marked subset \(T\) of size \(q\) define the
exact minimized boost-cut contribution
\[
 g_j(T)=\min\{H-3u_j,\ a_{Tj}+
                 \min(2b_{Tj},2z'_j+2-6u_j)\}.
\]
The two required cut conditions are
\[
 \sum_O g_j(T)+3fc+3\sum_Ou_j\ge4q,\qquad
 \sum_O g_j(T)\ge4q\ \text{if the subset is mandatory}.     \tag{Z-P}\label{eq:dir-z-p}
\]
Apply \eqref{eq:common-flow}, with mandatory minima four
and allowance \(3(fc+\sum u_j)\); the mandatory-subset
condition implies the general minimum condition by monotonicity.
If all rows are mandatory, no special allocation is needed.

Round the marked selection by the category and
block circulation used above. The local row recovery \eqref{eq:common-row} applies
with \(V=0\): all rows are sparse, mandatory rows are filled
exactly, and the others have shortfall at most two and
\(z\ge4\). Thus integral positive repairs
\(U_i\ge0\) satisfy every row cap, and their sum
is at most \(fc+\sum u_j\). Allocate that sum among
the indicated \(C,O\) reserves. On \(C\) the repeated
degree is \((h+4)/3-U'_j\), in \([0,h]\); the
column two-cap follows from \(3U'_j\le2r-2\).
The repeated \(C\) total is at most
\(f(h+4)/3\le h(l+1)\), since \(4f\le2h\).
On \(O\) the residual repeated degree before repair
is in the floor/ceiling bracket of
\((H-\text{boost}_j)/3\), between \(u_j\) and \(h\);
the upper bound uses \(h\ge5\).
The column two cap follows from the boost cap and
integrality exactly as above. The balanced profile
recovers signed permutations of total length \(4m\).
It remains to show that a failure of \eqref{eq:dir-z-p} permits
the opposite sign on the same matrix.

\paragraph{Geometry forced by a deficient positive cut.}
For a nonspecial column with a zero,
\(g_j\ge\min(4,q-z_{Tj})\); a zero-free column has
\(g_j\ge\min(2,q)\). For \(q\ge7\), the credited
contribution \(g_j+3u_j\) is at least four on a
nonspecial column with a zero (if \(u=0\) then
\(z'\le3\); if \(u=1\) then \(z'\le6\); if \(u\ge2\)
the credit alone suffices). It is at least three
on a special, and at least four on a zero-free
column with at least two ones in \(T\), otherwise
at least two. Every credited contribution is at
least two. If \(d\) counts the zero-free columns
with at most one \(T\)-one, then
\[
 \sum_O(g_j+3u_j)+3fc\ge
 \max\{2N+3fc,\,4N-2d-2+3fc\}.                       \tag{Z-G}\label{eq:dir-z-g}
\]
Moreover, if \(z'\ge7\), the surplus above four
is at least \(\min(2h-6,z'-7)\), by
\(3u\ge\min(2h-2,z'-3)\).

For \(q=4\) each credited outside contribution is
at least one; for \(q=5,6\) it is at least two,
by the same \(u=0\) versus \(u\ge1\) distinction.
Since \(N\ge11,3fc\ge6\), these subsets pass.
For \(q=1\) the \(C\) credit suffices. For \(q=2,3\)
a reserve total at least four suffices; otherwise,
after special allocation at most one column has
two or more zeros, and each other column supplies
at least \(\min(2,q-1)\) before credit. In the
all-mandatory exception only the mandatory tests
are needed. Thus a global failure satisfies
\[
 q\ge7,\qquad q>N/2,\qquad
 d>2(N-q)+2\ge2(h-f)+2\ge10.                          \tag{Z-GF}\label{eq:dir-z-gf}
\]
Here the strict inequalities follow from \eqref{eq:dir-z-g}
and the actual deficient cut, not from an arbitrary
large subset.

Mandatory rows can occur only for \(f=1\), and have
at most two outside holes each. For mandatory \(T\)
with \(q\ge2\), the ordinary baseline
\(\min(2,q-z_{Tj})\ge2-2z_{Tj}/q\) gives
\[
 \sum_Og_j\ge2N-4-2s_0,\quad
 \sum_Og_j\ge4N-2d_0-8-4s_0\quad(q\ge4),              \tag{Z-M}\label{eq:dir-z-m}
\]
where \(s_0\) counts specials and \(d_0\) all zero-free
outside columns. The second bound uses
\(\min(4,q-z_{Tj})\ge4-4z_{Tj}/q\); dense columns
lose at most two, special columns at most four.
For \(q=1\), at least \(N-2-s_0\) supported nonspecial
cells suffice. The first bound proves \(q=2,3\).
For \(q=4\) it suffices when \(N\ge14\), or
\(N=11,r\ge7,s_0\le1\); if \(r=4\) all four
mandatory rows imply no specials. Therefore a
mandatory failure has \(q\ge5,r\ge7,s_0\le1\)
and \(q>(N-4)/2\); the latter even follows with
\(N-3\) replacing \(N-4\). These inequalities
imply \(d_0\ge3\) by \eqref{eq:dir-z-m}, and \(K<q\).
In both kinds of failure at least three outside
columns are zero-free, so every marked row has
outside mass at least three.

\paragraph{Admission of the opposite-sign repairs.}
Now take \(P=2m-1,Q=2m+1\), with no negative
repairs. The marked \(C\) block remains zero.
Place \(K\) positive column repairs on any one
column of \(C\), zero elsewhere. This is feasible:
\(3K=h-2f\le h-2\) and \(3K\le2r+1\).
For global failure the second inequality follows
from \(q>N/2,q\le r\), giving \(h-f<r\);
for mandatory failure \(f=1\),
\(q>(N-4)/2\) implies \(h<r+5\le2r+3\).
The repeated \(C\) quotas are \(k-U'_j\), all
nonnegative, at most \(h\), with sum \(fk-K=hl\).
The last identity follows from \(f=3l+1,h=3k+2\).
The two-cap on each \(C\) column is precisely
\(3U'_j\le2r+1\).

We claim that the deficient \(T\) has at least \(K\)
rows with five or more outside twos. For a global
failure \(K<q\) follows from \(h-f<q\) or directly
from \(N<2q\), \(r\ge q\), \(h-f=N-r<q\).
If fewer than \(K\) are eligible, there are
\(L_0\ge q-K+1\ge2\) rows with at most four twos.
On the \(d\) bad dense columns they have at least
\(d-4\) ones apiece, while each such column has at
most one \(T\)-one. Thus \(L_0(d-4)\le d\), impossible
for \(d>10\).

For a mandatory failure each low-two row has at
least \(N-6\) outside ones. The contributions from ones
alone give \(\sum g_j\ge\min(5,L_0)(N-6)\), since
the total cap is at least five and each column has
at most \(L_0\) such ones. Indeed
\(\min(5,x)\ge x\min(5,L_0)/L_0\) for \(0\le x\le L_0\).
Here \(L_0\ge q-K+1\ge(4q-N+4)/3>(N-4)/3\).
For \(N\ge17\), \(L_0\ge5\) and
\(5(N-6)\ge4(N-4)\ge4q\).
For \(N=14\) the failure has \(r\ge7\), \(q\ge6\),
\(h=5\) or \(8\), \(K\le2\); again \(L_0\ge5\).
For \(N=11\), \(r=7,h=5,K=1\); all \(q\) rows
would be low-two. In this case \(z'_j\le7,u_j\le2\),
so total caps are at least eight, and the contributions from ones
give at least \(5q\). These are all
possible \(N\equiv2\pmod3\). Each contradicts failure.

Choose any \(K\) eligible rows in the deficient
subset and give each \(U_i=1\); the others have
\(U_i=0\). The exact marked outside factor
with cell capacity three on every nonzero has
row totals and row-two caps
\[
 D_i=2a_i+b_i-2-3U_i,\qquad W_i=b_i+2z_i-1-6U_i
\]
and column total intervals and two caps
\[
 [\max(0,T_j-3h),T_j],\qquad
 T_j=2h+2a_j+b_j-2,\quad E_j=b_j+2z'_j-1.
\]
Every quantity is nonnegative: unrepaired rows
have mass at least three and \(z_i\ge1\); repaired
rows have \(b_i\ge5\) and \(z_i\ge1\).
On outside columns with no zeros the margin
forces \(b_j\equiv1\pmod3\); otherwise \(2z'_j\ge2\).
Also \(3U_i\le2z_i+1\). These are the original
negative line targets and category caps after
subtracting the zero \(C\) block.

\paragraph{Every upper cut of the negative factor passes.}
For clarity, let \(A_{Bj},B_{Bj}\) count ones and
twos in a set \(B\) of marked rows, and let bars
denote complements within the marked rows.
Use the network with source-row capacity \(D_i\),
row-two capacity \(W_i\), nonzero cell capacity three,
column-two capacity \(E_j\), and column-sink
capacity \(T_j\). Ignore the lower totals temporarily.
Normalize a source-side cut so that included row-two
nodes form \(E\subset I\) within included row nodes
\(I\), and included column nodes also include their
column-two nodes. Adding the latter removes a
nonnegative incoming cut contribution and incurs
no outgoing column-two arc; removing row-two nodes
whose row is excluded has the analogous property.
Partition outside columns into \(J,K_c,L_c\):
both nodes, two-node only, neither.
Write \(D_0=I\setminus E\), and subtract the
total row demand from the cut capacity.
Expanding the row capacities and collecting the
cell counts gives the exact slack
\[
\begin{aligned}
 &\sum_{i\in D_0}(1+2z_i-3U_i)+
 \sum_{i\in E}(2+3U_i)\\
 &+\sum_{j\in J}(2A_{\bar I j}+B_{\bar E j}+2h-2)\\
 &+\sum_{j\in K_c}(A_{Ij}+B_{\bar E j}+2z'_j-1)
 +\sum_{j\in L_c}(A_{Ij}+2B_{Ej}).
\end{aligned}                                                    \tag{Z-U}\label{eq:dir-z-u}
\]
If \(D_0\ne\varnothing\), the \(K_c\) terms are
nonnegative since the first two counts contain
at least the nonzeros of \(D_0\); all other terms
are nonnegative. For \(I=\varnothing\), the \(K_c\)
terms are \(b_j+2z'_j-1\ge0\).
Thus only \(E=I\ne\varnothing\) can be bad.
For such \(I\) minimize the column terms separately.
The minimum is negative only when it is \(-1\),
at a zero-free column with two-support exactly \(I\).
All other costs are nonnegative integers. If \(t=|I|\),
\(b_0\) is the number of columns in that dense group
and \(p_0\) counts positive-cost columns, failure
requires \(b_0>p_0+2t\).
In particular \(t\equiv1\pmod3\) by the margin.
Every other dense group has positive cost: its
two-support differs from \(I\) by at least two
positions (sizes are both one modulo three);
the \(K_c\) cost is that distance minus one,
and the other costs are positive.

We show this dense group contradicts the actual
deficient positive cut \(T\). On its \(b_0\) columns,
\(g_j(T)\ge\min(2,q)\), and for \(q>t\),
\(g_j(T)\ge\min(H,q,q-t+2)\): at most \(t\) of
the entries are twos, and the two cap is two.
For \(q\le t\), since a deficient cut has \(q\ge5\),
these columns alone give \(2b_0>4q\).
For \(q=t+1,t+2,t+3\) with \(t\ge4\) the respective
bounds \(3,4,5\) times \(b_0\ge2t+1\) exceed \(4q\).
For \(q\ge7,q>t+3\), group columns contribute
at least six, other dense columns at least two
and number at most \(p_0\).
For a global cut add the remaining nondense
credit baseline four minus special loss at most two:
\[
 4N+2b_0-2p_0-2+3fc\ge4q .
\]
For a mandatory cut instead use the hole budget
as in \eqref{eq:dir-z-m} with total loss at most sixteen:
\(4N+2b_0-2p_0-16\ge4r\), since \(h-f\ge4\).
The only leftover mandatory cases are \(t=1,q=5,6\);
group columns then contribute at least \(q\).
Using baseline two and hole/special loss at most
eight gives \(2N-8+(q-2)b_0\ge4q\), since
\(N\ge11,b_0\ge3\). All contradict the same failure.
Thus all negative upper cuts pass.

\paragraph{Every lower cut of the negative factor passes.}
Reverse the network to test saturation of the
positive column lower totals \(\max(0,T_j-3h)\)
under the same row and category caps. Take a set
\(J\) of included columns with positive lower demand,
\(E\subseteq J\) its included two nodes (a column's
two node not associated with an included column
can be removed without increasing the cut).
Write \(D_0=J\setminus E\). Normalize included row
nodes to include their row-two nodes, and partition
marked rows into \(I,K_r,L_r\), both nodes, two-node
only, neither. For sets of rows and columns write
\(A_{B,F},B_{B,F},Z_{B,F}\) for the corresponding
one, two and zero counts. Subtracting the total
positive column lower demands from the cut and
expanding gives
\[
\begin{aligned}
 &(h+2)|J|-|D_0|+\sum_{i\in K_r}(2z_i-1-6U_i)
       -2|I|-3U(I)+2Z_{I_{\rm all},D_0}\\
 &+2A_{I,O\setminus J}+B_{I,O\setminus J}+B_{I,D_0}\\
 &+B_{K_r,O\setminus J}+A_{K_r,J}+B_{K_r,D_0}\\
 &+A_{L_r,J}+2B_{L_r,E}.                              \end{aligned}
\tag{Z-L}\label{eq:dir-z-l}
\]
Here \(I_{\rm all}\) denotes all marked rows.
For example the reverse cut contribution before
cancellation is the sum of included row totals
\(D_i\), included row-two-only caps \(W_i\),
three times each crossing nonzero cell, the column
two caps on \(D_0\), minus \(\sum_{j\in J}(T_j-3h)\).
Substitution of the displayed line targets yields
\eqref{eq:dir-z-l}.

Suppose the slack is negative and put \(j_*=|J|\ge1\).
Let \(S_0\) be the \(p\) rows of \(I\) whose combined
row term
\(-2-3U_i+2a_{i,O\setminus J}+b_{i,O\setminus J}
+b_{i,D_0}\) is negative. Their outside-\(J\)
mass is at most \(1+3U_i\), so their support there
is at most four and its aggregate at most \(p+3K\).
The other \(I\) terms are nonnegative, and an
unrepaired \(K_r\) term is nonnegative. A repaired
\(K_r\) term is at least \(-5\).
Consequently for \(j_*\ge2\),
\((h+1)j_*<2p+5K\), using disjointness of the row
groups. If \(j_*=1\), each repaired row has at least
four twos outside \(J\), hence its combined \(I\)
or \(K_r\) deficit is at most one, giving
\(h+1<2p+K\).
Both imply \(p\ge3\), using \(h\ge5,3K=h-2f\le h-2\).
Also \(j_*<p\), since
\(j_*<(2p+5K)/(h+1)\le p/3+5/3<p\).
As \(r\le N-4\),
\(j_*<(N+1)/3\), hence \(N-j_*>7\) or at least
\(N-j_*\ge8\). The \(S_0\) rows therefore have at
least four zeros outside \(J\) together with \(C\),
so none is mandatory. Any one of them bounds the
number of dense outside columns by \(d_0\le j_*+4\).

For a mandatory deficient cut we now have
\(q\le r-p\). Formula \eqref{eq:dir-z-m} gives
\(4N-2d_0-16\ge4(r-p)\), since
\(d_0+8\le j_*+12\le2(h-f+p)\);
contradiction. For a global deficient cut, if
\(j_*+4\le2(h-f)\), \eqref{eq:dir-z-g} gives at least \(4r\).
Otherwise \(j_*\ge2(h-f)-3\ge5\), and
\[
 p>((h+1)5-5K)/2\ge(10h+25)/6,\qquad p\ge13.
\]
For each column outside \(J\) let \(k_j\) count
its nonzeros in \(S_0\). It has \(z'_j\ge p-k_j\).
If \(k_j\le3\), then \(z'_j\ge10\) and its surplus
above the credited baseline four is at least
\(4-k_j\), by the estimate following \eqref{eq:dir-z-g}.
If \(k_j\ge4\) the claimed bonus \(4-k_j\) is
nonpositive, so adds no extra requirement to the
column's existing baseline. Thus the aggregate
additional bonus is at least \(4(N-j_*)-p-3K\).
Adding it to the baseline \(4N-2d_0-2+3fc\)
exceeds \(4r\): even dropping the positive net
\(C\) credit gives the excess lower estimate
\[
 \begin{aligned}
 &4r+8(h-f)-6j_*-p-3K-8\\
 &\quad>4r-3p+8(h-f)-8K-8\\
 &\quad\ge r+8(h-f-K-1)>0 ,
 \end{aligned}
\]
where \(6j_*<2p+5K,\ p\le r\), and
\(h-f-K=(2h-f)/3\ge3\).
This also contradicts the same deficient positive
cut. Hence no negative lower obstruction exists.

By the simultaneous row/column conclusion following
\eqref{eq:common-flow}, the upper and lower tests give one integral
factor meeting both bounds.
Divide the marked weights by three. The balanced repairs,
column bounds and repeated \(C\) total \(hl\) give Lemma~6.
The two signs both have \(P+Q=4m\). Thus every
zero-\(C\) case has the claimed signed bound,
without imposing the exceptional forward resource.

\subsection{Common positive preparation}\label{sec:backward-common}
Return to the positive budget \(P=2m+2,\ Q=2m-2\).
We retain \eqref{eq:dir-b-r}, put \(e_i=g_i-1\), and assume
that the marked block on \(C\) is nonzero and
\(F_i\le4+2a_i+b_i+T_i\) on every marked row.
Here \(T_i\) counts its \(C\)-twos; subsets of marked rows are written \(T_*\) or \(J_*\).
In particular no genuine surplus is present.
We have \(h\ge6\): if \(h=5\), \eqref{eq:dir-b-r} forces
\(f=1,S=0\), whereas a nonzero marked \(C\)-entry
has positive charge, as shown below.

We construct nonnegative integral row plans
\((x,y,t,d,\lambda,L)\). The first three entries
are fixed \(C\)-two, \(O\)-one and \(O\)-two
boost amounts; \(d\) is remaining outside demand,
\(\lambda\) its mandatory minimum, and \(L\) a
trim of baseline mass. Always fully select all
marked \(C\)-ones, contributing \(F\) boost units.
Put \(c_2=T\min(2,e_i)\). The row plans satisfy
\[
 0\le x\le c_2,\quad 0\le y\le a,\quad 0\le t\le2b,
 \quad 0\le\lambda\le d,\qquad
 F+x+y+t+d-L=4.                                    \tag{P-B}\label{eq:dir-p-b}
\]
If \(F>4\), set \(L=F-4\), all other amounts zero.
There is enough trim capacity on \(O\) and on
\(C\)-twos by the no-surplus condition; \(L\le e_i\).
Otherwise \(L=0\).

For \(f=1\), \(F+T\le1\). The congruences
\(F+a\equiv z-1\) and \(T+b\equiv z+1\pmod3\)
and \(w(z)\ge1\) for \(z>0\) give \(e_i\ge F+2T\).
Indeed \(e_i=F+\min(b+w(z),2T+1)-1\);
for \(T=1\) we need \(b+w(z)\ge3\).
For \(z=0,1,2,3,4\) this follows by substituting
\(b\equiv z\) and \(w=0,2,1,3,2\), respectively,
using the dense charge condition when \(z=0\).
For \(z\ge5\), \(w(z)\ge3\).
For \(T=0\) the sparse bound is immediate, and
the dense bound follows from \(b\equiv1\).
Thus \(x=2T\) is permitted.
If \(F+T>0\) and \(z\le1\), set
\(y=\min(4-F-x,a)\), \(t=4-F-x-y\), \(d=\lambda=0\).
The one-count congruence implies that any
positive \(t\) is at most two and \(a\le2\);
there is at most one outside hole. When \(z=0\),
\(F+y\ge2\). For all remaining rows set \(t=0\),
\(y=1\) if \(T=1,z\in\{2,3\}\), otherwise zero,
and \(d=4-F-x-y\). The one-count congruence
ensures the required one exists. Set \(\lambda=d\)
exactly for \(F=T=0,z\le3\), otherwise zero.
Thus mandatory rows are precisely the marked
\(C\)-zero rows with at most two outside holes
and each has residual demand four.

For \(f\ge4\), if \(z=0,F\le4\), put \(x=0\),
\(y=\min(4-F,a)\), \(t=4-F-y\), \(d=0\).
Because \(F+a\equiv2\), either \(t=0\), or
\(F+a=2,t=2\). In the latter case \(a\le2\),
\(b=N-a\), \(N\ge f+3\), and \(e_i\ge2\).
In both cases \(F+y\ge2\).
If \(z>0,F+T=f,F\le4\), put \(x=4-F\),
all outside amounts zero. This fits \(c_2\):
\(e_i\ge F\); for \(F=0\), \(b\equiv z\) implies
\(b+w(z)\ge3\), by the same five small zero-count
values above and \(w(z)\ge3\) for \(z\ge5\).
Hence \(e_i\ge2\) if \(F=0\); if \(e_i=1\)
then \(F=1,T=f-1\ge3\).
For \(z=1,F+T<f\), there is exactly one \(C\)
hole and no outside holes. Set
\(x=\min(4-F,c_2)\), \(y=\min(4-F-x,a)\),
\(t=4-F-x-y\), \(d=0\). If \(t>0\), the charge
\(e_i=F+\min(b+2,2T+1)-1\) and \(F+T=f-1\)
force \(T=0,F=3,f=4,a=0,t=1\).
To see this, if \(T>0\) and \(e_i\ge2\), then
\(c_2=2T\) covers \(4-F\), since \(F+T\ge3\).
If \(e_i<2\), then \(F=0,b=0,e_i=1\)
and \(a=N\) supplies all missing units.
The remaining \(T=0\) case with \(F\le4\)
has \(F=f-1=3\).
Thus \(t\le e_i\) whenever it is positive.

In the remaining case \(f\ge4,z\ge2,F+T<f,F\le4\)
put
\[
 y={\bf1}_{F=0,\ z\le3},\quad
 x=\min(c_2,\max(0,4-F-a-2b)),\quad
 t=0,\quad d=4-F-x-y,\quad\lambda=0 .
\]
When \(y=1\) the one-count congruence gives \(a\ge1\),
and \(F+y\le4\). Except for an integer singleton-one
row, the full boost capacity is at least four
(it is positive and one modulo three).
If \(T>0\) and \(e_i<2\), the first arm of the
charge gives \(b+w(z)+F\le2\); \(w(z)\ge1\) and
\(z\le2w(z)\) give \(z\le4\).
Then \(a+b\ge N-4\ge3\), and in fact
\(N=h+r-f\ge f+4\ge8\), so \(a+b\ge4\).
No extra \(C\)-two boost is necessary in this
case. If \(e_i\ge2\) the entire \(2T\) capacity
is available; if \(T=0\) the outside capacity
alone suffices. Thus for every nonsingleton
\(d\le a+2b-y\).
All active rows are sparse and have a \(C\)-hole.
There are no mandatory rows for \(f\ge4\).
For \(z=2,3\) every active row has \(F+y\ge1\).
The only uncharged fixed outside one boosts occur
when \(e_i=0,y=1\), whence \(F=0,z=2,b=0\)
(the nonfull \(C\) condition and \(f\ge4\) give
\(T>0\), so \(w(z)=1\)).
They have at most one outside hole.

\paragraph{Simultaneous fixed weights and the protected column.}
Let \(K_0\subseteq O\) have at most one element.
If a singleton-one marked row exists and some
outside column has at least two zeros, choose
one such column as \(K_0\); otherwise take it empty.
Rows with \(t>0\) are inactive and forbid at most
three outside columns (at most two ones and one
hole). Since \(N-r=h-f\ge4\), after excluding
\(K_0\) they each have at least \(r\) eligible
outside two cells. Choose an injective placement
of their fixed two boosts, maximizing the number
assigned to columns having zeros. Existence
follows by greedy injection and then finite
maximization. If some slot is on a dense column,
every unused nondense column is either protected
or forbidden for that row: otherwise moving that
one slot improves the maximum. Hence at most
\(3+|K_0|\) nondense columns remain unused.
This argument is independent of the reserve setting.

Choose uncharged one boosts injectively among
their supported outside ones; each eligible row
has at least \(N-1\ge r\) such cells. All other
one boosts may be chosen separately within their
cell capacities. Allocate \(C\)-two boosts with
cell capacity \(\min(2,e_i)\), and trims with
baseline capacity on \(O\) and \(C\)-twos.
These allocations concern disjoint cell categories
or disjoint row regimes. Let \(G\) be the resulting
scaled fixed marked selection and \(\nu_{ij}\)
the fixed outside one-boost array. Let \(\delta_j\)
be its net correction from the marked baseline
and \(\rho_j\) the fixed outside two boost in
column \(j\). The column bounds are
\[
 -S\le\delta_j\le S+1,\quad \delta_j\le S\ (j\in C),
 \quad 0\le\rho_j\le2,\quad \rho_j=0\ (j\in K_0).
                                                               \tag{P-W}\label{eq:dir-p-w}
\]
For the lower bound use \(\sum L_i\le S\).
For the upper bound each charged correction on
a cell is at most \(e_i\), and at most one extra
uncharged one unit occurs per column. For \(f=1\)
there are no uncharged fixed ones and the possible
excess is a two slot of size at most \(e_i+1\);
injectivity bounds it by one per column. Inside
\(C\) even this extra unit never occurs. Net
correction over \(C\) is nonnegative row by row:
the inside one boosts cover every inside trim.
For \(f\ge4\), \(\sum\rho_j\le S\).
For \(f=1\), \(\sum\rho_j\le2(a_C+b_C)\),
where \(a_C,b_C\) are the marked counts on its
sole column. In either case
\(\sum\rho_j\le2(r-|J_*|)\) for any active subset
\(J_*\), because all fixed two slots belong to
inactive rows.

\paragraph{Reserves with or without extra slots.}
Put \(H^0_j=2h+4-\delta_j\) on \(O\);
by \eqref{eq:dir-p-w} and \eqref{eq:dir-b-r}, \(H^0_j\ge14\).
Define
\[
 \begin{aligned}
 c_j&=\min\{\lfloor(h+4-\delta_j)/3\rfloor,
                  (\alpha_j+2z'_j-2)/3\}\ (j\in C),\\
 u_j^0&=\min\{\lfloor(H^0_j-5)/3\rfloor,
                  \max(0,\lfloor(z'_j-1)/3\rfloor)\}\ (j\in O).
 \end{aligned}
\]
Here \(\alpha_j\) counts marked ones, \(z'_j\)
marked zeros. The second \(C\) quantity is a
nonnegative integer by the column congruence
\(\alpha_j+2z'_j\equiv2\pmod3\).
Both first quantities are nonnegative by \eqref{eq:dir-p-w}.
Let \(C_0=\sum_Cc_j\). With the extra setting on,
choose \(\min(\#\mathcal A,\max(0,4-C_0-\sum u^0))\)
distinct special columns from
\(\mathcal A=\{j\in O:2\le z'_j\le3,\rho_j=0\}\).
With the setting off choose none. Denote the
special set by \(J\), \(u_j=u^0_j+{\bf1}_{j\in J}\).
Then
\[
 H_j=H^0_j-3u_j,\quad B_j=2z'_j+2-6u_j-\rho_j,\quad
 R_0=C_0+\sum_O u_j.                                 \tag{P-R}\label{eq:dir-p-r}
\]
The base clipping threshold is at least three.
All \(H_j\ge5,B_j\ge0\), by splitting dense,
nonspecial with a zero, and special columns.
On a nonspecial zero column the uncorrected
two cap is at least four, on a dense column
it is two; a special has \(u=1,z'=2,3,\rho=0\).
Nonspecial \(u=0\) implies \(z'\le3\);
\(u=1\) implies \(z'\le6\).
Also \(3u\ge\min(9,z'-3)\) if \(z'\ge7\).
There are at most four specials and
\(|J|\le\max(0,4-C_0)\), and \(|J|\le R_0\).
With extra on, \(R_0<4\) implies every column
with \(\rho_j=u_j=0\) has at most one zero.
With extra off no such exhaustion assertion
is made. These are distinct hypotheses.
In particular, when a protected column with at
least two zeros exists and extra is on,
\(R_0\ge1\): either its base reserve is positive,
or the exhaustion statement would be violated.
If all outside columns instead have at most
one zero and a singleton row occurs, the
same-matrix bridge of the direct backward construction applies.

\paragraph{Exact positive flow or an actual deficient cut.}
Let \(X=\{i:d_i>0\}\). For active outside cells
the remaining capacity is \(A_{ij}-\nu_{ij}\);
all other remaining capacities are zero. Indeed
active rows have no trim or fixed two boost and
only the fixed one boost can occupy an outside
cell. For a subset \(T_*\subseteq X\), write
\[
 \widehat g_j=\min\{H_j,a_{T_*j}-\sum_{i\in T_*}\nu_{ij}
                      +\min(2b_{T_*j},B_j)\},\qquad
 g_j=\min\{H_j,a_{T_*j}+\min(2b_{T_*j},B_j)\}.
\]
The first is the actual minimized column cut.
The second is an idealized capacity used only
to bound a failure; the column caps and the
subset remain exactly the same.
The source-to-row capacities are \(d_i\), and the row minima
are \(\lambda_i\). Minimizing the column cuts after fixing the
source-side rows gives the following two actual cut families
\[
 \sum_O\widehat g_j\ge\sum_{i\in T_*}\lambda_i,\qquad
 \sum_O\widehat g_j+3R_0\ge\sum_{i\in T_*}d_i .
\]
If both hold, \eqref{eq:common-flow} gives one integral
boost meeting all minima and total at least \(\sum d_i-3R_0\).
Round by the category, line, block and global circulation.
For each marked row apply \eqref{eq:common-row} with \(V=0\)
and \(t=v_i=(2(F+a)+T_i+b+4)/3\).
Its shortfall is at most
\(\lceil(d_i-\lambda_i)/3\rceil\).
Trimmed rows have exact degree and two subtotal no greater
than the rounded baseline; dense rows have exact degree
and \(F+y\ge2\). One-hole rows have exact degree.
For \(z=2,3\) an incomplete row has \(F+y\ge1\) and
\(d_i\le3\), giving \((k,c)=(1,1)\); for \(z\ge4\)
use \((2,0)\). Untrimmed completed sparse rows use \((0,0)\).
All row caps hold, with \(U_i=v_i-s_i\ge0\).
The global rounding
bounds \(\sum U_i\le R_0\); allocate this integer
sum among the column reserves.

All marked \(C\)-ones are fixed at one. Their
column cap is therefore \(3U'_j\le\alpha_j+2z'_j-2\).
On \(C\) before repair the residual repeated
degree lies in the bracket of \((h+4-\delta_j)/3\),
and on \(O\) in the bracket of
\((H^0_j-\text{added boost}_j)/3\).
The reserve definitions give the lower bounds \(c_j,u_j\).
For the upper bounds, \(-\delta_j\le S\le h-2f-3\) gives
\(h+4-\delta_j\le2h-2f+1\le3h\) and
\(H^0_j\le3h-2f+1\le3h\). Added boosts are nonnegative.
All interval endpoints for the repeated degree are integral,
so the rounding brackets preserve them. Subtracting the
allocated repair leaves a degree in \([0,h]\).
The outside scaled two subtotal is at most
\(b_j+\rho_j+B_j=3(P-v_j-2u_j)\), an integer
multiple of three, so the bound survives rounding.
The total repeated degree on \(C\) is at most
\(\lceil f(h+4)/3\rceil\le h(l+1)\), by block
rounding and nonnegative inside correction.
Indeed \(f=3l+1\) and \(h\ge2f+3\) give
\(f(h+4)\le3h(l+1)\), and the right-hand quota
\(h(l+1)\) is integral. Positive repairs only
decrease the residual repeated degree.
The balanced profile gives the original signed
representation with length \(4m\), as above.

Otherwise choose one failed subset of the actual
network. Remove rows with zero corresponding
demand; this does not increase its cut capacity
and preserves the failed inequality. It is
nonempty by nonnegativity. In a mandatory failure
all remaining rows have \(\lambda_i=d_i=4\) and
\(\nu_{ij}=0\); hence
\[
        \sum_Og_j<4|T_*|.                              \tag{P-M}\label{eq:dir-p-m}
\]
In a global failure, write \(v_j=\sum_{i\in T_*}\nu_{ij}\).
The cell constraints give \(0\le v_j\le a_{T_*j}\), and
\[
 0\le g_j-\widehat g_j
 =\min(H_j,w_j)-\min(H_j,w_j-v_j)\le v_j,
 \qquad w_j=a_{T_*j}+\min(2b_{T_*j},B_j).
\]
Since \(\sum_O\nu_{ij}=y_i\) and active rows have \(t_i=L_i=0\),
\eqref{eq:dir-p-b} gives \(d_i+y_i=4-F_i-x_i\).
Adding the loss bound to the strict actual deficiency therefore
gives, for this same subset,
\[
        \sum_Og_j+3R_0<\sum_{i\in T_*}(4-F_i-x_i).       \tag{P-G}\label{eq:dir-p-g}
\]
The filtered subset retains its strict actual deficiency,
and the transferred inequalities use that same subset, matrix,
row plans, placements, protected column, special set, losses
and reserves.
There is no assertion that a relaxed failed
inequality is itself sufficient to fail the actual
network. The terminal complementary arguments
must consume these data with their actual setting;
they may neither choose a different matrix nor
use the special exhaustion property when extra
is off. This is the common backward dichotomy.

\subsection{Multiple-column terminal construction}\label{sec:backward-multi}
Assume \(f\ge4\), use the extra setting on in \eqref{eq:dir-p-r},
and retain the actual protected column if it exists.
The singleton low-zero case is covered by the direct backward construction.
There are no mandatory rows. Let \(T_*\) be the actual
deficient subset in \eqref{eq:dir-p-g}, \(q=|T_*|\),
\(P_2=\sum_O\rho_j\), \(d_2=\#\{j:\rho_j>0\}\)
and \(s_0=|J|\). We have \(h-f\ge7\),
\(d_2\le r-q,\ P_2\le\min(S,2(r-q))\).

If \(q=1\) and \(R_0\ge2\), the credit suffices.
If \(R_0\le1\) and a fixed two slot is dense,
at most four nondense columns are unassigned
by preferred injection. Thus at least
\(N-d_2-4\ge h-f-3\ge4\) unblocked dense columns
support the row, each with capacity at least one.
Otherwise every nonspecial column has a two
cap at least two after slot loss (dense columns
have no loss, nondense have uncorrected cap
at least four). A nonsingleton has enough ideal
outside capacity for \(4-F-x\): the positive row plan
gives \(a+2b\ge d+y=4-F-x\), and every nonspecial
column with an available two-cap of at least two
and total cap at least five admits the full capacity
of its individual cell. If \(R_0=0\),
there are no specials; if \(R_0=1\), at most
one special can lose at most two units of the
singleton subset's capacity, covered by credit
three. For a singleton-one row the protected
column gives \(R_0\ge1\). If the one is in \(C\)
the ideal demand is at most three; otherwise
its supported outside one and the credit suffice.
All \(q=1\) cases contradict \eqref{eq:dir-p-g}.

For \(2\le q\le6\), when \(R_0<4\), exhaustion
leaves at least \(N-d_2-R_0\) columns with
\(\rho=u=0,z'\le1\). Each gives
\(g_j\ge\min(2,q-1)\).
For \(q=2\) the resulting capacity including
credit is at least \(N-d_2+2R_0\ge h-f+q\ge9\);
for \(3\le q\le6\) it is at least
\(2(N-d_2)+R_0\ge2(h-f+q)\ge4q\).
If \(R_0\ge4\), credit alone handles \(q=2,3\).
For \(q=4\), before slot loss each outside
column contributes \(g_j+3u_j\ge1+2u_j\):
if \(u=0\), \(z'\le3\) and there is at least one
supported entry; otherwise the credit suffices.
Thus the credited total is at least
\(N-P_2+2R_0\ge r+f+11\ge16\), since \(r\ge4\).
For \(q=5,6\) the same reasoning gives
\(g_j+3u_j\ge2+u_j\) before loss, and hence
\(2N-P_2+R_0\ge2(h-f+q)+4\ge4q\).
Thus any deficiency has \(q\ge7\).

\paragraph{Negative admission on that same deficient subset.}
For \(q\ge7\), on nonspecial nondense columns
the credited contribution before slot loss is
at least four, using \(u=0,1,\ge2\) as in \eqref{eq:dir-z-g}.
It is at least three on specials and two on
dense columns, or four when a dense column
has at least two ones in \(T_*\).
Let \(d_b\) count the dense columns with at most
one \(T_*\)-one. Restoring the slot losses gives
\[
 \sum_O(g_j+3u_j)+3C_0
 \ge\max(2N-P_2,\ 4N-2d_b-P_2-s_0+3C_0).
                                                               \tag{M-G}\label{eq:dir-m-g}
\]
Since \eqref{eq:dir-p-g} is strictly below \(4q\),
\(P_2\le2(r-q)\), and \(s_0\le4\), its first
lower bound gives \(2q+2(h-f)<4q\).
The second gives
\(2d_b>4(h-f)+2(r-q)-s_0+3C_0\).
Thus \(q>h-f\) and \(d_b>2(h-f)-2\ge12\).
Every marked row has outside support at least
\(d_b\), because these columns are dense.
Every row of \(T_*\) has a \(C\)-hole.

Take \(P=2m-1,Q=2m+1\),
\(K=\lceil(h-2f)/3\rceil\).
Column repairs on \(C\) may have integer caps
\[
 c_j^-=\min\{\lfloor(h-2)/3\rfloor,
                         \lfloor(2z'_j+1)/3\rfloor\}.
\]
The first cap is at least \(K\), since \(f\ge4\).
The sum of the untruncated second caps is at
least \((2\sum_C z'_j-f)/3\ge(2q-f)/3\).
Every row in \(T_*\) has a \(C\)-hole, which gives
the middle inequality. Since \(q\ge h-f+1\),
\(2q-f\ge2h-3f+2\ge h-2f+2\ge3K\).
Hence these caps have sum at least \(K\).
Therefore the truncated caps supply total \(K\):
if any truncation occurs at a cap at least \(K\),
that column alone suffices; otherwise sum the caps.
Choose \(K\) distinct repair rows in \(T_*\) with
\(b_i\ge6\). They exist: if fewer than \(K\) rows
qualify, \(L_0\ge q-K+1\ge2\) rows have at most
five outside twos. Each has at least \(d_b-5\)
ones on the bad dense columns, each column having
at most one \(T_*\)-one. This forces
\(L_0(d_b-5)\le d_b\), impossible for \(d_b>12\).
Set \(U_i=1\) on the chosen sparse rows, zero
elsewhere, and distribute the \(K\) column repairs
within the \(C\) caps; no outside column repairs
and no negative repairs are used.

On \(C\) use the scaled baseline, with the following
degree-neutral exception. Let \(Z_0\) contain all
dense marked rows with \(b_i=0\), and \(\chi_i\)
its indicator. Such a row has \(F_i\equiv0\pmod3\)
and charge \(F_i-1\ge1\), hence \(F_i\ge3\),
and \(T_i\ge1\) since \(f\equiv1\).
Thus \(2|Z_0|\le S\). Trim one unit from a \(C\)-two,
add one to a \(C\)-one of each such row.
Choose the boosted one only on a column with
\(h-2-3U'_j\ge|Z_0|\). At most one column
violates this inequality: two would imply
\(3K>2(h-2-|Z_0|)\). But the latter quantity
is at least \(2h-4-S\ge h+2f-1\ge3K\),
using \eqref{eq:dir-b-r} and \(3K\le h-2f+2\).
This is a contradiction. Each row has at least
three \(C\)-ones and so can avoid the risky column.
The repairs and these rows are disjoint.

Let \(\beta_j,\tau_j\) count these inside boosts
and trims. The repeated \(C\) degree is
\((h-2+\tau_j-\beta_j)/3-U'_j\), in \([0,h]\)
by the safe-column choice and \(|Z_0|\le S/2\).
The two cap follows by cancellation:
the scaled two subtotal is
\(h+b_j-2-\beta_j-3U'_j\), where \(b_j\)
counts the marked \(C\)-twos, and the required
cap is \(h+b_j+2z'_j-1-6U'_j\).
The cap on \(U'_j\) suffices.
The repeated \(C\) sum is
\(f(h-2)/3-K\le hl\), since the trims and boosts
balance. This is the repeated row two-cap for
the negative sign \(P=2m-1,Q=2m+1\).

We now give one complementary-cut proof also
usable in the single-column terminal argument.
For this multiple-column case let
\(\delta_{1i}=\chi_i,\delta_{2i}=-\chi_i\),
\(\delta_i=0\), and put \(a_+=0\).
The single-column case below will supply its
own inside corrections with the same interface.

\newpage
\subsection{Common complementary-cut lemma}\label{sec:complement}
Retain the same matrix and actual deficient
positive subset \(T_*\), \(q\ge7\).
For global failure the positive demand is at
most \(4q\). The columnwise proof of
\eqref{eq:dir-m-g} uses only \(q\ge7\), the actual
reserve bounds, and the slot losses. It therefore
applies also to \(f=1\), with its actual \(h,f\);
the multiple-column consequences \(h-f\ge7\)
and \(d_b>12\) are not assumed in that case. For mandatory failure, possible only
when \(f=1\), each row in \(T_*\) has \(C=0\)
and at most two outside holes, with \(s_0\le1\).
On nonspecial nondense columns their uncredited
capacity is at least
\(\min(4,q-z_{T_*j})-\rho_j\); hence summing
the hole loss costs at most eight, as in \eqref{eq:dir-z-m}.
The special loss from that baseline is at most
four each. All positive slots are on inactive
rows, \(P_2\le2(r-q)\). Dense columns have
\(u=0,H_j\ge6\).

For the negative factor use exactly \(K\) sparse
repair rows with \(b_i\ge6\), \(U_i=1\), others zero.
The inside selection changes from baseline by
\(\delta_{1i}\) on ones and \(\delta_{2i}\) on twos;
write \(\delta_i=\delta_{1i}+\delta_{2i}\).
In the multiple-column case these are as above.
In the single-column case assume the following
conditions, established in its admission below:
\(-1\le\delta_i\le1\), \(\delta_i=0\) on repair
rows, positive corrections supported on \(C\)-ones
whose number is \(a_+\), every subset has
\(\sum\delta_i\ge-2\), and a sum \(-2\) requires
two trimmed \(C\)-two rows in that subset.
For either case require \(\delta_{2i}\le0\), \(3K\le h\), and
\[
 1+2z_i-3U_i+\delta_{1i}\ge0,\quad
 2+3U_i+\delta_i\ge1.
\]
Let \(D\) count dense marked rows. For \(f\ge4\),
\(D+P_2\le2S\); for \(f=1\), with \(a_+,b_C\)
the marked one/two counts on \(C\), require
\(a_++2b_C\le h-5,\ D\le a_++b_C,\ 
P_2\le2(a_++b_C),\ 3K\le h-a_+\).
No further forward zero-budget is assumed.
The negative outside row totals and caps are
\[
 D_i^-=2a_i+b_i-2-3U_i-\delta_i,\qquad
 W_i^-=b_i+2z_i-1-6U_i-\delta_{2i},
\]
with the same column interval and two cap as
in \eqref{eq:dir-z-l}: \(T_j=2h+2a_j+b_j-2\),
\(E_j=b_j+2z'_j-1\).
All local quantities must be nonnegative.
For the multiple-column case, \(D_i^-\ge0\)
by dense support and repair eligibility; for
\(W_i^-\), sparse rows and repair rows meet
the bound, dense rows with \(b_i\ge1\) do too,
and the \(\chi_i=1\) correction handles the
remaining dense rows. The column nonnegativity
is the margin argument of the zero-\(C\) case.

\paragraph{Common complementary-cut lemma: negative upper cuts.}
Normalize cuts of the negative upper network
as in \eqref{eq:dir-z-u}. In the upper-cut slack the coefficient of a row demand is
\(-1\) for \(i\in I\) and zero otherwise; its two-cap occurs
once for \(i\in D_0=I\setminus E\), and not elsewhere.
Replacing the zero-\(C\) quantities \(D_i,W_i\) by
\(D_i-\delta_i,W_i-\delta_{2i}\) therefore adds
\(\delta_i-\delta_{2i}=\delta_{1i}\) on \(D_0\) and
\(\delta_i\) on \(E\). This gives \eqref{eq:dir-z-u}
with exactly these two row corrections. All column terms are unchanged.
If \(D_0\ne\varnothing\), the \(K_c\) terms
are nonnegative as before; the row terms are
nonnegative by admission. Empty \(I\) is trivial.
Thus a negative upper cut has \(E=I\ne\varnothing\).
Let \(t=|I|\), \(b_0\) the count of its cost \(-1\)
columns (dense and exact two-support \(I\)),
and \(p_0\) the number of positive-cost columns.
Then \(b_0>p_0+2t+\sum_{i\in I}\delta_i\),
so \(b_0\ge p_0+2t-1\).
Every other dense column costs at least one,
by the same support-distance argument as above.
Set \(s=|T_*\setminus I|\). On these \(b_0\)
columns the positive capacity is at least
\(\min(6,s+2)-\rho_j\), because \(q\ge7\).
Only inactive fixed-two rows of \(I\) can
have preboosted there, so their total loss
is at most \(2|I\setminus T_*|=2(t-q+s)\).
All of the following estimates are on this
same \(T_*\).

If \(q\le t,s=0,t>q\), the group gives
\(2(2t-1)-2(t-q)\ge4q\). If \(t=q,s=0\),
then \(I=T_*\) and group loss is zero.
Unless \(\sum_I\delta_i=-2\), \(b_0\ge2q\).
In the exceptional case the two trimmed \(C\)-two
rows lower global positive demand by four
(\(x=2\) each), while a mandatory set cannot
contain them. Capacity \(2b_0\ge4q-2\) suffices.
If \(q\le t,s=1,2\), group capacity is at least
\(3(2t-1)-2(t-q+s)\ge6q-7\ge4q\).
If \(q\le t,s\ge3\), it is at least
\(5(2t-1)-2t\ge4q\).
If \(q>t,1\le s\le3\), then \(t\ge q-s\).
The group gives
\((s+2)(2t-1)-2(t-q+s)\ge4q\);
subtracting \(4q\), the bound reduces to
\(2sq-2s^2-5s-2\ge0\) for \(q\ge7\).

In the remaining case \(s\ge4\), group columns
give six before loss, other dense columns at
least two and number at most \(p_0\).
The global baseline including credit is
\(4N+2b_0-2p_0-P_2-s_0\ge4q\), since
\(b_0-p_0\ge2t-1\),
\(N-q=h-f+r-q\), and \(P_2\le2(r-q)\).
In the mandatory case the hole/special losses
give \(4N+2b_0-2p_0-8-P_2-4s_0\ge4q\),
using \(f=1,h\ge6,s_0\le1\).
Every case contradicts the actual positive
deficiency. Thus every negative upper cut passes.

\paragraph{Common complementary-cut lemma: negative lower cuts.}
Use the reverse lower-demand cancellation \eqref{eq:dir-z-l}.
In the reverse cut, the included row nodes \(I\) contribute
their row demands and the two-node-only rows \(K_r\) their
two-caps, each once. Substituting \(D_i-\delta_i\) and
\(W_i-\delta_{2i}\) into that expansion therefore adds
\(-\delta_i\) on \(I\) and \(-\delta_{2i}\) on \(K_r\);
the column lower demands and cell crossings are unchanged. Let \(j_*=|J_-|\ge1\)
where \(J_-\) is the set of positive lower-demand
columns in the normalized cut, and \(S_0\) the
\(p\) rows of \(I\) with negative combined row
term. Each such row has outside-\(J_-\) mass
at most \(1+3U_i+\delta_i\); because repaired
rows have \(\delta_i=0\), its support there is at
most four, and aggregate support at most
\(p+3K+a_+\). A repaired row contributes at most
five deficit units in either row group, a
nonrepair dense \(K_r\) row at most one,
a nonrepair sparse \(K_r\) row none.
(The stated inside corrections give
\(\delta_{2i}\le0\) in both cases.)
A negative cut thus implies
\[
 (h+1)j_*<2p+a_++5K+D.                                \tag{M-L}\label{eq:dir-m-l}
\]
Moreover \(p\ge1\): if \(p=0\), for \(j_*\ge3\)
only \(K_r\) deficits remain, at most
\(5K+D<3(h+1)\). For \(j_*=1,2\), each repair
row has at least five or four twos outside
\(J_-\), so its \(K_r\) deficit is at most
zero or one respectively. The total is at
most \(D\) or \(K+D\), less than
\((h+1)j_*\). These contradict negative slack.
Any one \(S_0\) row therefore bounds the number
of dense outside columns by \(j_*+4\).

For a global positive deficiency the credited
baseline now gives at least
\[
 4N-2(j_*+4)-P_2-s_0
 \ge4q+4(h-f)-2j_*-12.
\]
Hence \(j_*>2(h-f)-6\), so \(j_*\ge9\) for
\(f\ge4\) and \(j_*\ge5\) for \(f=1\).
For \(f\ge4\), \(5K+D\le8h/3\).
For \(f=1\), writing \(a=a_+\), we have
\(a+5K+D\le(13h-15)/6\), by the interface
bounds \(3K\le h-a,D\le a+b_C,a+2b_C\le h-5\).
For \(f\ge4\), \(h\ge2f+3\ge11\) and \(j_*\ge9\)
give \(2p>9(h+1)-8h/3\), hence \(p\ge13\).
For \(f=1\), \(h\ge6\) and \(j_*\ge5\) give
\(2p>5(h+1)-(13h-15)/6=(17h+45)/6\ge147/6\).
This also gives \(p\ge13\).

For each column outside \(J_-\), write \(k_j\)
for its number of supported cells in \(S_0\).
Then \(z'_j\ge p-k_j\). If \(k_j\le3\),
\(z'_j\ge10\), so it is nonspecial nondense.
Its additional credited surplus above four,
before slot loss, is at least
\(\min(9,z'_j-3)-4\ge4-k_j\), by \eqref{eq:dir-p-r}.
If \(k_j\ge4\) no bonus is required.
The aggregate bonus is at least
\(4(N-j_*)-p-3K-a_+\). Together with the
credited baseline, its difference from \(4r\)
is at least
\[
 4r+8(h-f)-6j_*-p-3K-a_+-P_2-s_0-8.
\]
Since \(h\ge6\), \eqref{eq:dir-m-l} implies
\(6j_*<2p+a_++5K+D\).
Substitution, followed by \(p\le r\) and \(s_0\le4\),
gives the strict lower bound:
\[
 r+8(h-f-K)-2a_+-D-P_2-12.
\]
For \(f\ge4\) this is at least
\(r+(10/3)h-4f-6>0\) by \(K\le h/3\)
and \(D+P_2\le2(h-2f-3)\).
For \(f=1\) it is at least
\(r+(7/3)h+(2/3)a-5>0\) by \(3K\le h-a\)
and \(D+P_2\le3(h-5)\).
Thus the global positive cut could not fail.

For a mandatory positive deficiency only \(f=1\)
is relevant. From \eqref{eq:dir-m-l} and
\(a+5K+D\le(13h-15)/6\), \(j_*\le2p\):
it is immediate for \(j_*=1,2\), and for
\(j_*\ge3\), \(h j_*>(13h-15)/6\).
Also
\[
 j_*<2r/7+13/6\le r+h-8=N-7
\]
since \(h\ge6,r\ge q\ge7\).
Thus \(j_*\le N-8\).
Every \(S_0\) row has at least four outside holes,
so none is in the mandatory \(T_*\) or among
the inactive fixed-two rows (these have at most
one outside hole). If there are \(L_2\) such
slot rows, \(q\le r-p-L_2,\ P_2\le2L_2\).
The mandatory baseline is
\(4N-2(j_*+4)-8-P_2-4s_0\).
Subtract \(4q\) and use the disjoint counts:
the difference is at least
\(4h+4p-2j_*-20-4s_0\ge0\)
by \(h\ge6,j_*\le2p,s_0\le1\).
Again a contradiction. This proves all negative
lower cuts for either regime.

The upper and lower tests give one integral factor by the
simultaneous row/column conclusion following \eqref{eq:common-flow}.
Together with the admitted \(C\) selection and
balanced repairs, uniform repeated completion
and the fixed-profile recovery yield signed
length \(P+Q=4m\). This finishes the
multiple-column case. The one-column case
will use precisely this lemma, after proving
its own small-cut and inside-repair admission.

\subsection{Single-column terminal construction}\label{sec:backward-single}
Write \(C=\{j_C\}\), and let \(a,b,z_C=r-a-b\) count its
marked ones, twos and zeros. In this paragraph these are column
counts, not the outside row counts \(a_i,b_i\).
The positive row gate gives \(a+2b\le S\le h-5\), and
\(a+b>0\), \(h\ge6\), \(2h+a+2b\equiv1\pmod3\).
Every dense marked row has nonzero \(C\), so \(D\le a+b\).
Indeed a dense \(C\)-zero row would contain a zero.
The sole inside reserve is
\[
 c=\min\{\lfloor(h+4-a-2b)/3\rfloor,(a+2z_C-2)/3\}.
\]
It is a nonnegative integer, with first entry at least three.
Before choosing any reserves, select the extra setting as follows:
use extra off exactly when \(h=7,r=8,a=2,b=0\) and
all six \(C\)-zero marks have at most three full-row zeros.
Use extra on otherwise. The special-free case is justified
below without assuming exhaustion for the extra-off setting. Keep the protected column
if one exists. If all outside zero counts are at most one
and a singleton mark occurs, the low-zero singleton bridge already applies.
For \(h=6\), the charge and column congruence force
\(a=1,b=0,r\ge6,c\ge3\).

We first exclude all mandatory small subsets; that argument uses
the actual caps and number of specials, not reserve exhaustion.
It then disposes of the special-free input before the global
small-cut bounds.

\subsection{Mandatory small cuts: exhaustive scalar bounds}\label{sec:small-affine}
Every mandatory row is a \(C\)-zero mark with at most
two outside holes. Its full one count is congruent
to its full zero count minus one modulo three.
Consequently the total number of ones on a mandatory
subset is at least its total outside holes.
For \(q=1\) the crude capacity bound is
\(N-2-d_2-s_0\); for \(2\le q\le6\) it is
\(2N-4-P_2-2s_0\), using at most \(2q\) holes
and the pointwise lower bound \(\min(2,q-z_{T_*j})\)
before slot and special losses. These suffice when
\(h\ge13\), using \(d_2\le r-q\), or \(r\ge14\),
using \(d_2\le a+b\le h-5\), with \(s_0\le4\).

For the remaining range the following finite arithmetic
certificates are explicit. They enumerate column counts,
not matrices. Define \(s_m=\max(0,4-c)\).
Enumerate \(6\le h\le12,\ 1\le r\le13,\ a,b\ge0\),
\(0<a+b\le r,\ a+2b\le h-5\),
\(h+r\ge12,\ h+r\equiv0,\ 2h+a+2b\equiv1\pmod3\),
and \(1\le q\le\min(6,r-a-b)\).
Retain only tuples where
\[
 N-2-a-b-s_m<4q\quad(q=1),\qquad
 2N-4-2(a+b)-2s_m<4q\quad(q\ge2).
\]
There are exactly the thirteen tuples in the table.
For an actual outside column write \(x,y,z\) for its
one, two, zero counts in \(T_*\) and \(x',y',z'\)
for those in its complement among marks.
They are nonnegative integers satisfying
\(x+y+z=q,\ x'+y'+z'=r-q\) and
\(h+x+x'+2(y+y')\equiv1\pmod3\).
Let \(p,s\) be the slot and special indicators.
If \(p=1\) then \(y'\ge1\), since a slot belongs
to an inactive row; if \(s=1\) then \(p=0\) and
\(z+z'\in\{2,3\}\). An actual column has ideal capacity
at least
\[
 k=\min(5,x+\min(2y,B-2p)),\qquad
 B=\begin{cases}
 2(z+z')+2-6,&s=1,\\
 2,&s=0,\ z+z'=0,\\
 4,&s=0,\ z+z'>0 .
 \end{cases}
\]
For each table row the affine inequality
\[
 d k\ge\gamma-A_0z-B_0p-C_0s+E_0(x-z)                 \tag{S-A}\label{eq:dir-s-a}
\]
holds on every such column. All coefficients are integers.

\begin{center}
\small
\begin{tabular}{rrrrrr|rrrrrr}
\(h\)&\(r\)&\(a\)&\(b\)&\(q\)&\(s_m\)&
\(d\)&\(\gamma\)&\(A_0\)&\(B_0\)&\(C_0\)&\(E_0\)\\ \hline
6&6&1&0&4&1&2&4&0&3&3&1\\
6&6&1&0&5&1&2&5&0&3&3&1\\
6&9&1&0&6&1&3&6&0&6&6&1\\
7&5&0&1&4&2&2&4&0&3&3&1\\
7&5&2&0&3&2&3&6&1&6&6&1\\
7&8&0&1&6&1&3&6&0&6&6&1\\
7&8&2&0&5&1&5&10&0&10&10&2\\
7&8&2&0&6&\(0^*\)&3&6&0&6&0&1\\
8&4&3&0&1&3&1&1&1&1&0&0\\
8&7&1&1&5&1&2&4&0&4&2&1\\
8&10&3&0&6&1&3&6&0&6&6&1\\
9&3&0&2&1&4&1&1&1&0&0&0\\
9&9&2&1&6&1&3&6&0&6&6&1
\end{tabular}
\end{center}
Here the star means the original crude-bound exception
has \(s_m=1\), but the chosen scheme has no specials.
For complete reproducibility, the verification of \eqref{eq:dir-s-a}
consists of the following bounded loops for each row:
\[
 \begin{aligned}
 &0\le x\le q,\quad 0\le y\le q-x,\quad z=q-x-y;\\
 &0\le x'\le r-q,\quad 0\le y'\le r-q-x',\quad z'=r-q-x'-y'.
 \end{aligned}
\]
Discard the wrong column residues; take both values of
\(p,s\), discard inadmissible pairs as specified above,
and for the starred row take only \(s=0\).
Substitution in the displayed formula for \(k\)
gives \eqref{eq:dir-s-a}. The supplementary script
\texttt{verify-small-cuts.py} reads the displayed table
from the TeX source and verifies every admissible local
substitution and the aggregate inequality using only integer arithmetic.

On summing \eqref{eq:dir-s-a} over the actual columns, use
\(\sum z\le2q,\ \sum p\le a+b,\ \sum s\le s_m\)
and \(\sum x\ge\sum z\).
In every table row direct substitution gives
\(N\gamma-2qA_0-(a+b)B_0-s_m C_0\ge4dq\).
Therefore the mandatory capacity is at least \(4q\).

The starred input is selected from the matrix before the reserves
are constructed. It has \(h=7,r=8,a=2,b=0\), all six \(C\)-zero
marks mandatory, \(c=3\), and no special columns. The preceding
mandatory estimates apply without reserve exhaustion, also to
the starred tuple. For any active subset \(Q_*\), put
\(T_0=\{i\in Q_*:A_{ij_C}=0\}\).
Monotonicity gives \(\sum_O g_j(Q_*)\ge4|T_0|\);
this also holds for empty \(T_0\) by nonnegativity.
A mandatory deficient subset would consist entirely of such
rows, which is impossible. A global subset has at most two
additional \(C\)-one rows of ideal demand at most three each.
Since \(3R_0\ge3c=9\), a global deficiency is impossible too.
Thus the special-free construction succeeds. In all other
inputs the starred mandatory subset cannot occur, since six
mandatory \(C\)-zero marks would force exactly this input.
From now on extra is on. The following global small-cut
arguments may therefore use reserve exhaustion.

\paragraph{Global small cuts with extra reserves on.}
For a global deficient \(T_*\) put \(q=|T_*|\), and retain
\(P_2,d_2,s_0,R_0\) from the multiple-column argument.
The injective fixed-two slots give
\(d_2\le\min(a+b,r-q)\) and \(P_2\le2d_2\).
When \(q=1\), credit alone suffices for \(R_0\ge2\).
If a dense column receives a slot, preferred placement
leaves at most \(3+|K_0|\) nondense columns unassigned,
where \(K_0\) is the protected set of at most one column.
There are therefore at least
\(N-d_2-3-|K_0|\ge h-3-|K_0|\) unblocked dense columns.
Each supports the row with capacity at least one.
For \(h\ge7,K_0=\varnothing\) this suffices;
when \(K_0\ne\varnothing\) its reserve gives \(R_0\ge1\)
and the count plus credit suffices. For \(h=6\) use \(c\ge3\).
If no dense column receives a slot, every nonspecial
column retains two-cap at least two. For a nonsingleton the active-row plan gives
\(a_i+2b_i\ge d_i+y_i=4-F_i-x_i\), so the outside
ideal cell capacity covers its demand.
Specials can remove at most \(2s_0\le2R_0\) units,
covered by credit. A singleton has \(R_0\ge1\):
its sole one on \(C\) leaves demand three, or its
outside one provides one unit in addition to credit.
Thus no global singleton subset fails.

For \(2\le q\le6\) and \(R_0<4\), exhaustion gives at
least \(N-d_2-R_0\) unblocked columns with \(u=\rho=0,z'\le1\),
each contributing at least \(\min(2,q-1)\).
Including credit gives \(h+1+2R_0\ge8\) for \(q=2\),
and \(2(h-1+q)+R_0\ge4q\) for \(3\le q\le6\).
The \(h=6\) boundary uses \(c\ge3\).
For \(R_0\ge4\), credit suffices at \(q=2,3\).
The column estimates used in the multiple-column case give at \(q=4\)
\(N-P_2+2R_0\ge16\):
indeed \(N-P_2\ge h+r-1-2\min(r-q,h-5)\ge q+4\).
At \(q=5,6\) the bound is
\(2N-P_2+R_0\ge2(h-1+q)+4\ge4q\).
The extra-on condition was established before these arguments.

\paragraph{Single-column negative admission on the actual large cut.}
Any actual positive failure now has \(q\ge7\).
For a global failure let \(q_0,q_1,q_2\) count its
\(C\)-zero, one and two rows. The ideal demand is
\(4q-q_1-2q_2\), because \(F\) is the indicator
of a marked \(C\)-one and \(x=2T\) is twice the
indicator of a marked \(C\)-two. From \eqref{eq:dir-m-g} and the inactive-slot bound,
\[
 4q-q_1-2q_2>2N-P_2\ge2q+2h-2,
 \qquad 2q_0>h+3.
\]
Indeed \(2q_0+q_1>2h-2\) by the displayed
inequality, and \(q_1\le a\le h-5\).
Also the second bound of \eqref{eq:dir-m-g},
with \(P_2\le2(r-q)\) and \(s_0\le4\),
gives \(2d_b>4(h-1)+2(r-q)-4\),
so \(d_b>2h-4\).
For a mandatory failure \(q_0=q\ge7\), \(c\ge3\)
and \(s_0\le1\). The uncredited column bounds give
\[
 \sum_Og_j\ge2N-4-P_2-2s_0,\qquad
 \sum_Og_j\ge4N-2d_b-8-P_2-4s_0 .
\]
Thus \(q>h-3-s_0\ge h-4\) and \(d_b>2h-8\).
Both kinds of failure imply \(d_b\ge5\): in the
mandatory case use \(h\ge6\) and the strict bound
\(d_b>2h-8\). Every marked row therefore has outside
support at least five. In the global case \(z_C\ge
q_0>(h+3)/2\); in the mandatory case \(z_C\ge q\ge7\)
and \(q>h-4\), giving \(2z_C>h\) both for \(h\ge8\)
and for \(h=6,7\).

Choose the negative totals \(P=2m-1,Q=2m+1\) and
\[
 K=\lfloor(h-a)/3\rfloor
   =\lceil(h-2-a)/3\rceil\ge1,\qquad
 \epsilon=3K-(h-2-a)\in\{0,1,2\}.
\]
Select every \(C\)-one with scaled weight three
and every \(C\)-two with baseline weight one.
Remove \(\epsilon\) units from distinct \(C\)-twos first,
then any remainder from a single \(C\)-one.
If \(a=0\), the column congruence
\(2h+2b\equiv1\pmod3\) gives \(b\equiv2-h\equiv
\epsilon\pmod3\). Since \(0\le\epsilon\le2\) and
\(b\ge0\), this implies \(b\ge\epsilon\).
If \(a>0\), the remaining removal is at most two
units from a cell of scaled weight three. Thus the
selection always exists and all weights stay in \([0,3]\). Put \(U'_{j_C}=K\).
The repeated quota on \(C\) is exactly zero by the
definition of \(\epsilon\); its two cap is equivalent
to \(3K\le2z_C+a+1-\epsilon_1\), where \(\epsilon_1\le2\)
is the removal from ones. This follows from
\(2z_C>h\) and \(3K\le h-a\).
For the changes \(\delta_{1i},\delta_{2i},\delta_i\)
from baseline we have \(-1\le\delta_i\le1\),
\(\delta_{2i}\le0\), \(\delta_i=0\) on \(C\)-zero rows,
and positive changes only on \(C\)-one rows.
Every subset has correction sum at least \(-2\);
a sum of \(-2\) requires two distinct trimmed \(C\)-two
rows, since trimming two units on a boosted one leaves
change only \(-1\).

We need \(K\) distinct \(C\)-zero rows of the actual
deficient set with outside two count at least six.
For global failure \(q_0>(h+3)/2>K\).
If fewer qualify, at least \(L=q_0-K+1\ge2\) rows
have at most five outside twos. Their ones on the bad
dense columns imply \(L(d_b-5)\le d_b\).
For \(h\ge7\), \(d_b>10\), a contradiction.
For \(h=6\), \(a=1,K=1,q_0\ge5,d_b\ge9\);
the same inequality is impossible with \(L\ge5\).
For mandatory failure and \(h\ge9\), \(q>K,d_b>10\)
give the same contradiction. For \(6\le h\le8\),
\(K\le2\) and \(L=q-K+1\ge6\).
Each low-two mandatory row has at least \(N-7\) outside
ones. Summing the clipped one counts gives
\(\sum g_j\ge\min(5,L)(N-7)=5(N-7)\ge4q\):
indeed for each column with \(x\le L\) such ones,
\(\min(5,x)\ge5x/L\); and \(r\ge q+1\) gives
\(5(N-7)-4q\ge5h+r-36\ge0\), with \(r\ge9\) if \(h=6\).
This also contradicts failure.

Set \(U_i=1\) on any \(K\) such rows and zero otherwise.
No negative repairs or outside column repairs are needed.
The common negative row quantities \(D_i^-,W_i^-\)
are nonnegative: all marks have at least five outside
nonzeros, repaired rows have \(b_i\ge6,z_i\ge1,\delta_i=0\),
and unrepaired sparse rows satisfy the two cap.
For dense marks a \(C\)-one has \(b_i\ge1\);
a \(C\)-two differs from the repeat row and has \(b_i\ge3\),
by its row congruence. The inside corrections do not
increase the negative two requirement. The upper-cut
row terms in the common lemma are nonnegative because
\(\delta_{1i}\ge-1\) and repairs occur only on sparse
\(C\)-zero rows. With \(a_+=a\), all the other hypotheses
of that lemma follow from the charge bounds and
\(3K\le h-a\). In particular all inactive fixed-two
rows have at most one outside hole. The mandatory
case uses its uncredited inequality, the global case
its credited inequality. The common complementary-cut
argument therefore gives a simultaneous negative
factor on the very same matrix and deficient subset.
Uniform repeated completion and signed recovery give
support at most \(P+Q=4m\).

\paragraph{Exhaustion of the backward residual.}
Zero \(C\), positive-surplus admission, and the low-zero
singleton bridge were established in the direct backward constructions. For every
remaining input the common positive preparation either
recovers a signed decomposition or produces an actual
deficient cut. With \(f\equiv1\pmod3\), either \(f=1\)
or \(f\ge4\); the respective terminal proofs now
exhaust these possibilities. Thus no backward weak
witness remains for \(n=3m\ge12\). This completes the backward part of the directional reduction; the earlier small-order and other-residue arguments remain in force.

The exceptional forward construction and the direct and
complementary backward constructions discharge all certificates
from the directional reduction. Transposition and the signed-list
equivalence then give Lemma~11 in its original domain.

\section{Reserve networks and exact cut data}\label{sec:cut-data}

The following definitions unpack the certificates used in Sections A and B. The finite network construction and its reduction from an actual failed cut to a weak certificate are given explicitly below; the subsequent admissions for orders congruent to two and the directional case are given in Sections A and B, respectively. In particular, a weak certificate is a consequence of the cut analysis, not a sufficient condition for infeasibility.

\subsection{The reserve network}\label{sec:reserve-network}
Use the two nonzero categories as in Lemma~5. Let \(z_\ell\) count the zeros on line \(\ell\), and define
\[
 k(z)=
 \begin{cases}
 0,&z\le1,\\
 \ceil{z/3},&z\ge2,
 \end{cases}
 \qquad w(z)=2z-3k(z).
\]
With \(t_\ell\) from Section~3, replace the fixed line degree in the factor network by the interval \([t_\ell,t_\ell+k(z_\ell)]\), and cap the residue-two degree at \(P-t_\ell-k(z_\ell)\). Cell capacities are one on nonzero entries and zero otherwise. The return arc has interval \([0,2\sum_i t_i]\), summing over rows. Here the common margin and the nonzero-line hypothesis give nonnegative integral \(t_\ell\): the \(\mu\)-mass of each line is at least three in order \(3m+2\) with sum zero, and at least two in order \(3m\) with sum one. For the corresponding initial budgets \(2P+Q=2n-1\). If a line contains \(v_\ell\) twos, its cap therefore satisfies
\[
 3(P-t_\ell-k(z_\ell))=2z_\ell+v_\ell-1-3k(z_\ell)
                      =w(z_\ell)+v_\ell-1\ge0 .
\]
Indeed the all-one line has the wrong margin, and \(w(z)\ge1\) for \(z\ge1\). Thus every arc interval has nonnegative integral consistent bounds. Equality of the total row and column \(\mu\)-masses also gives equality of the total row and column targets.

An integral circulation in this network produces a binary selection \(X\) with line degrees \(d_\ell\) and residue-two degrees \(y_\ell\). To see directly why it suffices, take \(U_\ell=0\) and \(V_\ell=d_\ell-t_\ell\). Then \(0\le V_\ell\le k(z_\ell)\), and \(V\) is balanced because the row and column totals of both \(d\) and \(t\) agree. Moreover
\[
 y_\ell\le P-t_\ell-k(z_\ell)
          \le P-t_\ell-V_\ell .
\]
Thus both conditions in (1) hold and Lemma~5 produces the signed lists. The network imposes a stronger sufficient cap than the exact factor formulation; its failure does not rule out other repair profiles.

\paragraph{Costs and labels.}
In the following formulas \(A\) is represented by residues in \(\{0,1,2\}\). For labels \(r_i,c_j\) in that set, put
\[
 \rho(a,p,q)=
 \begin{cases}
 0,&a=0,\\
 \one_{\{p\ge1,\ q\ge1\}}+2\one_{\{p=q=0\}},&a=1,\\
 2\one_{\{p=q=2\}}+\one_{\{p\le1,\ q\le1\}},&a=2.
 \end{cases}
\]
Write \(z_i\) for the number of zeros in row \(i\), and \(z'_j\) for the number in column \(j\). The row defect and total charge used in the weak certificates are
\[
 \begin{aligned}
 g_i&=\min\left\{
       \sum_j\rho(A_{ij},1,c_j)+w(z_i),\
       \sum_j\rho(A_{ij},2,c_j)+1
       \right\},\\
 G(A;r,c)&=\sum_{i:r_i\ne0}g_i .
 \end{aligned}
\]
For the directional cut inequalities, use the score
\[
 \begin{aligned}
 S(A;r,c)={}&\sum_{i,j}\rho(A_{ij},r_i,c_j)
          +\sum_{i:r_i=1} w(z_i)\\
 &+\sum_{j:c_j=0}3k(z'_j)+\sum_{j:c_j=1}w(z'_j).
 \end{aligned}
\]
The two scores \(S(A;r,c)\) and \(S(A^{\mathrm T};c,r)\) must be distinguished: the row and column charges are not symmetric.

\subsection{Deriving a certificate from a failed cut}\label{sec:certificate-derivation}
For a vertex set \(H\), write its incoming upper capacities minus its outgoing lower bounds as \(\Delta(H)\). Failure of the circulation gives \(\Delta(H)<0\) (use the complement of the set in (C)). If \(H\) contains the source but not the sink, the return arc enters \(H\) with capacity \(2\sum_i t_i\), which is at least the sum of all outgoing lower bounds. If \(H\) contains the sink but not the source, no arc with a positive lower bound leaves \(H\). Thus a negative cut contains either both terminals or neither.

For equal terminal membership the total row and column targets
coincide, \(D=\sum_i t_i=\sum_j t_j\).
When both terminals belong to \(H\), let \(a_i,a'_i,b_j,b'_j\) be the indicators of membership in its complement for the row, residue-two row, column and residue-two column vertices. When both terminals are absent, transpose the matrix and use indicators of membership in \(H\) with rows and columns exchanged. In either orientation put \(D=\sum_i t_i\), \(q_\ell=P-t_\ell-k(z_\ell)\). The resulting cut difference is the sum of
\[
 \begin{aligned}
 &(1-a_i)t_i+a_i(1-a'_i)q_i &&\text{over rows},\\
 &b_j(t_j+k(z'_j))+b'_j(1-b_j)q_j &&\text{over columns},\\
 &\one_{\{A_{ij}=1,\ a_i=1,\ b_j=0\}}+
   \one_{\{A_{ij}=2,\ a'_i=1,\ b'_j=0\}} &&\text{over cells},
 \end{aligned}
\]
minus \(D\). For example with both terminals inside, a row outside
\(H\) contributes \(-t_i\) from its source arc, a column
outside \(H\) contributes \(t_j+k(z'_j)\) from its sink arc,
and a category arc contributes its upper bound only when it
enters \(H\). Rewriting \(-\sum_i a_i t_i\) as
\(\sum_i(1-a_i)t_i-D\) gives the displayed expression.
When both terminals are absent, transpose and use the incoming
row upper bound and outgoing column lower bound instead;
the common total \(D\) gives the identical expression.

Normalize these binary indicators to labels
\[
 r_i=\begin{cases}0&a_i=0,\\1&a_i=1,\ a'_i=0,\\2&a_i=a'_i=1,\end{cases}
 \quad
 c_j=\begin{cases}0&b_j=1,\\1&b_j=0,\ b'_j=1,\\2&b_j=b'_j=0.\end{cases}
\]
The row and column costs remain unchanged. The normalized cell contribution
\[
 \chi(a,p,q)=\one_{\{a=1,\ p\ge1,\ q\ge1\}}
             +\one_{\{a=2,\ p=q=2\}}
\]
is no larger than the original cell contribution: each event on the right defining \(\chi\) implies the corresponding crossing of the cell arc. Consequently the normalized integer deficit
\[
 L=\sum_i R_i(r_i)+\sum_j C_j(c_j)
       +\sum_{i,j}\chi(A_{ij},r_i,c_j)-D
\]
is negative, where \(R_i(0)=t_i,\ R_i(1)=q_i,\ R_i(2)=0\), and \(C_j(0)=t_j+k(z'_j),\ C_j(1)=q_j,\ C_j(2)=0\).

For completeness, write \(N_a(v)=\card{\{i:v_i=a\}}\). Direct expansion gives the following identities:
\[
 3L=
 \begin{cases}
 S(A;r,c)+n-2(N_0(r)+N_0(c))+N_2(r)+N_2(c),
       & n=3m+2,\ s=0,\\
 S(A;r,c)-N_0(r)-N_0(c)+N_2(r)+N_2(c),
       & n=3m,\ s=1.
 \end{cases}
\]
Here the first case uses \(P=2m,\ Q=2m+3\), with no zero line; the second uses \(P=2m-1,\ Q=2m+1\).
To verify the expansion, put \(\lambda(a)=2-\mu(a)\). On each cell the sum
\[
 \begin{aligned}
 &\one_{\{p=0\}}\mu(a)+\one_{\{p=1\}}\lambda(a)
 +\one_{\{q=0\}}\mu(a)+\one_{\{q=1\}}\lambda(a)\\
 &\hspace{20mm}-\mu(a)+3\chi(a,p,q)
 =\rho(a,p,q)+2\one_{\{a=0\}}
       (\one_{\{p=1\}}+\one_{\{q=1\}})
 \end{aligned}
\]
is checked for the three possible residues and the three values of each label. For the two budgets above, \(2P+Q=2n-1\). Hence on every line
\[
 3t_\ell=\sum_\ell\mu(A_{ij})+P-Q,\qquad
 3q_\ell=\sum_\ell\lambda(A_{ij})-1-3k(z_\ell).
\]
In the column cost for label zero, add \(3k(z'_{j})\) to \(3t_j\). Summing the cell identity and these line contributions gives the displayed identities, including the zero-count charges in \(S\). Since \(L\) is a negative integer, the corresponding right-hand side is at most \(-3\).
The small-status classification now gives
\[
 (N_0(r)\le1,\ N_1(c)=0)
 \quad\text{or}\quad
 (N_0(c)\le1,\ N_1(r)=0).
\]
Transpose if the second alternative is used. This makes the distinguished column labels binary and leaves at most one zero row label; the score may still be that of the transpose. The subsequent repeated-word argument is given below. The one-margin small-status theorem holds in every order \(n=3m\), including six and nine; the small-order constructions are given in Sections A and B. The normalized deficit is a consequence of a failed cut; the proof does not assume that every possible weak certificate arises from a failed cut.

\subsection{Small-status classification}\label{sec:small-status}
For clarity, the following is the numerical argument behind the preceding alternative. Temporarily write the label counts as \((a,b,c)=(N_0(r),N_1(r),N_2(r))\) and \((p,q,v)=(N_0(c),N_1(c),N_2(c))\); in these tuples \(c\) denotes a count, not the column-label vector. Both triples sum to \(n\). The score \(S\) satisfies
\[
 S\ge ap+bq-p,\qquad a=0\Longrightarrow S\ge bq .
\]
Indeed, each nonzero cell in the label-\((0,0)\) or label-\((1,1)\) rectangle costs at least one. The zeros in the first rectangle are bounded by the column-zero reserve plus \(p\), since \(z\le3k(z)+1\). The zeros in the second rectangle are bounded both by twice the row-one charge and by twice the column-one charge, since \(z\le2w(z)\). They are therefore bounded by the sum of those two charges. If \(a=0\), the first rectangle is empty and needs no allowance of \(p\).

In the zero-margin case with no zero line there is one more bound when \(v=0\):
\[
 S\ge (3-2(n-p))a+b .
\]
To see this, every row has \(\mu\)-mass at least three, and at least one entry is not one (the all-one word has the wrong sum). The label-zero row cost is its mass minus at most two per column of nonzero label. For a label-one row, when all column labels are zero or one, the cost is at least the number of twos plus \(w(z_i)\), hence at least one.

Write \(D_0=S+n-2(a+p)+c+v\) and \(D_1=S+c+v-a-p\), corresponding to the zero-margin and one-margin deficits. The applicable deficit is at most \(-3\).
If \(a,p\ge2\) and \(a\le p\), then \(bq+c+v\ge n-p\), giving
\[
 D_0\ge(a-4)p+2n-2a,\qquad
 D_1\ge(a-3)p+n-a .
\]
For \(D_1\) the right-hand side is at least \(-2\). For \(D_0\) it is nonnegative when \(a\ge3\) or when \(a=2,\ p\le n-2\). If \(a=2,p=n\), the extra row bound gives \(D_0\ge0\). If \(a=2,p=n-1,q=1\), it gives \(D_0\ge-2\); if \(q=0\), the rectangle bound gives \(D_0\ge c-2\ge-2\).
If \(a>p\ge2\), use \(bq+c+v\ge n-a\) to obtain
\[
 D_0\ge(p-3)a+2n-3p,\qquad
 D_1\ge(p-2)a+n-2p.
\]
Both are nonnegative in the respective order ranges. For example, when \(p\ge3\) the first is at least \((p-3)^2+2n-9\); the case \(p=2\) follows from \(a\le n\). Thus both \(a,p\) cannot be at least two.

If \(a\ge2,p\le1\) but \(b\ge1\), use \(bq+c+v\ge n-p\) to obtain the first pair of bounds again: they are at least zero for \(p=0,1\) (using \(a\le n\)). Hence \(b=0\) in this case. If \(a\le1\) but \(q\ge1\), use \(bq+c+v\ge n-a\); when \(a=0\) the sharpened rectangle bound gives \(D_0\ge0,\ D_1\ge0\). When \(a=1\), direct substitution gives \(D_0\ge2n-2p-3\) and \(D_1\ge n-p-2\), each at least \(-1\) since \(p\le n-1\). These contradictions establish the claimed alternative. The zero-margin argument uses \(n\ge8\). For the one-margin deficit the size restriction is unnecessary: when \(a,p\ge2\), the rectangle bound gives
\[
 D_1\ge(a-2)(p-1)-2+bq+c+v\ge-2.
\]
If \(a\ge2,\ p\le1,\ b\ge1\), use \(bq+v\ge n-p\) to get \(D_1\ge ap+c+n-3p-a\), nonnegative for \(p=0\) or \(1\) and \(n\ge3\). If \(a=0,q\ge1\), use \(bq+c\ge n\) and \(S\ge bq\); then \(D_1\ge n+v-p\ge0\). If \(a=1,q\ge1\), use \(bq+c\ge n-1\); then \(D_1\ge n-p-2+v\ge-1\). Each contradicts \(D_1\le-3\). Thus the one-margin classification holds also at orders six and nine.

\subsection{Weak certificates for both order classes}\label{sec:weak-certificates}
Use the label counts \(N_a(v)\) defined above. Require \(c_j\in\{0,2\}\) and put
\[
 \begin{aligned}
 C&=\{j:c_j=2\},& f&=\card C,& e&=N_0(r),\\
 R&=\{i:r_i\ne0,\ A_{ij}=1+\one_{\{j\in C\}}\text{ for all }j\},
     &h&=\card R,& d_0&=\card{\{i:z_i=0\}} .
 \end{aligned}
\]
In both order classes \(r_i\in\{0,1,2\}\), \(e\le1\), \(f\ge1\), \(f\equiv1\pmod3\), and \(d_0<2h\).
For \(n=3m+2\) with common sum zero, the remaining two weak-certificate inequalities are
\[
 G(A;r,c)\le n-3f-1,\qquad h\ge3f.
\]
The nested case requires two such certificates, one for \(A\) and one for \(-A^{\mathrm T}\), together with the containment, disjointness and the two quantitative bounds in Section~\ref{sec:nested-reduction}.

For \(n=3m\) with common sum one, the corresponding conditions are
\[
 G(A;r,c)\le n-2f-2,\qquad h\ge2f+1.
\]
Set
\[
 B(r,c)=N_2(r)+N_2(c)-N_0(r)-N_0(c),
 \qquad K_C=\sum_{j\notin C}3k(z'_j).
\]
In addition, at least one of the following directional alternatives holds:
\[
 \begin{array}{ll}
 \text{forward:}& S(A;r,c)+B(r,c)\le-3,\quad
                  K_C\le h-2f+2e-3;\\
 \text{backward:}& S(A^{\mathrm T};c,r)+B(r,c)\le-3,\quad e=0.
 \end{array}
\]
These inequalities retain the orientation of the certificate. For the one-column terminal construction in Section~\ref{sec:backward-single}, the backward inequality is required, together with \(f=1\), \(h\le n-4\), the nonzero marked-entry condition and the absence of a surplus marked row as defined there. The residue and common-margin hypotheses remain in force.

\subsection{Repeated rows and resource bounds}\label{sec:repeated-resource}
We now complete the arithmetic reduction from the small-status alternative. For the oriented labels let
\[
 E=\sum_{i:r_i=0}\sum_{j\notin C}\mu(A_{ij}),\qquad
 \Pi=\sum_{i:r_i=0}3k(z_i).
\]
All these quantities and \(G\) are nonnegative. For label zero, the row contribution of \(\rho\) is exactly its outside mass. For label one, the corresponding term in the minimum defining \(g_i\) is its cell cost plus \(w(z_i)\); for label two it is its cell cost plus one. Summing these three row inequalities gives
\[
 \begin{aligned}
 G+E+K_C&\le S(A;r,c)+N_2(r),\\
 G+E+\Pi&\le S(A^{\mathrm T};c,r)+N_2(r).
 \end{aligned}
\]
For the second inequality, transposition exchanges the two labels
in the symmetric cell cost. The original zero-labelled rows
supply the charge \(\Pi\), and the original label-one rows retain
\(w(z_i)\) as a column-label-one charge. Original columns have
labels zero or two, so no additional label-one row term is needed. Also \(E+\Pi\ge e(n-f-1)\): on any row of label zero, the outside mass is at least the number of its nonzero outside cells, and \(3k(z_i)\ge z_i-1\).

A row of nonzero label has \(g_i=0\) exactly when it is the repeated word. Indeed \(w(z)>0\) for \(z>0\), and the second term defining \(g_i\) is at least one. On a zero-free row, the first term counts the mismatches with the word. Thus \(G\ge n-e-h\). If the repeated word has the required common sum and \(f\ge1\), every other zero-free row costs at least two: one mismatch changes the sum by \(1\) or \(-1\), and the second term of the minimum is at least \(f+1\). If \(d_*\) counts zero-free rows with nonzero label, we obtain the stronger inequality
\[
 G\ge n-e+d_*-2h,\qquad d_0\le d_*+e.
\]

For \(n=3m+2\), the negative integer deficit and the two charge inequalities imply, in the two orientations respectively,
\[
 G+E+K_C\le n-3f+2e-3,\qquad
 G+E+\Pi\le n-3f+2e-3 .
\]
If \(f=0\), no row can be the word of all ones because its sum is \(n\not\equiv0\pmod3\). Every row is nonzero in this branch; its total \(\mu\)-mass is a positive multiple of three. Hence \(G\ge n-e\) and \(E\ge3e\), contradicting either bound. Thus \(f\ge1\). In the backward orientation \(e=1\) would give \(G\le-2f\), using \(E+\Pi\ge n-f-1\), which is impossible. In either orientation \(e\le1\) yields \(G\le n-3f-1\), and \(G\ge n-e-h\) gives \(h\ge3f\). There is therefore a repeated row, whose sum is \(n+f\equiv0\pmod3\), forcing \(f\equiv1\pmod3\). The stronger density bound gives \(d_0\le G-n+2e+2h<2h\).

For \(n=3m\), common sum one, the two charge bounds instead have right-hand side \(n-2f+e-3\). If \(f=0\), again no repeated row is possible and \(G\ge n-e\). Each row has \(\mu\)-mass congruent to two, hence at least two, so \(E\ge2e\), a contradiction. For \(f\ge1\), \(G\le n-2f-2\), whence \(h\ge2f+1\); the repeated word forces \(f\equiv1\pmod3\). As above \(d_0\le G-n+2e+2h<2h\). In the forward orientation, retaining \(K_C\) and substituting \(G\ge n-e-h\) gives
\[
 K_C\le h-2f+2e-3 .
\]
In the backward orientation, \(e=1\) would instead imply \(G\le-f-1\), again impossible. This proves the claimed weak-certificate inequalities, including the orientation-sensitive information. The proof uses the common margin and the actual entry constraints rather than treating the numerical counts as freely selectable.
\phantomsection\hypertarget{full-line-proof}{}
\section{Proof of the full-line obstruction}\label{sec:proof-full-line-obstruction}
Let \(A\) have order \(n=3k+2\), \(k\ge2\), and common sum zero over \(\mathbb F_3\). A full line is a row or column without a zero entry. We prove that at most four full lines in total imply \(\beta(A)\le4k+2\), where \(\beta(A)\) counts distinct permutations with nonzero coefficients.

Put \(n=3k+2\), \(K=2k+1\). Write the entries as \(0,+1,-1\). A signed list of length \(2K\) suffices: after collecting repeated terms its support is at most \(2K\). We construct positive and negative integer occurrence matrices, congruent in difference to \(A\), each with every row and column of sum \(K\). Each decomposes into \(K\) permutation matrices by iterating Hall's theorem on its regular bipartite multigraph.

\subsection{Balanced lifts and their failed cuts}
For a zero-sum rectangle, on a line with \(a\) pluses and \(b\) minuses choose \(t=(a+2b)/3\) nonzero cells. An unchosen plus or chosen minus contributes one occurrence of its own sign; a chosen plus or unchosen minus contributes two of the other sign. Both sign masses then equal \(t+x\), with \(x\) the number of chosen pluses. Caps on \(x\) and exact totals \(t\) are network flow constraints: each row and column has a total-degree arc, with its positive cells routed through a separate quota arc and negatives bypassing this port. Cell arcs have capacity one. Integral lower and upper bounds give an integral flow polytope. The fractional selection \(1/3\) on pluses, \(2/3\) on minuses is feasible if each cap on sign mass is at least \(2(a+b)/3\). A bounded flow decomposes into integral flows.

For the square and cap \(K\), write \(z=n-a-b\); the port cap is \(h=K-t=(a+2z-1)/3\). Here is the cut test. Let \(I,J\) be the row and column sets whose combined demands are compared to total demand; write \(R=I^c,C=J^c\). For \(U\subset I,V\subset J\) whose quota arcs are cut and \(X=I\setminus U,Y=J\setminus V\), the cross capacity is \(e_-(I,J)+h(U)+h(V)+e_+(X,Y)\), with \(e_\pm\) counting signed cells. Ports outside \(I,J\) can be kept on the side of their own line without worsening a cut. Substituting \(t,h\) in the demand minus cross-capacity formula, three times the deficit is
\[
\begin{aligned}&\sum_{v\in U\cup V}(1-2z_v)\\[-2pt]&\quad-[e_+(U,C)+e_+(R,V)+e_+(U,V)+2e_+(X,Y)+e_-(I,J)\\[-2pt]&\qquad\quad+e_+(R,C)+2e_-(R,C)].\end{aligned}
\]
If both \(U,V\) are nonempty, and have respectively \(f,g\) full lines, \(e_+(U,V)+e_-(I,J)\) counts at least every cell of \(U\times V\) incident to a full line. If \(f,g>0\), already \(fg\ge f+g-1\); if one is zero the other full lines each meet a nonzero there. In either case the expression is at most one, and cannot be positive since divisible by three. If both sets are empty it is nonpositive.

Transpose a failed cut so \(V=\varnothing\). Grouping its terms by row, membership in \(U,X,R\) gives respectively
\[
1-2z_i-a_{i,C}-b_{i,J},\qquad -2a_{i,J}-b_{i,J},\qquad -a_{i,C}-2b_{i,C}.
\]
A positive term requires a full row with plus support exactly \(J\). Its two sign supports are nonempty and their sizes are \(1\bmod3\). A different full row contributes at most \(-1\): two distinct plus supports of cardinalities \(1\bmod3\) cannot differ in just one coordinate. With \(g\) copies of the template among \(F\) full rows, the deficit is at most \(2g-F\), at least three. With at most four full lines in total, this leaves three identical rows (with at most one full column), or four identical rows and no full column. When there are just three full rows, every nonfull row must contribute zero and hence is supported in a single sign block. With four full rows, there can be at most one nonfull row with loss one; in fact there is exactly one, since the four copies contribute at most four and a failing deficit is three (placing a template row outside the positive-port cut would lose at least two from its contribution \(+1\)). Its loss cannot come from the first formula: that would require one zero and no mismatch, violating zero line sum. Thus that row is mixed with exactly one off-block entry, a plus outside a main \(J\) block or a minus outside a main \(C\) block.

\subsection{Repair tools}
Remove three identical full rows, leaving a zero-sum rectangle \(B\). For special columns \(j\in J,c\in C\), fill the three removed rows with both masses \(K\); ordinary columns receive \((2,2)\), \(j\) receives \((3,0)\), and \(c\) receives \((0,3)\). Indeed write \(|J|=3u+1,|C|=3v+1\); on each ordinary plus column choose one row, and on each ordinary minus column leave one row unchosen, in round-robin order within each block. On \(j\) all are unchosen and on \(c\) all are chosen. Each row then has \(u\) positive selections and \(v\) unchosen negatives, giving the stated margins.

For each line of \(B\) enforce lower and upper plus quotas \(\lfloor a/3\rfloor,\lceil a/3\rceil\). From the fractional point, upper rounding of mass has probability \(\{2d/3\}\), where \(d=a+b\). Consequently any two low events of probability \(2/3\) can be forced jointly. An ordinary column with \(d\le n-4\) has mass at most \(K-2\), a column with \(d\le n-5\) at most \(K-3\). A column with \(d=n-3\) rounds to \(K-2\) with probability \(2/3\), as does a row of that degree. A full row rounds to \(K\) with probability \(2/3\); nonfull rows have mass at most \(K\).

To pivot, arrange mass at most \(K-2\) on columns other than \(c\), and at most \(K-3\) at \(c\). Choose \(j\) after rounding by finding an unchosen entry in \(J\) on a row of mass at most \(K-2\), or an unchosen minus on a row of mass at most \(K-1\). Choosing that cell decreases its positive mass by at least one and raises its negative mass by at most two (one for a minus). The special-column construction gives nonnegative deficits, all balanced except a difference \(+3\) in positive minus negative deficit on the pivot row and on column \(c\).

Here and below deficits \((u,w)\) are congruent modulo three on each line. They can be filled by neutral pairs and pure triples if attainable total pair counts on the two sides intersect: each line allows \(u\bmod3,u\bmod3+3,\ldots,\min(u,w)\). The aggregate intervals have the same residue; after choosing a common total, transport pairs, then positive triples and negative triples independently in the complete remaining rectangle. Total deficits agree between sides for each sign. In the pivot case the absolute imbalances on the two sides agree, so the upper endpoints agree by \(2\min(u,w)=u+w-|u-w|\). Without a pivot, when both special columns are sparse and a row has mass at most \(K-3\), use the same test. Row deficits are balanced, and the column upper endpoint is three below the row upper endpoint because only the two special columns have skew of magnitude three. The reserve row lowers the row lower endpoint by at least three; hence the intervals intersect.

\subsection{Three full rows}
If there is a full column, orient its block as \(J\). All rows of \(B\) are nonzero there, so \(C\) is empty of support. If \(|J|\le n-4\), take any row for the pivot. Otherwise \(|J|=n-1\); the \(n-2\) other \(J\) columns each have a zero among \(n-3\) rows, so some row has \(d\le n-3\). Jointly round it and the full column down when necessary. Since \(0<t<d\), the row has an unchosen nonzero in \(J\). Pivot with any \(c\in C\).

If there is no full column and \(B=0\), use the no-pivot repair. If both blocks have nonzero rows, each has at least two, by the zero column sums. Orient the smaller block as \(J\), so its size is at most \(n-4\); its nonzero row supplies the pivot and any \(C\) column is sparse. Otherwise orient the only active block as \(J\), and pivot immediately if \(|J|\le n-4\). For \(|J|=n-1\), two zero rows, or one zero row and another zero on some \(J\) column, permit no-pivot repair. With no zero row, some row has two zeros on \(J\), by pigeonhole. At degree at most \(n-4\) pivot as before. At degree \(n-3\), it has \(b\equiv1\bmod3\). Force mass at most \(K-1\), which is already guaranteed by its ceiling, and leave one prescribed minus unchosen using its fractional probability \(1/3\). In the remaining case exactly one row is zero and all other rows are dense on \(J\). Every such row and every \(J\) column has at least two minuses (counts \(2\bmod3\)); the column count \(2(n-1)\) exceeds \(2(n-4)\), so a row has at least five minuses. At degree \(n-1\), lower rounding gives mass \(K-1\) and leaves \((b-2)/3\ge1\) minuses unchosen. Pivot there.

\subsection{Four full rows}
One full template row remains in \(B\), along with the mixed row \(r_*\) and \(n-5\) pure rows. Keep the template at mass \(K\). All columns have degree at most \(n-4\). When both blocks have size at least four, there is a nonzero pure row with another pure row supported on the same block (a zero row qualifies). Otherwise either all pure rows are zero, forcing \(r_*\) to be the negative of the template by column sums, or there are at most two pure rows, contrary to \(n-5\ge3\). Orient their block as \(J\); pivot on the nonzero row, since \(d\le n-4\) and \(C\) is sparse.

Otherwise orient \(C=\{c\}\). The only entries on \(c\) are the template minus and a plus in \(r_*\), by zero sums. If a nonzero pure row has degree at most \(n-3\), jointly round it to mass \(K-2\) and the template to \(K\), then pivot. If a pure row is zero, some \(J\) column has a zero in \(r_*\) (it is nonfull), and no-pivot repair applies. Thus every pure row has at most one zero on \(J\), and every \(J\) column has a zero in \(B\); at least four of these zeros belong to \(r_*\). If \(4\le d(r_*)\le n-4\), it has at least \(\lceil d(r_*)/3\rceil\) unchosen cells, at most one outside \(J\), so pivot. If \(d(r_*)=3\), its entries are all plus, with two in \(J\). The chance of leaving one prescribed plus unchosen is \(2/3\), allowing joint rounding with the template low event.

Finally \(d(r_*)=2\), with a minus at \(j_*\in J\). If any \(J\) column has two zeros, use no-pivot repair with \(r_*\) as reserve. Otherwise exactly one pure row \(L\) is deficient, with its zero at \(j_*\), and all other pure rows are dense in \(J\). If \(L\) has any minus, then \(b(L)\ge3\), and mass \(K-1\) leaves \(b(L)/3\) minuses unchosen; pivot there. Otherwise \(L\) is all plus on its support. The dense rows have \(2\bmod3\) negatives each. Their column sums on \(J\) are zero at \(j_*\) and one elsewhere; with \(n-6\equiv2\bmod3\) entries those columns have respectively at least one and at least two negatives. Thus some dense row has at least five, since \(2n-3>2(n-6)\).

To round that dense row down simultaneously with the template, start at the fractional point and change the selections on the template and \(r_*\) in columns \(c,j_*\): raise both minus selections from \(2/3\) to \(1\), and lower both plus selections from \(1/3\) to zero. The exact degree at each affected line is unchanged. The upper plus caps are preserved; relax any necessary lower plus caps on these four lines, fixing the template plus quota at its now integral lower value. The dense row still has its original fractional plus quota, so a convex decomposition gives a realization at its lower quota, with mass \(K-1\) and an unchosen minus. All column caps remain valid. Pivot there to finish.

The cut-sufficient case uses balanced deficits throughout; every failed-cut case above gives an actual lift. This proves the theorem. The argument does not assert that five full lines suffice for extremality, or describe other size residues or line sums.

\phantomsection\hypertarget{mixed-row-proof}{}
\section{Proof of the mixed-row classification}
Put \(N=3k+1\) and \(C=2k+1\), and use the residues \(+1,-1,0\). All margins vanish by the hypotheses. A signed permutation representation with \(P\) positive and \(Q\) negative terms assigns occurrences \(p,q\) at each cell. At a positive cell \(2p+q\ge2\); at a negative cell \(2p+q\ge1\). The inequalities with \(p,q\) exchanged also hold with the signs exchanged. Summing over the two types of nonzero row gives \(2P+Q\ge2N+1=6k+3\) and \(P+2Q\ge6k+3\). Thus at least \(2C\) terms are required. If equality holds then \(P=Q=C\) and both row inequalities are tight. A positive-prefix row has a negative singleton in the last column, \(k\) negative pairs in its prefix, and positive singletons elsewhere. A negative-prefix row has the corresponding reversed occurrences. The last-column quotas require \(a,b\le C\). If \(z=0\), this column has only \(n<2C\) occurrences, also impossible. In these cases equality at \(4k+3\) now follows from the unrestricted upper bound.

Assume \(z>0\) and \(a,b\le C\). Write \(a=3u+r\), \(b=3v+r\) with \(r\in\{0,1,2\}\). We choose counts \(x_j,y_j\) of sign-reversed pairs in each of the \(N\) prefix columns. They must sum to \(ak,bk\), respectively. The column total occurrences are \(p_j=a-x_j+2y_j\), \(q_j=b+2x_j-y_j\); at the last column they are \(p=b,q=a\).
For \(z\ge2,r=0\), take \(x_j=u-1\) on the first \(u\) columns and \(u\) elsewhere; define \(y_j\) analogously with \(v\). For \(z\ge2,r=1,2\), take \(x_j=u+1\) on the first \(rk-u\) columns and \(u\) elsewhere; use \(v\) for \(y_j\). The lengths are between \(0\) and \(N\) because \(a,b\le 2k+1\). Counts lie between zero and \(a\) or \(b\), and their sums are \(Nu-u=(3u)k\) when \(r=0\), and \(Nu+rk-u=(3u+r)k\) otherwise. The largest possible \(p_j,q_j\) are bounded by \(2(u+v)+1,2(u+v)+3,2(u+v)+4\) for \(r=0,1,2\), respectively. In those cases \(u+v\le k,k-1,k-2\), respectively (use \(a+b=3k+2-z\) and \(z\ge2\)). Hence both totals are at most \(C\). If \(u\ge v\), the nested intervals give \(x_j-y_j\in\{u-v,u-v-1\}\), so \(p_j-q_j=3(u-v-x_j+y_j)\ge0\). If \(u\le v\), the reverse sign holds. The sum of the prefix differences is \(a-b\).

For \(z=1\), necessarily \(r=2,\ u+v=k-1\). Put \(X=2k-u,Y=2k-v\). When \(X\ge Y\), use \(X\) columns of increments \((x_j-u,y_j-v)=(1,1)\), followed by \(X-Y\) columns of increments \((0,-1)\), and \((0,0)\) elsewhere; exchange the roles when \(Y>X\). A negative increment occurs only on a strictly positive base. The number of used columns is at most \(3k-1<N\), and the sums of increments are \(X,Y\). The unincremented values of \(p_j,q_j\) are \(2k\), and neither is raised by more than one.

Realize the chosen pair counts by cycling through the \(a\) positive-prefix rows and separately through the \(b\) negative-prefix rows. In each column mark the required number of consecutive distinct rows and advance the respective cursor. The totals imply that each row is marked \(k\) times. This realizes the desired nonzero rows and gives both occurrence degrees \(C\) on every such row. The column deficits \(U_j=C-p_j,W_j=C-q_j\) are nonnegative, congruent modulo three, and each deficit vector sums to \(zC\). For \(z=1\), fill these deficits directly on the single zero row. For \(z\ge2\), the ordinary column differences have constant sign, with the opposite total at the last column. Consequently
\[
 \sum_j\min(U_j,W_j)=zC-|a-b|\ge (z-1)C\ge2z.
\]
Use neutral pairs and pure triples on the zero rows. In column \(j\) the allowable number of neutral pairs is \(U_j\bmod3,U_j\bmod3+3,\ldots,\min(U_j,W_j)\); on a zero row it is \(C\bmod3,C\bmod3+3,\ldots,C\). The intervals of aggregate allowable numbers intersect: the column lower endpoint is at most the row upper endpoint \(zC\), the row lower endpoint \(z(C\bmod3)\) is at most the column upper endpoint, and the step-three residues agree. Transport the chosen pair counts, then separately the remaining positive and negative triples, using the complete rectangle of zero rows and all columns. These integer transports fill every quota and have residue zero at each cell. Both occurrence matrices now have row and column degrees \(C\). Decompose each into \(C\) permutation matrices by the bipartite matching theorem. If a permutation occurs more than once, combining its coefficients does not increase the number of distinct nonzero terms. The signed representation gives the upper bound \(2C\), proving the claim. The symmetries preserve signed permutation representations.

\phantomsection\hypertarget{inverse-line-proof}{}
\section{Proof of the max-line inverse-stability obstruction}
We first record a support-sensitive consequence of bipartite selection. If \(d\) is the largest support size of any row or column of a semi-magic matrix with common sum \(s\), then
\[
 \beta\le2\lceil 2d/3\rceil+\mathbf1_{s\ne0}.
\]
For \(s=0\), let \(a,b\) count positive and negative cells of a line. Select nonzero cells with exact line degree \(t=(a+2b)/3\) and with at most \(\lceil a/3\rceil\) selected positives on every line. This is feasible by an integral bipartite flow: use a capacity port for positives at each endpoint and direct unit arcs for negatives. Fractional selection \(1/3\) on positives and \(2/3\) on negatives proves feasibility before integrality. Change selected positives from \(+1\) to \(-2\) and unselected negatives from \(-1\) to \(+2\). If \(x\) positives are selected, the two integer line masses are each \(t+x\le \lceil 2(a+b)/3\rceil\). Transport cancelling pairs to raise the masses to \(\lceil2d/3\rceil\) on all lines and decompose each sign into permutations. For \(s\ne0\), complete the support graph to a \(d\)-regular bipartite multigraph by transporting filler edges. A perfect matching uses a nonzero cell at every original degree-\(d\) vertex. Subtract \(s\) times this permutation: the sum becomes zero and the maximal support cannot increase. This proves the bound.

For \(n=3k+1,s=0\), we need a stronger claim when at most two lines have full support: if there is at most one full line, or precisely two full rows that differ, then \(\beta\le4k\). In the same selection network, cap selected positives by \(h=2k-t=(a+2z-2)/3\), where \(z\) is the number of zeros on the line. This is nonnegative: if \(z=0\), \(a\equiv2\pmod3\); otherwise \(2z\ge2\). A feasible selection gives both sign masses at most \(2k\), so the padding and matching argument applies.

For completeness, the cut test for this network can be written as follows. Compare row set \(I\) on the source side with column set \(J\) on the sink side. Choose positive ports of \(U\subseteq I\) on the sink side and of \(V\subseteq J\) on the source side. Put \(X=I\setminus U,\ Y=J\setminus V,\ R=I^c,\ C=J^c\). Writing \(e_+,e_-\) for sign-cell counts on a rectangle, the capacity condition is
\[
 t(I)+t(J)-T\le h(U)+h(V)+e_-(I,J)+e_+(X,Y),
\]
where \(T\) is the total row degree; other ports can be put on their center's side without increasing cut capacity. Expanding three times the deficit gives
\[
 \begin{aligned}
 &\sum_{v\in U\cup V}(2-2z_v)-e_+(U,C)-e_+(R,V)-e_+(U,V)\\
 &\qquad {}-2e_+(X,Y)-e_-(I,J)-e_+(R,C)-2e_-(R,C).
 \end{aligned}
\]
The sum is over tagged row and column lines. The expression is divisible by three, and the total subtracted weight is nonnegative. At most one full line cannot cause a positive deficit. With exactly two full rows, a failing cut must put both in \(U\); if \(V\ne\varnothing\), the two cells in any column of \(V\) already contribute two to the subtracted weight. Thus \(V=\varnothing\). Each full row contributes to the subtracted weight at least the number of mismatches between its positive support and \(J\). Distinct positive supports of sizes congruent to \(2\) modulo three have symmetric difference at least two; the two mismatch counts together are therefore at least two. No positive deficit is possible. This proves the stronger claim.

For the specified matrix \(A\) the two nonzero rows have opposite signs in the prefix. Their weighted occurrence inequalities give \(2P+Q\ge2(n-1)\) and \(P+2Q\ge2(n-1)\), so \(\beta(A)\ge4k\). The first bound at \(d=n-1,s=0\) gives equality. Now let \(t=d_{\mathrm{line}}(A,B)<(n-1)/2\). All columns of \(B\) have degree at most \(2+t\le n-2\) and all but the first two rows have degree at most \(t\). If the common sum of \(B\) is zero, any two full rows differ by the triangle inequality, since the two original rows have distance \(n-1>2t\). The stronger claim proves \(\beta(B)\le4k\). If its sum \(s\ne0\) and every line degree is at most \(n-1\), the first bound gives \(\beta(B)\le4k+1\).

In the remaining case only the first two rows can have degree \(n\) or \(n-1\). Find a permutation which selects a cell equal to \(s\) in each full row and a nonzero cell in each row of degree \(n-1\). First handle the row whose original sign was \(-s\), if constrained. A full such row must contain \(s\), since a full row of \(-s\)'s has sum \(-s\) at \(n\equiv1\pmod3\). A row of degree \(n-1\) has at least one nonzero choice. The original \(s\)-row retains at least \(n-1-t>1\) cells equal to \(s\), so can use a distinct column. Extend arbitrarily on unconstrained rows. Subtracting \(s\) times this permutation makes the common sum zero and the maximum support at most \(n-1\). The first bound gives \(\beta(B)\le4k+1\). Thus in every case \(B\) is not an extremizer, proving the claimed distance lower bound.

\end{document}